\documentclass[11pt,letterpaper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[margin=1.12in,top=1in,bottom=1.06in,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{newtxtext}
\usepackage{amsmath,amsthm,newtxmath}
\usepackage{microtype,booktabs,xcolor,enumitem,fancyhdr}
\definecolor{link}{HTML}{005B68}
\definecolor{warm}{HTML}{98462D}
\usepackage[colorlinks=true,urlcolor=link,citecolor=link,linkcolor=link,
  pdftitle={How much of a ballot must stay together?},
  pdfauthor={Joshua Nunley},pdfkeywords={voting, rank marginals, utilitarian distortion, Chebyshev polynomials}]{hyperref}
\newcommand{\one}{\mathbf 1}
\newcommand{\E}{\mathbb E}

\newcommand{\tv}{\operatorname{TV}}

\newcommand{\dd}{\mathrm d}

\newcommand{\lab}[1]{\par\smallskip\noindent\textbf{#1}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\setlist{leftmargin=*,topsep=4pt,itemsep=2pt,parsep=0pt}
\allowdisplaybreaks[1]
\title{\vspace{-3em}\LARGE\bfseries How much of a ballot must stay together?\\[4pt]\large Welfare guarantees from counts and sampled ballots}
\author{Joshua Nunley}
\date{\small 22 December 2026 (version 2)\vspace{-1em}}
\begin{document}
\maketitle
\begin{abstract}
How many voters must a rule consult, and how many entries should it read on each ballot? Each voter ranks $m$ candidates and divides one unit of utility among them. The goal is to approximate the best candidate's welfare by the expected welfare of a lottery. We determine the sharp leading distortion given the joint rank distribution of every set of $d$ names. For fixed $d$ it is $\sqrt{m\log m/2}/d$. The full-ranking leading constant is recovered precisely when $d/\sqrt{\log m}\to\infty$.

We also determine the order of distortion for every combination of the number of independent draws and the number of positions readable per draw, even with adaptive requests. For one draw the leading loss equals that for exact individual rank counts. A second complete draw improves it by a factor of $\sqrt2$. With $\Theta(\sqrt m)$ draws, order $\sqrt m$ distortion requires and suffices with order $\log m$ reads on each, compared with order $\sqrt{\log m}$ for the tables. We characterize exactly when the full-ranking leading constant is recovered. Even with complete ballots every fixed multiple of $\sqrt m$ draws leaves a strict gap. For large samples we bound the effective table order and give sharp equivalents in specified ranges. For a single total budget of reads we obtain sharp equivalents outside two transition windows.

We also determine the limiting distortion when the electorate has order $\sqrt m$ voters and the table order diverges. We identify the structure of nearly worst elections under full rankings. For $d\to\infty$ and $d=o(m)$ we determine when the distribution of their unordered first $d+1$ names can remain almost completely unidentified.

\smallskip
\noindent OpenAI Codex developed the results and proofs and drafted the manuscript. All theorems are proved in Lean, except the running times and one lower bound for electorates of prescribed size. Section~\ref{sec:scope} describes the checks and the contributions.
\end{abstract}

\vspace{.5em}
\noindent{\large\bfseries\color{link} Guide to the proofs}\par\smallskip
\noindent For the result on exact counts, read Sections~\ref{sec:recursion}, \ref{sec:upper}, \ref{sec:match} and~\ref{sec:lower}. The sampling results use a separate argument. In particular the size of the electorate and the number of draws from it are two different parameters.
\begin{center}\small
\renewcommand{\arraystretch}{1.16}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llr@{}}
\toprule
Question & Where to start & Page\\ \midrule
Which constant determines the guarantee? & Section~\ref{sec:recursion} & \pageref{sec:recursion}\\
How can the tables determine a lottery? & Section~\ref{sec:upper} & \pageref{sec:upper}\\
How much does a second sample help? & Section~\ref{sec:samples} & \pageref{sec:samples}\\
How do reads trade off against draws? & Section~\ref{sec:trade} & \pageref{sec:trade}\\
How do the lower bounds allow adaptive reads? & Section~\ref{sec:adaptive} & \pageref{sec:adaptive}\\
Which elections agree on all the tables? & Section~\ref{sec:match} & \pageref{sec:match}\\
Why are these elections hard for welfare? & Section~\ref{sec:lower} & \pageref{sec:lower}\\
Why is a fixed multiple of $\sqrt m$ draws insufficient? & Section~\ref{sec:variation} & \pageref{sec:variation}\\
How many draws replace a table? & Section~\ref{sec:sharp} & \pageref{sec:sharp}\\
What changes in smaller electorates? & Section~\ref{sec:finite} & \pageref{sec:finite}\\
How much of the top list can remain unknown? & Section~\ref{sec:separate} & \pageref{sec:separate}\\
Which questions remain? & Section~\ref{sec:scope} & \pageref{sec:scope}\\
\bottomrule
\end{tabular*}
\end{center}
\clearpage
\section{Introduction}

The ballots tell us how often a candidate is second. They also tell us who was first on those occasions. A voter putting $a$ second may value $a$ highly. If she does, she also values the first candidate at least as highly. A lottery that often elects her first choice therefore gives some protection against overlooking $a$. The value of this protection depends on which names occur together on the same ballots.

One can keep some of these links after discarding the original rankings. Suppose for every two candidates $a,b$ we retain a table counting how often $a$ was at rank $j$ while $b$ was at rank $k$. This tells us how many voters prefer $a$ to $b$, and also where the two names appeared on those votes. What is the value of the extra information? How far should the tables extend beyond pairs to recover the guarantee available with complete ballots?

Predicting choices and optimizing welfare need different information. For example, Chierichetti et al.~\cite{rum} study what can be learned about winners on larger slates from the winners on smaller ones. Here we retain absolute positions. Section~\ref{sec:separate} shows that even when the welfare guarantee matches the one for complete rankings, the tables can leave the top set almost completely undetermined.

The tables can be much larger than the election itself. A second way to learn about links is to inspect a few positions on independently sampled ballots. We allow each sample to reveal only the names at the requested positions. We will see that a sublinear number of such samples, measured against the number of candidates, suffices to match even the leading constant from exact tables.

We study these questions in implicit utilitarian voting~\cite{bout,ekps}. Each voter has nonnegative utilities weakly decreasing down a strict ranking. A voting rule chooses a lottery over $m$ candidates. Welfare is mean utility across voters. We ask how closely the lottery's expected welfare $W$ can approximate the best candidate's welfare $W^*$. A guarantee must hold for every compatible assignment of utilities on every election with the observed counts and any finite electorate size.

We assume the utilities on each ballot sum to one and measure distortion by $W^*/W$, with value $+\infty$ when $W=0$. Write $H_k=\sum_{j=1}^k 1/j$. There are two resources. Within one ballot a procedure can inspect several ranks together. Across ballots it can recognize the same name when it appears again. We first give the sharp cost of limiting the first resource, then show how to exploit the second.

\subsection{The ratio and the number of linked ranks}

For each $d$-element set of candidates, the rule sees the joint distribution of their ranks under a uniformly sampled ballot. Thus $d=1$ gives the position matrix and $d=m$ gives the anonymous distribution of complete rankings. If $R$ is the permutation matrix of a random ballot, the entries of $\E R^{\otimes d}$ give exactly these data, including lower orders obtainable by summation. We call $d$ the \emph{order} of the tables. Write $D_{m,d}$ for the optimal worst-case distortion with these data, allowing the rule to know the number of voters.

For a nonnegative list $x_1,\ldots,x_r$ put $X_j=\sum_{i\le j}x_i$. Define
\begin{equation}\label{eq:V}
 V(L)=\sup_{r,x:\,X_r\le1}\left\{
       \sum_{j=1}^r\frac{x_j(1-X_j)}j+L(1-X_r)^2\right\}.
\end{equation}
The empty list has value $L$. For $L>0$ this is a finite calculation. Start with $v=L$ and, in decreasing order of the positive integers $j<1/(2L)$, replace
\[
                  v\ \longleftarrow\ \frac{1}{4j(1-jv)} .
\]
The final $v$ equals $V(L)$. We prove this and the value at zero in Section~\ref{sec:recursion}.

\begin{theorem}[Joint rank counts]\label{th:main}
For every sequence $1\le d\le m$, as $m\to\infty$,
\[
                   D_{m,d}\sim 2\sqrt{m V\left(\frac{\log m}{8d^2}\right)} .
\]
The same equivalent holds if every head-to-head total is also supplied. A rule computable in polynomial time in the explicit table size attains the equivalent.
\end{theorem}

Throughout, $\log$ is natural. Define
\[
          C=V(0)=\frac12\int_0^\infty\frac{e^{-s}}{1+s}\,\dd s
                      =.2981736811\ldots .
\]
The conclusions for different table orders follow from the single formula.
\begin{corollary}\label{cor:regimes}
\begin{enumerate}[label=(\roman*)]
\item If $d\le\sqrt{\log m}/2$, then $D_{m,d}\sim\sqrt{m\log m/2}/d$.
\item If $d/\sqrt{\log m}\to c\in(0,\infty)$, then $D_{m,d}/\sqrt m\to 2\sqrt{V(1/(8c^2))}>2\sqrt C$.
\item One has $D_{m,d}\sim2\sqrt{Cm}$ if and only if $d/\sqrt{\log m}\to\infty$.
\end{enumerate}
\end{corollary}

The convergence in part (ii) is rapid as $c$ grows. The following are limiting values rounded from the recursion. The last row gives the percentage by which the limiting distortion exceeds the full-ranking benchmark. Proposition~\ref{prop:accuracy} gives its rate of decay.
\begin{center}\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrrrr@{}}
\toprule
$c$ & $0.5$ & $0.75$ & $1$ & $1.25$ & $1.5$ & $2$\\
\midrule
Limit of $D_{m,d}/\sqrt m$ & 1.414214 & 1.135924 & 1.097943 & 1.092877 & 1.092209 & 1.092107\\
Excess (\%) & 29.4942 & 4.0123 & 0.5345 & 0.0707 & 0.0094 & 0.0002\\
\bottomrule
\end{tabular*}
\end{center}

A head-to-head total is the sum of the joint table entries with $j<k$. Thus giving all such totals separately is relevant only at $d=1$. The distinction between this summary and $d=2$ accounts for a factor of two in the optimal guarantee.

How many voters can it take to hide this information? Section~\ref{sec:finite} gives explicit ballots for $d=1$. Even with all head-to-head totals and exactly $n$ voters, distortion has order $\min\{n,\sqrt{m\log m}\}$. The leading constant for unlimited electorates is already sharp whenever $n/\sqrt{m\log m}$ tends to infinity. For fixed $d\ge2$, $n=\lceil m^{(d-1+1/(d-1))/2}\rceil$ voters already suffice for the leading constant. For smaller electorates Theorem~\ref{th:population} determines the limit at $n\asymp\sqrt m$ for every diverging order. In particular, on this scale the worst case even with full ballots is strictly easier than in the limit $n/\sqrt m\to\infty$.

\subsection{Sampling the electorate}

Each draw independently samples a ballot uniformly with replacement and omits the voter identifier. For that draw specify at most $d$ positions and read the names occupying them. The welfare in the denominator averages over sampling as well as winner randomization. The electorate is fixed throughout and can be arbitrarily large.

Write $S(m,T)$ for the infimum worst-case distortion with $T\ge1$ draws and all positions available. The electorate size is known. Define $R=\sqrt m/T$ and $\log_+R=\max(0,\log R)$.

\begin{theorem}[Number of sampled ballots]\label{th:sample}
Uniformly over sample sizes, $S(m,T)=\Theta(\sqrt{m(1+\log_+ R)})$. More precisely,
\[
 S(m,T)\sim
 \begin{cases}
   \sqrt{m\log m/2} & T=1,\\
   \sqrt{(m/2)\log R} & T\ge2,\ R\to\infty,\\
   2\sqrt{Cm} & R\to0 .
 \end{cases}
\]
The last equivalent holds if and only if $T/\sqrt m\to\infty$. For each fixed $\tau>0$ one has
\[
              \liminf_{m\to\infty} S(m,\lceil\tau\sqrt m\rceil)/(2\sqrt{Cm})>1.
\] The upper bounds are constructive. The first case needs just one position. The second uses only the first $O(\sqrt m)$ ranks of each draw.
\end{theorem}

For a fixed number $T\ge2$ of samples the leading expression is $\sqrt{m\log m}/2$. More generally $T=\lfloor m^\beta\rfloor$ with $0<\beta<1/2$ gives $\sqrt{m(1-2\beta)\log m}/2$. In particular
\[
           S(m,2)/S(m,1)\longrightarrow 1/\sqrt2 .
\]
The second ballot allows a rule to distinguish repeated names from isolated appearances. All further fixed numbers of draws give the same leading constant. The exact constant when $T$ is a fixed multiple of $\sqrt m$ remains open.

\subsection{Limits on positions and ballots}

Let $S(m,T,d)$ denote the optimal worst-case distortion when each of $T$ draws can reveal at most $d$ positions. Let $U(m,N)$ denote the analogous value when $N$ is the total number of reads. A read can start a fresh draw or return to any previous draw. Repeating a position on the same draw gives the same answer, which can be cached. In both models the procedure can use every answer so far to choose the next question. All upper bounds below are attainable with the requested positions chosen before the answers arrive. The winner may of course depend on the answers.

One example illustrates why the distinction matters. Consider $T$ of order $\sqrt m$. Then
\[
 \frac{S(m,T,d)}{\sqrt m}
       \asymp \max\left\{1,\min\left\{\sqrt{\log m},
                         \left(\frac{\log m}{d}\right)^{2/3}\right\}\right\}.
\]
In particular, $\Theta(\log m)$ positions per voter are necessary and sufficient in order for $O(\sqrt m)$ distortion. Exact tables need only order $\sqrt{\log m}$. At $d$ of that latter order, sampling $\Theta(\sqrt m)$ voters incurs an additional factor of order $(\log m)^{1/3}$.

Here is the full formula. For use in the sampling results put
\begin{equation}\label{eq:params}
 \ell=\log m,\quad M=\sqrt{m\ell},\quad q=\ell/d,\quad
 T_0=\sqrt{mq},\quad r_T=1+\log_+(T/T_0),\quad
 B=\min\{\ell,(Rq^2)^{2/3}\}.
\end{equation}
As above, $R=\sqrt m/T$. All constants implicit in $\asymp$ are absolute.

\begin{theorem}[Ballots and positions]\label{th:both}
Uniformly for $T\ge2$ and $1\le d\le m$,
\begin{equation}\label{eq:front}
      \frac{S(m,T,d)^2}{m}\asymp
          \max\left\{1,\log_+ R,\ B,\ \frac{q}{d},\ \frac{q}{r_T}\right\}.
\end{equation}
The following statements give leading constants in several ranges.
\begin{enumerate}[label=(\roman*)]
\item If $Td^2=o(M)$ then $S(m,T,d)\sim M/\sqrt2$.
\item If $R\to\infty$ and $B=o(\log R)$ then
$S(m,T,d)\sim\sqrt{(m/2)\log R}$.
\item One has $S(m,T,d)\sim 2\sqrt{Cm}$ if and only if
\[
      \frac T{\sqrt m}\to\infty,\qquad
      \frac d{\sqrt{\log m}}\to\infty,\qquad
      \frac{d r_T}{\log m}\to\infty .
\]
\end{enumerate}
For $T=1$ the equivalent $M/\sqrt2$ holds at every $d$.
\end{theorem}

The first two terms of~\eqref{eq:front} are present even for complete draws. The fourth is forced by the exact tables. The other terms describe how sampling affects the value of links. For $T\le T_0$, $B$ gives the cost of observing repeated names when each voter reveals only a small part of the ballot. For $T>T_0$, increasing $T$ reduces the term $q/r_T$ only logarithmically. For example if $\sqrt\ell\ll d\ll\ell$, order $\sqrt m$ distortion requires $\log(T/T_0)=\Omega(\ell/d)$, and this rate suffices. Throughout, $a\ll b$ for positive sequences here means $a/b\to0$.

For fixed $c>0$ and $2\le T\le m^{1/2-c}$, the scale in parts (i) and (ii) is $Td^2\asymp M$. Below it by a diverging factor the one-draw equivalent holds. Above it by a diverging factor the complete-draw equivalent holds. For two draws the threshold in positions per draw is therefore $(m\log m)^{1/4}$. The inequalities in (iii) distinguish reaching the order $\sqrt m$ from recovering the leading constant.

\begin{theorem}[Total position reads]\label{th:budget}
Uniformly for $N\ge1$, $U(m,N)\asymp\sqrt{m(1+\log_+(\sqrt m/N))}$. More precisely,
\[
 U(m,N)\sim
 \begin{cases}
 M/\sqrt2 & N=o(\sqrt M),\\
 \sqrt{m\log(\sqrt m/N)}
       & N/\sqrt M\to\infty,\ N/\sqrt m\to0,\\
 2\sqrt{Cm} & N/\sqrt m\to\infty .
 \end{cases}
\]
The full-ranking equivalent holds if and only if $N/\sqrt m\to\infty$.
\end{theorem}

For $N=\lfloor m^\alpha\rfloor$ the limiting ratio $U(m,N)/M$ is $1/\sqrt2$ for $0\le\alpha\le1/4$ and $\sqrt{1/2-\alpha}$ for $1/4<\alpha<1/2$. The jump occurs because $m^{1/4}$ is still below the scale $(m\log m)^{1/4}$. At much larger budgets an important feature of the rule is that it can first choose a range of ranks by lottery, then use an allocation adapted to that range alone.

\subsection{How many draws replace a table?}

At large sample sizes there is a more precise answer. Define
\[
 I(x)=\tfrac12\big[(1+x)\log(1+x)+(1-x)\log(1-x)\big],\quad
 F(d,v)=dI(v/d),\qquad 0\le v\le d,
\]
with $0\log0=0$. A degree cost measured by this function determines how much of the exact-table guarantee can be recovered.

\begin{theorem}[Effective table order]\label{th:sharp}
For $x>0$ write
\[
       u_x=\max\{0\le v\le d:2F(d,v)\le x\},\qquad
       D(x)=2\sqrt{mV(\ell/(8u_x^2))}.
\]
Suppose $A=\log(T/\max\{T_0,\sqrt m\})\to\infty$. Then
\[
    (1-o(1))D(A+\min\{A,\log\ell\})
                  \le S(m,T,d)\le(1+o(1))D(A).
\]
The two expressions differ by a factor of at most $\sqrt2$ before the $o(1)$ terms. Put $B'=A+\min\{A,\log\ell\}$. The lower expression gives the sharp equivalent whenever
\[
             \limsup u_{B'}/\sqrt\ell\le 1/\sqrt8 .
\] If $a=\log(T/\sqrt m)$ satisfies $a/\log\log m\to\infty$, then
\[
                S(m,T,d)\sim 2\sqrt{m V\left(\frac{\log m}{8u_a^2}\right)}.
\]
\end{theorem}

Thus $u=u_a$ plays the role of the table order. For $a=o(d)$, $u\sim\sqrt{ad}$ by expansion at zero. For $a\ge d\log4$ one has $u=d$. All intermediate proportions are specified by the same formula. For example, at $d\asymp\sqrt{\log m}$ the sharp sample threshold for matching the tables, on the logarithmic scale, is
\begin{equation}\label{eq:threshold}
       S(m,T,d)\sim D_{m,d}
        \quad\Longleftrightarrow\quad
                  \liminf_{m\to\infty}\frac{\log(T/\sqrt m)}d\ge\log4 .
\end{equation}
Indeed above this threshold $u/d\to1$. If the threshold fails on a subsequence we can increase the sample size there to $\lceil\sqrt m e^{cd}\rceil$ for some fixed $0<c<\log4$ while retaining that subsequence, passing to a further one as necessary. The theorem then gives $u/d$ bounded away from one. Since $V$ is strictly increasing on positive arguments by Section~\ref{sec:recursion}, the resulting lower bound is strictly larger than the exact-table equivalent. This argument also proves necessity for sample sizes outside the range of Theorem~\ref{th:sharp}. These thresholds concern the quality of the welfare guarantee. The procedure need never estimate the individual table entries.

For a rule required to recover the exact-table equivalent even when it differs from the full-information equivalent, we also give the following computational guarantee.

\begin{theorem}[Sampling individual positions]\label{th:limited}
For every sequence $1\le d\le m$, a rule using $m^{1/2+o(1)}$ draws and at most $d$ positions per draw attains the equivalent in Theorem~\ref{th:main}. All positions can be chosen before receiving the first answer. The computation takes polynomial time in $m$.
\end{theorem}

An order-$d$ table determines the distribution of the names at any $d$ positions. This follows by interchanging names and positions in the specified entries. It can also simulate adaptive reads. Fix the random seed and a possible transcript. The probability of the transcript is a product over draws of probabilities of the exact entries specified on each draw, since the transcript forces the procedure to make those requests. These factors are determined by the tables, even if requests on different draws are interleaved. Thus $S(m,T,d)\ge D_{m,d}$ for all $T$.

\subsection{Related work}

Rank frequencies and interactions among ranks have a long history in the statistical analysis of permutations, including Diaconis~\cite{diaconis}. Boehmer et al.~\cite{positions} study the elections consistent with a position matrix and the related computational questions. We ask for a welfare guarantee simultaneously over all consistent elections.

Boutilier et al.~\cite{bout} and Ebadian et al.~\cite{ekps} study the approximation of welfare from ordinal preferences. In particular~\cite{ekps} establishes orders $\sqrt m$ for arbitrary randomized rules and $\sqrt{m\log m}$ under strategyproofness in the unit-sum model. The companion paper~\cite{ratios} derives both leading constants with full rankings, answering the question about the unrestricted constant in~\cite[Appendix E.1]{ekps}. It also gives the unit-sum equivalent for individual rank counts, with or without head-to-head totals. Its construction across utility scales uses the cyclic adjustment below. Here we give self-contained proofs of the one-name and full-ranking endpoints in a single formula for all orders. Ebadian et al.~\cite{computational} address computation of an optimal lottery on a given instance.

Gross, Anshelevich and Xia~\cite{twoagree} and Fain et al.~\cite{fain} study how many voters a procedure needs in metric voting. Here preferences have a unit budget and ballots are sampled from an arbitrary fixed election. A sample can supply several entries of one ranking. The upper bound uses these entries together. The lower bound allows the entire ranking, including the names below the positions used to assign utility.

Ge et al.~\cite{momentqueries} study how the number of comparisons per voter affects welfare and identification of moments in a linear utility model. Our observations specify positions in rankings, and the unit budgets impose no common feature representation.

Another way to reduce a ranking profile is to retain only the top $t$ names on each ballot~\cite{bhls}. That format keeps links among the reported names and loses all lower ranks. The ratio results here use tables covering every rank and vary how many names can be located together on a single ballot.

Anagnostides, Fotakis and Patsilinakos~\cite{metric} study high-probability guarantees under metric preferences. Mandal, Shah and Woodruff~\cite{msw} study communication limits in voting, permitting messages based on numerical utilities. The query models of Amanatidis, Filos-Ratsikas and Voudouris~\cite{afv} and Bhaskar, Kumar and Pyne~\cite{bkp} also use cardinal information. Our restrictions concern independent sampling from an arbitrary fixed electorate and the positions readable on each draw. The sample bound on the ratio uses expectation before division. Our approach to constructing indistinguishable tables is related to moment matching in statistical estimation~\cite{wu}.

\subsection{Proof ideas and organization}

Given a candidate at rank $j$, substantial lottery mass on the preceding names can offset the entire contribution of that voter to a welfare shortfall. With a table of order $d$ we can evaluate a polynomial of degree $d-1$ in a sum over those names, conditional on the candidate and rank. We construct such a polynomial that stays large near zero but costs little on average across a long ballot. Its extremal values yield the factor $1/d^2$ inside the square root.

For the reverse bound we construct ballots with a block of ranks occupied by a random subset of candidates from a large group. A designated candidate can have a much better chance than others to occupy a position alone in that block. When it does, we may allocate utility through its position without raising the welfare of any other group member. Two probability constructions match all the observable joint counts, while differing in this chance of isolation. The same polynomial gives the exact isolation probability needed for the upper bound. The first few positions, which may behave differently from the block, account for the finite recursion in~\eqref{eq:V}.

Section~\ref{sec:samples} treats two different statistical problems. Above the square-root scale, an online update uses the fact that a name with enough weight has zero remaining shortfall. Below that scale, a match between two sampled lists can protect a frequent name unless many names above it were also likely matches. In the latter case those names themselves provide the guarantee. A lower bound hides a distinguished name in lists whose other entries have never been seen. The proof compares likelihoods even on histories where that name occurs unusually often.

Section~\ref{sec:trade} shows how repetition interacts with reading depth, using a lower bound that permits adaptive reads. Sections~\ref{sec:match} and~\ref{sec:lower} give the exact-table lower bound. Section~\ref{sec:variation} shows how changing a few first-rank probabilities forces large relative changes in the weights of certain later names. This proves the strict gap at any fixed multiple of $\sqrt m$ complete draws. Section~\ref{sec:sharp} uses a first sample to choose names for a polynomial test. It derives the leading equivalent for large samples and completes the general order proof by comparing two polynomial estimates with opposite exponents. Theorems~\ref{th:main}--\ref{th:limited} have self-contained proofs. Section~\ref{sec:finite} addresses a separate question, the number of voters in the underlying electorate when aggregate tables are given exactly. Section~\ref{sec:separate} describes the structure forced by high distortion and determines when it can coexist with almost total uncertainty about the top set.

\section{The one-ballot recursion}\label{sec:recursion}

Suppose the amount remaining before position $j$ is $z=1-X_{j-1}$ and the value from the next position onward is $v$ per unit of squared remaining mass. By scaling the list, the optimal return is
\[
                z^2\max_{0\le u\le1}
                    \{u(1-u)/j+v(1-u)^2\}.
\]
If $v\ge1/(2j)$ the maximum is $v$ at $u=0$. Otherwise the optimum has $0<u<1$ and the value is $1/(4j(1-jv))$. In the latter case the new value is less than $1/(2j)$, so all the preceding positions also have interior solutions. This proves the recursion for positive $L$ and shows that the optimizing finite list has positive residual. The function $V$ is nondecreasing and one-Lipschitz by~\eqref{eq:V}. It is strictly increasing on positive arguments, since using the same optimizing list at any larger argument increases the terminal return by a positive amount.

For completeness, let $Y$ be exponential of mean one and $x_j^*=\E[(Y/(1+Y))^j]$, $j\ge0$. The list beginning at $j=1$ sums to one. Integration by parts gives $x_{j-1}^*-2x_j^*+x_{j+1}^*=x_j^*/j$. Telescoping this identity and then summing the resulting differences gives
\[
           D_i^*=\sum_{j\ge i}x_j^*/j=x_{i-1}^*-x_i^*,
              \qquad iD_i^*=1-X_i^* .
\]
In particular the linear variation of $\sum_j x_j(1-X_j)/j$ at $x^*$ vanishes. Its negative quadratic part has magnitude
\[
        \sum_j x_j X_j/j=
        \frac12\sum_j x_j^2/j+\frac12\sum_j X_j^2/(j(j+1))
\]
by summation by parts. Thus the stationary list maximizes the expression, and its truncations approach the maximum. Scaling the list gives $V(0)=\tfrac12\sum_j x_j^*/j=\tfrac12\E\log(1+Y)=C$. For any $L>0$, stop this list at an index $r$ with $1/(2(r+1))<L$. The remaining contribution is at most $(1-X_r^*)^2/(2(r+1))$ by summing the right-endpoint rectangles under a line of slope $-1$. The terminal reward strictly improves it. Hence $V(L)>C$, proving all the properties used in Corollary~\ref{cor:regimes}.

\subsection{How quickly does the leading constant improve?}\label{sec:accuracy}

For $\epsilon>0$ let $c_\epsilon$ be the unique positive number satisfying
\[
              V(1/(8c_\epsilon^2))=C(1+\epsilon)^2 .
\]
Thus for an arbitrary sequence of table orders, the limiting upper ratio of distortion to $2\sqrt{Cm}$ is at most $1+\epsilon$ exactly when $\liminf d/\sqrt{\log m}\ge c_\epsilon$. This follows by monotonicity, continuity and Theorem~\ref{th:main}. The effective order of Theorem~\ref{th:sharp} can replace $d$ wherever that theorem gives an equivalent.

\begin{proposition}[Precision of the leading constant]\label{prop:accuracy}
As $c\to\infty$ and $\epsilon\downarrow0$, respectively,
\[
 V(1/(8c^2))-C\sim \pi e\,e^{-8c},\qquad
 c_\epsilon=\tfrac18\left(\log(1/\epsilon)+\log\frac{\pi e}{2C}\right)+o(1).
\]
These are statements about the limiting curve, with $m$ taken to infinity first.
\end{proposition}

\begin{proof}
Write $G=2C$ and suppress the stars on the infinite list and its differences. Doubling the recursion gives the maps $t\mapsto1/(2j-j^2t)$. These are the steps in the classical continued fraction for the Euler--Gompertz constant $G$ \cite[Corollary~2]{gompertz}. We need the effect of changing its terminal value. Define
\[
 P_0=0,\quad P_1=1,\quad Q_0=1,\quad Q_1=2,\qquad
 U_j=2U_{j-1}-\tfrac{j-1}{j}U_{j-2}\quad(j\ge2,\ U=P,Q).
\]
For $r\ge1$ the composition from $j=r$ back to $1$ is
\[
                  \frac{P_r-rt P_{r-1}}{Q_r-rt Q_{r-1}} .
\]
Indeed this is true for $r=1$, and substituting $1/(2(r+1)-(r+1)^2t)$ proves the next step. At $L=1/(2r)$ the step at $r$ fixes $2L$, so setting $t=1/r$ gives exactly $2V(L)$. The denominators are positive since $Q_r$ increases strictly by induction.

The recurrence gives $P_rQ_{r-1}-P_{r-1}Q_r=1/r$. Also $GQ_r-P_r=D_{r+1}$ by the initial values $D_1=G,\ D_2=2G-1$ and the same recurrence from $r(D_r-D_{r+1})=x_r=(r-1)D_{r-1}-rD_r$ for $r\ge2$. Therefore
\begin{equation}\label{eq:terminal}
  2V(1/(2r))-G=\frac{x_r}{r(Q_r-Q_{r-1})},\qquad
  Q_rD_r-Q_{r-1}D_{r+1}=\frac1r .
\end{equation}

We give the integral estimates explicitly, since we also need the list later. They are
\begin{equation}\label{eq:moments}
     x_r\sim \sqrt{\pi e}\,r^{1/4}e^{-2\sqrt r},\qquad
     D_r\sim \sqrt{\pi e}\,r^{-1/4}e^{-2\sqrt r}.
\end{equation}
Set $s=\sqrt r$, $u=1+Y$ in the defining expectations. Both integrals have the factor $e\, e^{-u}(1-1/u)^{r-1}\,\dd u$ on $u\ge1$, multiplied by $1-1/u$ and $1/u$, respectively. On $s/2\le u\le 2s$ put $z=(u-s)/\sqrt s$. Uniformly there,
\[
 -u+(r-1)\log(1-1/u)=-2s-z^2s/u-s^2/(2u^2)+O(1/s).
\]
After extracting $e^{-2s}$ the exponential is dominated by a constant times $e^{-z^2/2}$ and tends to $e^{-z^2-1/2}$. The two multipliers, the second scaled by $s$, are bounded there and tend to one. The tails are negligible. Indeed $u+(r-1)/u$ is at least $5s/2-O(1)$ on both tails and has derivative at least $3/4$ on the right. The Jacobian $\sqrt s$ and the Gaussian integral give~\eqref{eq:moments}.

Now the second identity of~\eqref{eq:terminal} gives
\[
 \frac{Q_r}{D_{r+1}}-\frac{Q_{r-1}}{D_r}
           =\frac{1}{rD_rD_{r+1}}
           \sim\frac{e^{4\sqrt r}}{\pi e\sqrt r}.
\]
The last expression is asymptotic to the successive difference of $e^{4\sqrt r}/(2\pi e)$. Summing and using~\eqref{eq:moments} gives $Q_r\sim r^{-1/4}e^{2\sqrt r}/(2\sqrt{\pi e})$. In particular $Q_{r-1}x_r\to1/2$. The same identity then gives
\[
    r D_r(Q_r-Q_{r-1})=1-Q_{r-1}x_r\longrightarrow\tfrac12 .
\]
It follows that $V(1/(2r))-C\sim x_r D_r\sim\pi e\,e^{-4\sqrt r}$. Taking $r=\lfloor4c^2\rfloor$ and squeezing between $r$ and $r+1$ gives the first assertion. For the second use $(1+\epsilon)^2-1\sim2\epsilon$.
\end{proof}

The inverse also yields a tradeoff for sampled ballots. Write $a=\log(T/\sqrt m)$ and $\ell=\log m$.

\begin{corollary}[Sample size for a prescribed precision]\label{cor:precision}
Fix $\epsilon>0$ and let $d=o(\ell/\log\ell)$. Set $h=c_\epsilon\sqrt\ell$ and $b=2d I(\min\{h/d,1\})$. Then
\[
 \limsup\frac{S(m,T,d)}{2\sqrt{Cm}}\le1+\epsilon
 \quad\Longleftrightarrow\quad
 \liminf\frac d h\ge1\quad\text{and}\quad\liminf\frac a b\ge1 .
\]
For example, with $\sqrt\ell\ll d\ll\ell/\log\ell$, the second condition reduces to $\liminf ad/\ell\ge c_\epsilon^2$.
\end{corollary}

\begin{proof}
The first condition is necessary by table simulation. Assuming it, put $w=\min(h,d)\sim h$. Since $I(x)\ge x^2/2$ by its second derivative, $b\ge w^2/d\gg\log\ell$. If $\liminf a/b\ge1$, Theorem~\ref{th:sharp} applies. For each fixed $0<\rho<1$, convexity gives $2d I(\rho w/d)\le\rho b\le a$ eventually. Thus $\liminf u_a/h\ge1$ and the equivalent gives sufficiency.

Otherwise, along a subsequence increase the number of draws to $\lceil\sqrt m\exp((1-\delta)b)\rceil$ for a fixed $0<\delta<1$ such that this is an increase. The theorem again applies. The function $I(\rho x)/I(x)$ on $0<x\le1$ extends continuously to $x=0$ with value $\rho^2$, jointly for $1/2\le\rho\le1$. For some fixed $\rho<1$ close enough to one, this ratio everywhere exceeds $1-\delta/2$. Thus even the increased sample size gives effective order at most $\rho w$, proving necessity. Finally $I(x)\sim x^2/2$ at zero gives the example.
\end{proof}

\section{A voting rule from the tables}\label{sec:upper}

Let $y$ be a nonnegative vector on the candidates, of total mass $\lambda$. It need not sum to one. On a ballot with name $a$ at rank $j$, let $Y_j$ be the mass of the first $j$ names. If the voter's utilities are $u$, then
\begin{equation}\label{eq:short}
       u_a-\sum_b y_b u_b \le \frac{(1-Y_j)_+}{j}.
\end{equation}
Indeed $u_a\le1/j$, and all the names through position $j$ are worth at least $u_a$. If the mean shortfall is at most $b$ for each name, adding uniform mass $mb$ covers it, since uniform selection guarantees $1/m$ welfare. Normalizing this measure gives distortion at most $\lambda+mb$.

We construct upper bounds on the right side of~\eqref{eq:short} whose ballot means can be calculated from the tables. We first explain the polynomial used to do this.

\subsection{The polynomial}

For an integer $s\ge1$ and $p=\sin^2\phi$ with $0\le\phi\le\pi/2$, put
\[
       P_s(p)=\frac{\sin^2(s\phi)}{s^2\sin^2\phi},\qquad P_s(0)=1 .
\]
This is the normalized Fej\'er kernel at angle $2\phi$. In particular it is a polynomial in $p$ of degree $s-1$ by the expansion
\[
       P_s(p)=s^{-2}\left(s+2\sum_{h=1}^{s-1}(s-h)\cos(2h\phi)\right),
                       \qquad \cos(2\phi)=1-2p.
\]
The expansion follows by squaring the modulus of a geometric sum. We will use
\begin{equation}\label{eq:kernel}
 0\le P_s(p)\le \min\{1,1/(s^2 p)\},\qquad
 P_s(p)\ge 1-(s^2-1)p/3 .
\end{equation}
The first bound follows from the geometric sum and the definition. The second follows from $1-\cos(2h\phi)=2\sin^2(h\phi)\le2h^2p$ and summation of the powers of $h$.

\subsection{A computable upper bound for each rival}

Set
\[
    r=\begin{cases}
       0 & d^4\le\lceil\log_2(2m)\rceil,\\
       \lfloor\sqrt d\rfloor-1 & \text{otherwise},
    \end{cases}
    \qquad D=d-r,\qquad
    J=\min\{m,\lceil\sqrt m\rceil\lceil\log_2(2m)\rceil\}.
\]
On each ballot let $a_j$ be its $j$th name. Use the right side of~\eqref{eq:short} as the charge $b_j$ at positions $1,\ldots,r$, and put $b_j=0$ for $j>J$. Ignoring the latter positions costs at most $1/J$ in the average shortfall of any rival. Write $R=(1-Y_r)_+$ for the residual after the initial positions, with $Y_0=0$. If $R=0$ all further charges vanish.

For $R>0$ and $r<j\le J$, define
\[
 z_j=\min\{y_{a_j}/R,1\},\qquad c_j=4z_j(1-z_j),\qquad S_j=\sum_{r<i<j}c_i,
 \qquad s_j=\min\{D,\lfloor\sqrt{1+3j/4}\rfloor\}.
\]
The coefficient $c_j$ lies in $[0,1]$. Charge
\begin{equation}\label{eq:charge}
      b_j=\frac{R(1-z_j)}{j}\,
                 P_{s_j}(S_j/j) .
\end{equation}
When $s_j=2$ the polynomial is simply $1-S_j/j$. The expected charge uses the conditional mean of the sum of the earlier $c_i$ given the initial positions and the name at $j$.

\begin{lemma}[Observable charges]\label{lm:visible}
For $j\le J$ the charge dominates~\eqref{eq:short}'s right side. For any fixed $y$, the expected charge $b_a(y)$ at the position of candidate $a$ is determined by the order-$d$ tables.
\end{lemma}
\begin{proof}
Since $s_j^2-1\le3j/4$, inequality~\eqref{eq:kernel} gives
\[
 (1-z_j)P_{s_j}(S_j/j)
 \ \ge\ (1-z_j-S_j/4)_+
 \ \ge\ \left(1-z_j-\sum_{r<i<j}y_{a_i}/R\right)_+ .
\]
The last step uses $c_i\le4y_{a_i}/R$. This proves domination.

Fix $j$ and the first $r$ names. The event $a_j=a$ and the values of these first names require at most $r+1$ specified ranks. Each monomial of $S_j$ through degree $s_j-1$ can be expanded as a sum of products involving at most $s_j-1$ additional positions. Averaging each product requires at most $r+s_j\le d$ rank coordinates. For the first $r$ positions themselves the charge uses only those positions. All these expectations can be read by summing table entries.
\end{proof}

\subsection{Summing the charges}

We need a deterministic bound on a list of numbers in $[0,1]$. Its dependence on the lower end of the list will keep errors small when $d$ grows.

\begin{lemma}\label{lm:sum}
With $c_j,S_j,s_j$ as above,
\[
 \sum_{j=r+1}^J\frac{c_j}{j}
         P_{s_j}(S_j/j)
 \ \le\ \frac{\log J+1}{D^2}
           +\frac{32\log(r+2)+2}{r+1}.
\]
\end{lemma}
\begin{proof}
When $s_j<D$ we have $s_j^2\ge3j/16$. By the two upper bounds in~\eqref{eq:kernel} the summand is at most
\[
                    \frac{8c_j}{j(1+S_j)} .
\]
Write $R_0=r+1$, $S=S_j$, $c=c_j$ and $A(S)=\log(1+R_0/(1+S))$. Since $j\ge R_0+S$ and $c\le1$, the inequality $\log x\ge 1-1/x$ gives
\[
 A(S)-A(S+c)\ge
 \frac{R_0 c}{(1+S+c)(1+R_0+S)}
 \ge \frac{R_0 c}{4(1+S)j}.
\]
The decreases on all steps sum to at most $A(0)=\log(r+2)$. Hence the steps with $s_j<D$ cost at most $32\log(r+2)/(r+1)$.

When $s_j=D$ and $S<1$, the summand is at most $c/R_0$. The total of these $c$ is at most two, including a possible crossing step. For $s_j=D$ and $S\ge1$ the summand is at most $c/(D^2 S)$. Now
\[
 \frac cS-\log\frac{S+c}{S}
 \le \frac{c^2}{S(S+c)}\le \frac1S-\frac1{S+c}.
\]
Thus $c/S$ is bounded by the increase of $\log S-1/S$. These increases sum to at most $\log J+1$, since the final mass is at most $J$.
\end{proof}

Put $\Lambda=\log m/(8d^2)$. For any probability vector $q$ on the candidates, take $y=\lambda q$. We claim
\begin{equation}\label{eq:response}
             \lambda\sum_a q_a b_a(y)\le V(\Lambda)+o(1+\Lambda).
\end{equation}
Indeed the charges can all be evaluated on the same profile by Lemma~\ref{lm:visible}. On any one ballot, take $x_j=\min(y_{a_j},(1-Y_{j-1})_+)$ through the first $r$ positions. Then
\[
 \sum_{j=1}^r y_{a_j} b_j=\sum_{j=1}^r x_j(1-X_j)/j,\qquad R=1-X_r.
\]
In~\eqref{eq:charge}, $y_{a_j}R(1-z_j)=R^2 c_j/4$. The remaining sum therefore costs at most $R^2(\Lambda+o(1+\Lambda))$ by Lemma~\ref{lm:sum}. To see the asymptotics explicitly, $\log J=(\log m)/2+O(\log\log m)$. When $d^4\le\lceil\log_2(2m)\rceil$ we have $D=d$ and the bounded error is negligible compared with $\Lambda$. Otherwise $D/d\to1$ and $r\to\infty$, so the second error term tends to zero. The definition of $V$ gives~\eqref{eq:response}.

\subsection{Selecting the lottery}

We give an explicit iteration so that the voting rule does not have to optimize over profiles consistent with the tables. For each integer $\lambda$ from $1$ to $m$, start with weights $w_a=1$ and repeat the following $T=m^3$ times.
\begin{enumerate}[label=\arabic*.]
\item Normalize the weights to a distribution $q$. Record the vector $y=\lambda q$.
\item Compute all $b_a(y)$ and round each up to the nearest multiple of $1/m$, obtaining $g_a$.
\item Multiply each weight $w_a$ by $1+g_a/m$.
\end{enumerate}
Write bars for averages over rounds. Set $b=\max_a\bar g_a+\one_{\{J<m\}}/J$ and give candidate $a$ probability
\begin{equation}\label{eq:lottery}
                          \frac{\bar y_a+b}{\lambda+mb}.
\end{equation}
Use the trial with smallest $\lambda+mb$, breaking ties in favor of smaller $\lambda$. Inequality~\eqref{eq:short} holds in each round for every utility profile with the given data. Averaging gives the advertised certificate $\lambda+mb$.

To bound the certificate, note that $0\le g_a\le 2$. Each round increases the logarithm of total weight by at most $\sum_a q_a g_a/m$, while the log weight of each individual name increases by at least $g_a/m-2/m^2$. Comparing final weights proves
\[
   \max_a\bar g_a\le\frac1T\sum_{\text{rounds}}\sum_a q_a g_a+
            \frac2m+\frac{m\log m}{T}.
\]
This also gives an explicit finite bound. Put
\[
 L=\frac{\log J+1}{4D^2}+\frac{32\log(r+2)+2}{4(r+1)}.
\]
The ballot calculation preceding~\eqref{eq:response} gives $\sum_a y_a b_a(y)\le V(L)$ before rounding. Since rounding adds at most $1/m$ to the weighted mean under $q$, the selected price is at most
\begin{equation}\label{eq:tableprice}
 \min_{\lambda=1,\ldots,m}\left\{\lambda+\frac{m V(L)}{\lambda}\right\}
       +3+\frac{m^2\log m}{T}+\frac{m\one_{\{J<m\}}}{J}.
\end{equation}
Here $L=\Lambda+o(1+\Lambda)$, so $V(L)=V(\Lambda)+o(1+\Lambda)$ since the slope of every affine function in~\eqref{eq:V} lies in $[0,1]$. Take the integer nearest $\sqrt{m V(\Lambda)}$, which lies in the trial range for large $m$. Since $m/J=o(\sqrt m)$ and $V(\Lambda)\ge\max\{C,\Lambda\}$, this gives the required upper bound.

\paragraph{One round.}
Take the three ballots $abc,acb,cab$ with equal probabilities, $d=1$ and $\lambda=1$. Here $r=0$, $J=3$ and all $s_j=1$. At the initial uniform weights the charge at rank $j$ is $2/(3j)$. Its means for $a,b,c$ are $5/9,7/27,11/27$. Rounding these means gives $2/3,1/3,2/3$, so the next weights are proportional to $11,10,11$. Rounding separately on each ballot would leave the first mean at $5/9$ and would miss the prescribed update.

For clarity, polynomial time refers to explicitly listed tables, including zero entries. The expansion in Lemma~\ref{lm:visible} uses $m^{O(d)}$ arithmetic operations, polynomial in the table size since even one table has $m!/(m-d)!$ cells. The weight multipliers are rational with denominator $m^2$, giving polynomial bit length throughout. Within each round powers of linear sums through order $d$ and the rational polynomial coefficients in~\eqref{eq:kernel} require only polynomial bit length as well. This follows directly by writing the finite expansion over a common denominator obtained as the product of its term denominators. The same argument applies to averaging the rounds. The algorithm gives a complexity bound. Much shorter iterations can be tested with the same a posteriori guarantee in~\eqref{eq:lottery}.

\section{How many ballots have to be read?}\label{sec:samples}

\subsection{Using a sample larger than the square-root scale}

We first give an update that exploits a special feature of~\eqref{eq:short}. Once $y_a\ge1$, every ballot certifies zero shortfall for $a$. We can therefore use a regularizer with bounded slope even when the comparison vector puts all its mass on a single name.

Put $\phi(x)=x^2/2$ on $[0,2]$ and $\phi(x)=2x-2$ above two. Write $\Phi(y)=\sum_a\phi(y_a)$. At step $t$, before seeing the next vector $Z_t$, choose
\[
 y_t\in\arg\max_{y\ge0,\ \sum_a y_a=\lambda}
       \left\{\eta\left\langle\sum_{s<t} Z_s,y\right\rangle-\Phi(y)\right\}.
\]
Suppose $Z_{t,a}=0$ whenever $y_{t,a}\ge1$, and $\eta\|Z_t\|_\infty\le1$. Then for every name $a$,
\begin{equation}\label{eq:online}
 \lambda\sum_{t=1}^T Z_{t,a}
 \le\sum_{t=1}^T\langle y_t,Z_t\rangle+
 \frac{2\lambda}{\eta}+\frac\eta2\sum_{t=1}^T\|Z_t\|_2^2 .
\end{equation}
Indeed the increase in the maximized objective after adding $Z_t$ is at most
\[
 \eta\langle y_t,Z_t\rangle+
 \sup_{z\ge0}\big\{\eta\langle z-y_t,Z_t\rangle-
    \Phi(z)+\Phi(y_t)+\langle\nabla\Phi(y_t),z-y_t\rangle\big\}
\]
by first-order optimality. At a nonzero update the unconstrained quadratic maximizer in that coordinate is at most two and clipping at zero can only decrease the value. The linear continuation above two gives no further gain. The supremum is thus at most $\eta^2\|Z_t\|_2^2/2$. Sum and test the final maximum at $\lambda e_a$, whose penalty is at most $2\lambda$. This proves~\eqref{eq:online}.

For actual ballots the regularizer may switch to linear at one, with slope one. Indeed $0\le Z_{t,a_j}=(1-Y_j)_+/j\le(1-y_{t,a_j})_+$, so $y_{t,a_j}+\eta Z_{t,a_j}\le1$ at nonzero updates for $0<\eta\le1$. The proof replaces $2\lambda/\eta$ in~\eqref{eq:online} by $\lambda/\eta$.

\begin{proposition}[A finite sample guarantee]\label{prop:finite}
Fix $0<\eta\le1$ and read the first $1\le J\le m$ positions. Set all other charges to zero. Start at $v=0$ and for $j=J,\ldots,1$ replace
\[
 a=v+\eta/(2j^2),\qquad
 v\ \longleftarrow\
 \begin{cases}
 a & 2ja\ge1,\\
 1/(4j(1-ja)) & 2ja<1.
 \end{cases}
\]
Call the result $V_{J,\eta}$. With $\lambda=\sqrt{mV_{J,\eta}}$ there is a rule of distortion at most
\begin{equation}\label{eq:samplefinite}
 2\sqrt{mV_{J,\eta}}+m/(T\eta)+m\one_{\{J<m\}}/(J+1).
\end{equation}
\end{proposition}
\begin{proof}
As in~\eqref{eq:response}, cut off the mass along the ballot when it reaches one. At residual mass one, putting $x$ on rank $j$ contributes $x(1-x)/j$ to $\langle y_t,Z_t\rangle$ and $\eta(1-x)^2/(2j^2)$ to the quadratic error. The remaining terms scale by $(1-x)^2$. Maximizing $x(1-x)/j+a(1-x)^2$ gives the stated recursion. Thus the inner product plus the quadratic error is at most $V_{J,\eta}$ on every draw.

Write $\bar y=T^{-1}\sum_t y_t$. The online inequality and conditional expectation of~\eqref{eq:short} give for every rival $a$ and true mean utilities $w$
\[
 w_a\le \E\langle\bar y,w\rangle+\beta,\qquad
 \beta=V_{J,\eta}/\lambda+1/(T\eta)+\one_{\{J<m\}}/(J+1).
\]
Normalize $\bar y+\beta\one$ to obtain the lottery. Its total mass gives~\eqref{eq:samplefinite} since the entries of $w$ sum to one.
\end{proof}

In particular $V_{J,\eta}\le C+\eta$ since $\sum_{j\ge1}j^{-2}<2$. For $T/\sqrt m\to\infty$ take $J=m$ and $\eta=(\sqrt m/T)^{1/2}$. This proves the third equivalent in Theorem~\ref{th:sample} using the full-ranking lower bound of Section~\ref{sec:lower}. With $T$ comparable to $\sqrt m$ a fixed step suffices for the order. The finite guarantee permits optimizing the step before reading any data. The program \texttt{examples/ballot\_sample.py} implements this rule and the list intersection rule below.
\subsection{When only a few ranks can be read}

We prove Theorem~\ref{th:limited}. Return to the original switch at two. Here we use a signed estimate of the polynomial charge on a sampled ballot.
In this implementation alone use the integer $\ell=\lceil\log_2(2m)\rceil$ in place of the natural logarithm. Reduce $d$ if necessary to $\lceil\ell^{2/3}\rceil$. Both the old and the reduced arguments of $V$ then tend to zero whenever this reduction takes effect. The function $V$ is $1$-Lipschitz by~\eqref{eq:V}. Use $r,D,J,s_j$ from the charge construction at the resulting order. Put
\[
 \lambda=\left\lceil\sqrt{mV(H_m/(8d^2))}\right\rceil,\quad
 B=1+(\ell+1)8^d,\qquad
 T=\lceil\sqrt m\rceil B^2\ell^3 .
\]
Replacing $\log m$ by $H_m$ changes $V$ by $O(1/d^2)$, negligible relative to $V$ whether $d$ stays bounded or grows.

Use the update above, with $q=y/\lambda$. Sample a rank $j\le J$ with probability $1/(jH_J)$ and draw one ballot. We construct a vector $X$ supported only at the name $a_j$.

For $j\le r$ read through rank $j$ and set $X_{a_j}=jH_J b_j$ using the exact charge. Otherwise read the first $r$ names and the name at $j$. Sample $s_j-1$ positions independently and uniformly with replacement from $r+1,\ldots,j-1$. When the interval is empty skip these questions, put all $U_i=0$ and keep the empty product equal to one. Otherwise let
\[
       U_i=\frac{j-r-1}{j}c_{\text{position drawn at step }i}.
\]
For a fixed ballot the $U_i$ have mean $S_j/j$ and lie in $[0,1]$. The draws are independent even when two of them happen to choose the same position. With $P_{s_j}(x)=\sum_h A_h x^h$, use
\[
       X_{a_j}=H_J R(1-z_j)\sum_{h=0}^{s_j-1} A_h\prod_{i=1}^h U_i,
\]
taking zero when $R=0$. At most $r+s_j\le d$ positions have been used. All requests are independent of the weights. The multiplication by the reciprocal sampling probability gives $\E[X_a\mid q]=b_a(y)$.

Round $X$ to the nearest multiple of $1/m$ coordinatewise, obtaining $Z$. The estimate obeys the following bounds.
\begin{equation}\label{eq:sparseupdate}
       |Z_a|\le B,\qquad \sum_a Z_a^2\le B^2 .
\end{equation}
Indeed the coefficient norm (sum of absolute coefficients) of $\cos(2h\phi)$ as a polynomial in $x=\sin^2\phi$ is at most $7^h$. The first two norms are $1,3$, and the cosine recursion bounds each next norm by six times the last plus the preceding one. The normalized nonnegative combination defining $P_s$ thus has coefficient norm at most $7^s$. Only one coordinate can contribute. Finally $Z_a$ can be nonzero only if $y_a<1$, whether the charge uses the initial ranks or the polynomial.

Take $\eta=1/(B^2\ell)$ in~\eqref{eq:online}. After division by $T$ the errors total $O(\lambda/(\sqrt m\,\ell^2)+1/\ell)=o(1)$. Rounding costs at most $\lambda/m$ in the normalized comparison, and the tail after $J$ costs at most $\lambda/J$. The latter is $o(1)$ as $\lambda=O(\sqrt{m\log m})$. Using~\eqref{eq:response} and taking expectations as before gives
\[
 w_a\le \E\langle\bar y,w\rangle+
       \frac{V(\Lambda)+o(1+\Lambda)}{\lambda},
 \qquad\Lambda=\log m/(8d^2).
\]
Mix $\bar y/\lambda$ equally with uniform choice to obtain the claimed equivalent.

For the switch at two, implement the update by subtracting a common scalar from the cumulative scores scaled by $\eta$ and clipping below at zero. Choose the scalar for sum $\lambda$, subject to every resulting entry being at most two. If the sum is too small at the smallest allowed scalar, add the residual to one maximizing entry. These are precisely the slope conditions for $\Phi$. Sorting suffices. The estimates rounded to multiples of $1/m$ give rational scores with polynomial bit length, and the recursion for $V$ at the rational argument uses only a polynomial number of fractional linear operations. Here $B=m^{o(1)}$. Rational sampling takes expected polynomial time, or truncate each rejection sampler after enough attempts to make total failure probability at most $m^{-3}$ and use uniform choice on failure. The uniform component already guarantees welfare at least $1/(2m)$.

\subsection{Intersections replace deep rank information}

We prove the first two upper bounds in Theorem~\ref{th:sample}. A lottery of mass $D$ means a nonnegative vector summing to $D$, normalized only at the end. It suffices to cover every rival's mean utility by the expected welfare of such a vector. Whenever we give only an upper bound on the mass, fill any shortfall with uniform mass to reach that deterministic bound on every outcome. Several terms of masses $D_i$ can use the same sample. Alternatively choose term $i$ with probability $D_i/\sum_j D_j$ in advance and carry out just its sampling plan. This gives the same expected lottery and requires only that each plan separately fit the budgets. In particular it never requires taking an expectation of a ratio with a random denominator.

Take $R\ge1$. Put $h=\lceil\sqrt m\rceil$ for $T=1$ and $h=\lceil\sqrt R\rceil$ otherwise. Let $W_H$ be the welfare obtained by choosing rank $j\le h$ with probability $1/(jH_h)$ on one fresh ballot. A rival at such a rank with utility $u$ contributes at most $\sqrt{H_h W_H}$ in mean over these ranks, by $u/j\ge u^2$ and Cauchy--Schwarz. Therefore half harmonic and half uniform choice with total mass $\sqrt{mH_h}$ covers this part, by the arithmetic-geometric mean inequality. We show that an additional $O(\sqrt m)$ mass covers all later ranks. For $T=1$ cover everything later by uniform mass $\sqrt m$. The harmonic choice requires a single rank read, selected in advance.

\lab{Why one draw is different.}
An order-one table rule can simulate the expected output of any neutral one-draw rule. To see why this suffices, average an arbitrary rule over relabelings, undoing the permutation on its output. Every relabeled instance satisfies the same welfare inequality, so the worst-case guarantee is preserved. On a single strict ballot the resulting rule must use a fixed lottery over positions, possibly depending on the electorate size. Its expected output is just a mixture of rows of the position matrix. Hence $S(m,1)\ge D_{m,1}$. Theorem~\ref{th:main} and $H_{\lceil\sqrt m\rceil}\sim(\log m)/2$ give the first equivalent. In fact $S(m,T,1)\sim S(m,1)$ for every $T$ by simulation from the same table.

We use the following comparison for complete draws and also for several different allocations of a limited number of reads. For $k\ge1$, a block consists of positions $k+1,\ldots,2k$ with $2k\le m$.

\begin{lemma}[One block]\label{lm:oneblock}
Let $1\le u\le k$ and $t\ge1$ be integers. If $0<\delta\le1$ and $\delta tu\le\sqrt m$, then $t+1$ draws of at most $u$ positions each suffice to cover every rival's welfare contribution from this block by mass
\[
                      2\delta\sqrt m+\frac{20m}{\delta^4tu^2}.
\]
\end{lemma}
\begin{proof}
Use a uniform position in the block on one fresh draw with mass $\delta\sqrt m$, and a uniform candidate with the same mass. The remaining mass goes to an intersection rule. On one anchor ballot and $t$ independent probe ballots sample $u$ distinct positions uniformly in the block, independently across ballots. Mark a sampled anchor name if it is among the sampled names on any probe. Choose uniformly among the first $L=\lceil4/\delta^2\rceil$ marked names in anchor order, or all marked names if fewer. With no marks choose uniformly from the field.

Fix a rival $a$, and let $p_c$ be the probability that name $c$ is in the block. On a ballot with $a$ in the block put $D=\sum_c p_c$ over the names earlier in the same block. When $D\ge k/(\delta\sqrt m)$, the uniform-position term puts expected mass $\delta\sqrt m\,D/k\ge1$ before $a$ on this ballot. This pays for its utility there. The ballot generating this term is independent of the voter being evaluated.

Let $f$ be the probability of the remaining ballots with $a$ in the block. If $f<\delta k/\sqrt m$, uniform mass $\delta\sqrt m$ covers their contribution, since $u_a\le1/k$. Otherwise $p_a\ge f$. The probability of sampling $a$ on such an anchor is $fu/k\ge\delta u/\sqrt m$. Conditional on this inclusion and on the anchor ballot, its marking probability is
\[
        1-(1-up_a/k)^t\ge\tfrac12\min(1,tup_a/k)
                                   \ge\delta tu/(2\sqrt m).
\]
The expected number of earlier marks is at most $t(u/k)^2D\le tu/(\delta\sqrt m)$. Indeed the conditional probability of including another given position is $(u-1)/(k-1)\le u/k$ when $k>1$, and no earlier mark is possible for $k=1$. By Markov's inequality, the chance that $L$ or more marks precede $a$ is at most $\delta tu/(4\sqrt m)$. No independence among names is required. Thus the intersection rule selects $a$ with probability at least
\[
       \frac{\delta u}{\sqrt m}\,\frac{\delta tu}{4L\sqrt m}
                     \ge \frac{\delta^4tu^2}{20m}.
\]
In this case the assigned mass covers even the entire welfare of $a$.
\end{proof}

For $T\ge2$ start doubling blocks at $k=h$ and continue with $k=2^j h$ while $k<\sqrt m$. Use Lemma~\ref{lm:oneblock} with $u=k$, $\delta=(j+1)^{-2}$ and
\[
              t=\min\{T-1,\lfloor\sqrt m/k\rfloor\}.
\]
Since
\[
        \frac{\sqrt m}{tk^2}\le2(R/k^2+1/k)\le2(4^{-j}+2^{-j}),
\]
the extra mass sums to $O(\sqrt m)$. Uniform mass $\sqrt m$ covers the rest. Each component uses only the first $O(\sqrt m)$ positions. For $R\to\infty$, $H_h\sim(\log R)/2$, completing the upper estimate.

\subsection{A matching family of elections}\label{sec:rare}

Let $T\ge2$ and $R\to\infty$. Use integers
\[
 h=\left\lfloor\sqrt R/\log R\right\rfloor,\quad
 K=\lceil\sqrt{mH_h}\rceil,\quad
 L=\lfloor m/\log m\rfloor .
\]
Thus $H_h\sim(\log R)/2$, $Th^2/K=o(1)$ and $L/K\to\infty$. Fix a set $B$ of $L$ names. Choose a uniform $K$-subset $A$ of $B$ and a uniform distinguished name $a$ in $A$. Only $B$ may be publicly known.

In the reference experiment the first $h$ names are drawn in uniform order without replacement from $A$. A list containing $a$ is called marked. In the second experiment multiply the probability of marking by $1-\gamma$, where $\gamma=2Th^2/(K-1)=o(1)$. Conditional on marking, put $a$ at a uniform position and fill the other $h-1$ slots uniformly without replacement from $B\setminus A$. Conditional on no mark use the original conditional law. In both experiments follow the list by a uniform permutation of the names outside $B$ and then a uniform permutation of the remaining members of $B$. These suffixes depend only on the observed list. Conditional on $A,a$, ballots are independent. All probabilities are rational, hence a common electorate size realizes every experiment.

Write $\Pr_0,\Pr_1$ for the two mixture laws and $W$ for the selected name. We claim
\begin{equation}\label{eq:rare}
   \Pr_1(W=a)\le(1+o(1))\,\Pr_0(W\in B)/K+o(1/K).
\end{equation}
In the reference experiment $\Pr_0(W=a)=\Pr_0(W\in A)/K$ because even given $A$ the observations are independent of the choice of $a$. We need a relative comparison since the event in question is rare.

Condition on $a$, the indices of marked draws, the positions of $a$ on them and the initial lists on all unmarked draws. Leave $A$ hidden. If $k$ draws are marked, the likelihood ratio of this information is
\[
 (1-\gamma)^k \left(1+\frac{\gamma h}{K-h}\right)^{T-k}
             \le(1+o(1))(1-\gamma)^k .
\]
Call the remaining $k(h-1)$ marked slots fresh when they are all distinct and avoid the unmarked lists. In the reference experiment the conditional probability of freshness is at least $(1-\gamma)^k$. Indeed at each successive marked list the union bound on hitting previously exposed names other than $a$ is at most $Th^2/(K-1)$. This holds for every compatible $A$. Conditional on freshness the two laws coincide by exchangeability of all unused labels of $B$ other than $a$. This is the reason for reducing the marking probability. It pays for the likelihood change even when there are many marked draws.

In the second experiment freshness can fail only through collisions between different marked lists. Its unconditional failure probability is at most
\[
 \frac{h^2\E_1[k(k-1)]}{2(L-K)}
 \le \frac{(Th^2/K)^2}{2(L-K)}=o(1/K).
\]
These estimates give~\eqref{eq:rare}. Moreover the laws of the samples have total variation $o(1)$, since in both experiments any mark occurs with probability at most $Th/K$ and conditional on no marks the two laws coincide.

In the second experiment divide one unit equally over the first $m-L$ names on an unmarked ballot, and over the prefix ending at $a$ on a marked ballot. Then $a$ has mean utility between $(1-\gamma)H_h/K$ and $H_h/K+1/(m-L)$. Outside $B$ every name earns at most $1/(m-L)$. In $B$ every other name earns at most
\[
        \frac{h}{(K-1)(m-L)}+\frac{h}{K(L-K)}=o(1/m).
\]
Thus writing $z=\Pr_0(W\in B)$, the rule's mean welfare averaged over these elections is bounded above by
\[
         (1+o(1))z H_h/K^2+(1-z+o(1))/(m-L)+o(1/m)
                   \le (1+o(1))/m .
\]
Some fixed election has distortion at least $(1-o(1))\sqrt{mH_h}$. This proves the second equivalent. Together with the unrestricted lower bound and monotonicity in the sample size, the estimates prove the uniform order in Theorem~\ref{th:sample}.

\section{Trading ballots for positions}\label{sec:trade}

Recall $\ell,M,q,T_0,r_T,B$ from~\eqref{eq:params}. This section together with Sections~\ref{sec:variation} and~\ref{sec:sharp} proves Theorems~\ref{th:both} and~\ref{th:budget}. First we give rules that exploit matches. At great depths it pays to choose a single block of ranks at random, averaging the performance across blocks before comparing to the rival. The total-read rule can choose a different number of draws for each block.

\subsection{One random block}\label{sec:thin}

\begin{lemma}\label{lm:thin}
Consider $b$ disjoint blocks whose starting indices $k$ are all at least $h$. Use parameters $A\ge b\ge1$, $G>0$, $D_*=\sqrt{mG}$, $0<\delta\le1$, and positive integers $u\le h$, $t$. Suppose
\[
          tu\le A\sqrt{m/G},\qquad h\ge4A^2u/(\delta^2G).
\]
All these blocks together can be covered with $t+1$ draws of at most $u$ positions each by mass
\[
                  3\delta D_* + \frac{4A^2m}{\delta^2tu^2G}.
\]
\end{lemma}
\begin{proof}
The first lottery chooses a uniform block and a uniform position in it on one fresh draw. Give it mass $\delta D_*$. A second lottery also chooses one uniform block. On an anchor and each of $t$ probes use $u$ distinct uniform positions in this block. Select the \emph{earliest} sampled anchor name also sampled on a probe, or a uniform candidate if none qualifies. Give this lottery the final term in the display. Include uniform mass $2\delta D_*$.

As in Lemma~\ref{lm:oneblock} define $p_c$ and $D$ separately for each block. The first term covers ballots with $D\ge bk/(\delta D_*)$. For a rival $a$ let $f_k$ be the probability it lies in the block on a ballot with smaller $D$, and put $r_k=f_k/k$. Each such contribution is at most $r_k$. Discard the blocks with
\[
                    r_k< r_*=\frac{\delta\sqrt G}{A\sqrt m}.
\]
Their total is at most $br_*\le\delta D_*/m$. If the remaining sum is also less than $br_*$, the uniform term covers both.

Otherwise, conditional on sampling $a$ on one of the retained ballots, the chance of a probe match for it is at least $\tfrac12\min(1,tu r_k)\ge tu r_*/2$. The expected number of earlier matches conditional on the anchor and the inclusion is at most
\[
        t(u/k)^2 D\le \frac{tu^2 b}{\delta kD_*}\le tu r_*/4 .
\]
Thus the second lottery selects $a$ with probability at least
\[
                  \frac{u}{b}\sum_{\rm retained} r_k
                               \,\frac{tu r_*}{4}
                        \ \ge\ \frac{\delta^2tu^2G}{4A^2m}.
\]
Its assigned mass suffices.
\end{proof}

\subsection{An upper bound from matches}

\begin{proposition}\label{prop:matchupper}
For $T\ge2$ and $G=\max\{1,\log_+R,B,q\}$, $S(m,T,d)=O(\sqrt{mG})$. If $R\to\infty$ and $B=o(\log R)$, the sharp equivalent in Theorem~\ref{th:both}(ii) holds.
\end{proposition}
\begin{proof}
If $B=\ell$, the one-position harmonic rule gives the order bound. This case cannot occur eventually under the second hypothesis. Otherwise put
\[
             u=\min\{d,\lfloor\sqrt m/2\rfloor\},\qquad
             h=\lceil\sqrt{\max(1,R)}\rceil .
\]
From $G\ge q$ and $G\ge (R\ell^2/d^2)^{2/3}$ we have, for an absolute $c>0$,
\[
       u\ge c\ell/G,\qquad Tu^2\ge c\sqrt m\,\ell^2/G^{3/2}.
\]
Capping $u$ preserves the inequalities since $G\ge1$. Also $h\le u$ for large $m$. When $R>1$, $B<\ell$ implies $d>\sqrt R\,\ell^{1/4}$.

Start with the harmonic and uniform rule through $h$, at cost $\sqrt{mH_h}$. Use consecutive doubling blocks beginning at $h$ until the next starting index reaches $\sqrt m$. We describe three consecutive ranges, each possibly empty.

\lab{Entire blocks.}
While $k\le u$ use the full-block rule following Lemma~\ref{lm:oneblock}. Its total additional mass is $O(\sqrt m)$ by the same geometric sum, using $k$ positions per draw.

\lab{Intermediate blocks.}
While $u<k<u\ell^3$ use Lemma~\ref{lm:oneblock} with $u$ positions and
\[
                       t_0=\min(T-1,\lfloor\sqrt m/u\rfloor).
\]
Restart the block index $j$ at zero with $\delta=(j+1)^{-2}$. There are $O(1+\log\ell)$ such blocks. The cost is at most
\[
 O(\sqrt m)+O\left(\sqrt m(1+\log\ell)^9
                              (1/u+\sqrt m/(Tu^2))\right)
         =O(\sqrt m)+o(\sqrt{mG}).
\]
Indeed $G\le\ell$ for large $m$, so $u\sqrt G\ge c\sqrt\ell$ and $Tu^2\sqrt G/\sqrt m\ge c\ell$.

\lab{Deep blocks.}
There are at most $A=2\ell$ remaining blocks. Take
\[
          t=\min\{T-1,\lfloor\sqrt m\,\ell/(u\sqrt G)\rfloor\}.
\]
Then $tu^2\ge c'\sqrt m\,\ell^2/G^{3/2}$ for an absolute $c'>0$, using both parameter inequalities above. Apply Lemma~\ref{lm:thin} with starting indices at least $u\ell^3$ and $\delta=1$. Its conditions hold and the cost is $O(\sqrt{mG})$. Finish with uniform mass $\sqrt m$ for all later ranks.

For the equivalent, assume $R\to\infty$ and $B=o(\log R)$. Then $q=\sqrt{B^{3/2}/R}=o(1)$ eventually and $G=\log R$. Both ratios $uG/\ell$ and $Tu^2G^{3/2}/(\sqrt m\,\ell^2)$ tend to infinity. Thus $tu^2G^{3/2}/(\sqrt m\,\ell^2)\to\infty$ as well. Choose $\delta\to0$ sufficiently slowly in the deep range so that both this last ratio times $\delta^2$ and $\delta^2 G\ell$ diverge. The conditions of Lemma~\ref{lm:thin} still hold. All terms besides $\sqrt{mH_h}$ are then $o(\sqrt{mG})$. The lower bound follows from complete draws.
\end{proof}

\subsection{Spending a total budget}\label{sec:totalupper}

Suppose $N/\sqrt M\to\infty$ and $R_N=\sqrt m/N\to\infty$. Put $G=\log R_N$ and $h=\lceil R_N\rceil$. Start with the harmonic rule through $h$ at cost $\sqrt{mH_h}$. Beginning with $k=h$, use doubling blocks while $k\le N/8$. Each block uses $u=k$ and $t=\lfloor N/(4k)\rfloor$ in Lemma~\ref{lm:oneblock}. This fits the budget, and $tk\le\sqrt m$. With $\delta=(j+1)^{-2}$ the sum costs $O(\sqrt m)$, since $\sqrt m/(tk^2)\le8 R_N/k\le8\cdot2^{-j}$. The range is nonempty for large $m$ because $N^2/\sqrt m\to\infty$.

For the intervening ranks through $h'=\lceil NG^2\rceil$, use the harmonic rule restricted to that interval. On any rank set $I$, replacing $H_h$ by $\sum_{j\in I}1/j$ gives the same proof. The last covered position before this interval is of order $N$. Thus the cost here is $O(\sqrt{m(1+\log G)})=o(\sqrt{mG})$. We have $h'/\sqrt m\to0$. Use doubling blocks from $h'$ up to $\sqrt m$, costing at most $2G$ blocks for large $m$. Apply Lemma~\ref{lm:thin} with $A=2G$, $u=\lfloor N/2\rfloor$, $t=1$ and $\delta\to0$ sufficiently slowly. Indeed $u^2/\sqrt{mG}\to\infty$ and $h'/(Gu)\to\infty$, so its two conditions hold and its cost is $o(\sqrt{mG})$. Uniform mass $\sqrt m$ finishes the tail. Only the initial term contributes to the leading equivalent.

Now suppose $N/\sqrt m\to\infty$. Take $g=\min\{(N/\sqrt m)^{1/4},m^{1/10}\}$, $J=\lceil g\rceil$. Apply Proposition~\ref{prop:finite} with $\lceil g\sqrt m\rceil$ draws, $J$ positions and step $g^{-1/2}$, omitting its uniform tail term. This covers the contribution through $J$ at cost at most $(2\sqrt C+o(1))\sqrt m$. In the shortfall comparison the rival's utility at later ranks is simply replaced by zero while the opposing welfare stays intact. The reads fit the budget.

For doubling blocks starting at $k=J$ and continuing while $k<g^{1/24}\sqrt m$, set
\[
        u=k,\qquad t=\max\{1,\lfloor\sqrt m/k\rfloor\},\qquad
                 \delta=g^{-1/12}(j+1)^{-2}.
\]
Then $(t+1)k\le N$, $\delta tk\le\sqrt m$ and $\sqrt m/(tk^2)\le2/k$. The sum in Lemma~\ref{lm:oneblock}, divided by $\sqrt m$, is $O(g^{-1/12}+g^{1/3}/J)=o(1)$. Uniform mass $\sqrt m/g^{1/24}$ covers all later ranks. The full-ranking lower bound gives the equivalent.

The small-budget upper estimate uses a single harmonic read. The intermediate and small-budget lower bounds follow next. For completeness, the order when $N\asymp\sqrt m$ follows by using $h=\lceil\max(1,\sqrt m/N)\rceil$ and the full-block rule through starting index $N/8$, taking $t=\min\{\lfloor N/(4k)\rfloor,\lfloor\sqrt m/k\rfloor\}$ while $k<\sqrt m$. The resulting cost including uniform coverage of the tail is $O(\sqrt m)$ when $N/\sqrt m$ is bounded above and away from zero. For $N\asymp\sqrt M$, a single harmonic read and the complete-draw lower bound with at most $N$ draws give order $M$. These boundary estimates and the equivalents imply the uniform order by subsequences.

\subsection{A comparison for adaptive reads}\label{sec:adaptive}

We give a common lower bound. The main issue is that an algorithm can find a repeated name, revisit that ballot, and look for further matches. A comparison in total variation alone would allow errors larger than the chance of electing the distinguished name.

Use the second experiment of Section~\ref{sec:rare}, with parameters specified anew. Let $N$ bound the total number of reads, $u$ the maximum number of distinct prefix positions inspected on any draw, $L$ a pool size specified below, $K=\lceil\sqrt{mH_h}\rceil$, and
\[
 \gamma=4(h+Nu)/(K-1),\qquad p=(1-\gamma)h/K.
\]
In each application $h\to\infty$, $h=o(K)$, $N\ge1$, $u\ge1$, $Nu=o(K)$, $L=o(m)$ and $Kh/L=o(1)$. In particular $N=o(K)$, $Nh/L=o(1)$ and $\gamma=o(1)$. We take $L=\lfloor m/\log m\rfloor$ unless specified otherwise. Conditional on $A,a$ each prefix is ordinary with probability $1-p$, sampled without replacement from $A\setminus\{a\}$. Otherwise it has $a$ in a uniform slot, with all companions from $B\setminus A$. Call the latter row marked. Give the same prefix utilities as before, using the full prefix through $a$ on a marked row and length $m-L$ otherwise.

We compare three experiments.
\begin{enumerate}
\item In the true experiment each suffix on $B$ permutes the remaining $L-h$ names.
\item In the auxiliary experiment answer suffix queries on $B$ from an independent random permutation of $B$ per draw, ignoring the prefix. This may produce repeated names, so extend the procedure arbitrarily to inconsistent answers, preserving its budgets.
\item In the reference experiment keep the auxiliary suffix rule. With probability $p$ draw the entire prefix from $B\setminus A$, and otherwise from \emph{all} of $A$. Thus conditional on $A$ the procedure is independent of $a$.
\end{enumerate}
Throughout, within each block the order is uniform. The middle block outside $B$ is unchanged. We can fix the random seed, cache repeated answers and work with deterministic decision trees. For any path, conditional on the complete prefixes, the ratio of true to auxiliary suffix probabilities is at most
\[
                  (1-h/(L-N))^{-N}=1+o(1).
\]
Indeed every new suffix query eliminates at most $h$ extra choices. Impossible paths have ratio zero. Thus any upper bound on auxiliary event probabilities transfers multiplicatively.

Augment each path by $a$ and a type for each visited row. In the auxiliary law a row is visible if a prefix read found $a$, hidden if marked but invisible, and ordinary otherwise. In the reference law a row from $B\setminus A$ is hidden, and an $A$ row is visible or ordinary according as $a$ was or was not seen in its prefix. On a fixed path with $s$ distinct prefix reads in a row, the following are the factors for the types, with a specified slot for any visible occurrence.
\[
\begin{array}{lcc}
\toprule
 &\text{Auxiliary}&\text{Reference}\\
\midrule
 \text{Ordinary}&1-p &(1-p)(1-s/K)\\
 \text{Hidden}&p(1-s/h)&p\\
 \text{Visible at a specified read}&p/h &(1-p)/K\\
\bottomrule
\end{array}
\]
These are path probability factors, not probabilities conditioned on the stopping time. They follow by fixing the positions requested along the path and computing the probability of those exact answers. The path itself then forces the algorithm to make those requests. Given the types and $A,a$, the exposed ordinary and hidden names have identical sampling factors in both laws, from $A\setminus\{a\}$ and $B\setminus A$ respectively. With $v$ visible rows the ratio of type factors is at most
\[
   (1-N/K)^{-1}\left(\frac{1-\gamma}{1-p}\right)^v
     \ \le\ (1+o(1))\left(1-\frac{Nu}{K-1}\right)^v .
\]

Call the path fresh if all exposed companions of visible rows are distinct and avoid all other read prefix names except $a$. For the fixed path, first constrain $A$ by the ordinary and hidden entries only. In either law its conditional distribution is uniform among compatible sets. Under the reference law the conditional probability of fresh companions is at least $(1-Nu/(K-1))^v$, by exposing the visible rows successively. At each step at most $u$ names are drawn and at most $N$ names must be avoided. Conditional on freshness, the probability of any specified fresh filling is the same in both laws, by permutation symmetry of the unused labels of $B$ after averaging over $A$. The independent suffix factors do not constrain this permutation. This calculation compares the probabilities of the specified entries at fixed positions, even if other fillings would have led to a different path.

It follows that every fresh augmented path has auxiliary probability at most $1+o(1)$ times its reference probability, uniformly. If auxiliary failure of freshness has probability $o(1/K)$, summing first on $W=a$ and then on $W\notin B$ gives
\[
 \Pr_{\rm true}(W=a)\le(1+o(1))z/K+o(1/K),\qquad
 \Pr_{\rm true}(W\notin B)\le1-z+o(1),
\]
where $z=\Pr_{\rm ref}(W\in B)$. The same comparison applies after averaging the seed. As before, the rival earns $(1-\gamma)H_h/K$, every other name in $B$ earns $o(1/m)$, and the average welfare is at most $(1+o(1))/m$. Thus the lower bound is $(1-o(1))\sqrt{mH_h}$. Only the true experiments need to be elections. Their probabilities are rational and all have a common electorate size.

\subsection{Why the companions stay fresh}

\lab{A cap on every draw.}
For $Td^2=o(M)$ take $N=Td$, $u=d$ and $h=\lfloor\sqrt m/(\log m)^4\rfloor$. Then $d<h$, $K\sim M/\sqrt2$ and $Nu=o(K)$. In the auxiliary law, expose up to $d$ prefix entries on each of $T$ draws in advance. They can answer arbitrary adaptive positions in order of first request by exchangeability. A violation requires one row containing $a$ among those entries and another marked row sharing a companion. By a union bound its probability is at most
\[
       T^2\frac dK\frac hK\frac{d^2}{L-K}
         =\left(\frac{Td^2}{K}\right)^2\frac{h}{d(L-K)}
         =o(1/K).
\]
This proves part (i) of Theorem~\ref{th:both}.

\lab{A small total budget.}
For $N=o(\sqrt M)$ keep the same $h$, and take $u=N$. We have $N<h/2$ eventually. Condition on $A,a$ and on which of the first $N$ draws are marked. Given any past, the next new prefix read has probability at most $1/(h-N)$ of finding $a$, and at most $N/(L-K-N)$ of repeating a companion from another marked prefix. These bounds hold for arbitrary choices of row and position because the auxiliary suffix is independent. Failure requires both events, in either order on distinct steps. Its probability is at most
\[
          \frac{N^3}{(h-N)(L-K-N)}=o(1/K).
\]
This proves the first equivalent of Theorem~\ref{th:budget}.

\lab{A larger total budget.}
For $N/\sqrt M\to\infty$ and $N/\sqrt m\to0$ set
\[
       h=\lfloor\sqrt m/N\rfloor,\qquad u=h,\qquad
                         L=\lfloor\sqrt{mKh^2}\rfloor .
\]
Then $H_h\sim\log(\sqrt m/N)$ and $Nu\le\sqrt m=o(K)$. Since $Kh^2/m\le K/N^2\to0$, we have $Kh^2=o(L)$ and $L=o(m)$. Expose the complete prefixes on all $N$ potential draws. The probability of a common companion between two marked rows is at most
\[
             (Nh/K)^2 h^2/(L-K)=o(1/K).
\]
This proves the remaining lower bound of Theorem~\ref{th:budget}.

\subsection{A lower bound with a less frequent group}\label{sec:dilution}

The preceding experiment uses a group that supplies every name in an ordinary prefix. When more entries are readable that would give too many informative matches. We instead use the group at a small fraction $\rho$ of the positions. A coincidence of two group names needs two such positions. This gives a factor $\rho^2$ in the comparison and leads to the exponent $2/3$ in~\eqref{eq:params}.

\begin{proposition}\label{prop:dilute}
If $B\ge1$ and $T\le\sqrt{mB}$, then $S(m,T,d)\ge c\sqrt{mB}$ for an absolute $c>0$.
\end{proposition}
\begin{proof}
For this construction use
\[
 N=Td,\quad K=\lceil\sqrt{mB}\rceil,\quad
 h=\lfloor\sqrt m/\ell^6\rfloor,\quad L=\lfloor m/\ell\rfloor .
\]
Choose rational $\rho\in[B/(32\ell),B/(16\ell)]$. The parameters satisfy
\[
  NdB^{3/2}\le\sqrt m\,\ell^2,\qquad
  N^2=TNd\le m\ell^2/B,\qquad
  N\rho/K\le1/16,\qquad Nd\rho^2/K\le1/256.
\]
In particular $d\le m^{1/4}\ell=o(h)$, $N\le\sqrt m\,\ell$, $Nh/L=o(1)$, $Kh/L=o(1)$ and $(Nd/L)^2=o(1/K)$.

Take a fixed pool $P$ of size $L$, a uniform $K$-subset $A$ and a uniform $a\in A$. Call $P\setminus A$ the background. With probability $p=\alpha h\rho/K$ a row is marked, where $\alpha\in(0,1)$ is a sufficiently small absolute rational constant. Its prefix contains $a$ at a uniform position and otherwise distinct uniform background names. On ordinary rows flag each prefix position independently with probability $\rho$. Fill flagged positions by a uniform injection from $A\setminus\{a\}$ and the other positions independently by a uniform injection from the background. The suffix first orders the names outside $P$ uniformly and then the remaining pool names uniformly. Use the same prefix utilities as before, through $a$ on a marked row and through rank $m-L$ otherwise. Again a common finite electorate size is possible.

The distinguished welfare is $\alpha\rho H_h/K\asymp\sqrt{B/m}$. Each outside name has welfare at most $1/(m-L)$. In the pool all other names have welfare at most
\[
                \frac{h}{(K-1)(m-L)}+\frac{p}{L-K}=o(1/m).
\]
Thus it suffices to bound the chance of selecting $a$, averaged over the hidden choices, by $O(1/K)$.

\lab{A comparison for fixed transcripts.}
Replace the final pool suffix by an independent uniform permutation of the full pool, as in Section~\ref{sec:adaptive}. This gives an auxiliary experiment bounding true path probabilities up to a factor $1+o(1)$ because $Nh/L=o(1)$. In the reference experiment keep the auxiliary suffix. With probability $p$ take an entirely background prefix. Otherwise use the Bernoulli flags but draw flagged names from \emph{all} of $A$. The reference chance of selecting $a$ is at most $1/K$, since its law given $A$ is independent of $a$.

Both auxiliary and reference prefixes are exchangeable. We may expose $d$ prefix entries on all $T$ rows and all independent suffix permutations. This lets us simulate any adaptive procedure by returning entries in order of first request for distinct prefix positions. Hence it suffices to compare these enlarged records. This shortcut here uses the separate limit on every draw.

Augment the record by $a$ and row types as before. A visible row shows $a$. A hidden row is marked but does not show $a$ in the auxiliary law, or comes from the probability-$p$ branch in the reference law. All others are ordinary. Record the ordinary flags. If $t$ of the $d$ observed entries on an ordinary row are flagged, the type factors, in addition to their common Bernoulli probabilities, are
\[
\begin{array}{lcc}
\toprule
 &\text{Auxiliary}&\text{Reference}\\
\midrule
\text{Ordinary}&1-p &(1-p)(1-t/K)\\
\text{Hidden}&p(1-d/h)&p\\
\text{Visible at a specified entry}&p/h &(1-p)\rho/K\\
\bottomrule
\end{array}
\]
On a visible reference row the other flags remain independent with probability $\rho$. Indeed for each flag pattern with the specified entry flagged the chance of $a$ there is $1/K$. All ordinary and hidden label factors given $A,a$ and these types and flags agree.

\lab{Two exceptions.}
With auxiliary probability $1-o(1/K)$ the following both hold.
\begin{enumerate}
\item At most $2N\rho+10\ell$ exposed ordinary positions are flagged.
\item On each visible row, at most one exposed companion position has a name occurring in the exposed prefix entries of another row.
\end{enumerate}
The first count is dominated by a binomial of mean $N\rho$. Exponential Markov with exponent one gives failure probability at most $e^{-10\ell}$. For the second, each row is visible with probability $\alpha d\rho/K$. Conditional on its visibility, $A,a$ and all other rows, its exposed companions are distinct uniform background names. For two specified positions the chance that both repeat is at most $(N/(L-K-d))^2$. A union bound over rows and pairs gives
\[
                \frac{\alpha N\rho}{K}
                   \left(\frac{Nd}{L-K-d}\right)^2=o(1/K).
\]

\lab{Repeated and new companions.}
Fix a record meeting the two requirements, with $v$ visible rows. The ratio of type factors is at most
\[
        \exp\left(\frac{2(2N\rho+10\ell)}K\right)
                  \left(\frac{\alpha}{1-p}\right)^v
                      \le C_1(2\alpha)^v.
\]
Here $t/K=o(1)$ on each row. Expose the ordinary and hidden labels. On visible rows designate every companion entry repeating a prefix name from another row as forced background. Require each such entry to be unflagged in the reference law, at a factor at most $(1-\rho)^{-v}$ in the likelihood ratio. Expose these entries too. Their label probabilities agree in the two experiments given $A,a$. The same uniform distribution on compatible $A$ remains in both experiments. The auxiliary suffixes impose no restriction on these permutations of pool labels.

The remaining visible companions in the specified record are distinct and unused. By Markov's inequality, with reference probability at least $1/2$ at most $2vd\rho$ of their flags are one. Fix any such pattern and expose the remaining entries in succession. Conditional on $A$ and the exposures so far, the chance a flagged entry repeats a used name is at most
\[
                    (4N\rho+10\ell)/(K-1-d)\le1/2.
\]
This uses $vd\le N$ and the bounds on ordinary and visible flags. For a background entry the bound is $N/(L-K-d)=o(1)$. Thus the reference probability of avoiding all repetitions in this last exposure is at least
\[
  \frac12\exp\left(-\frac{4vd\rho(4N\rho+10\ell)}{K-1-d}
                   -\frac{2vdN}{L-K-d}\right)\ge\tfrac12 e^{-C_2v}
\]
for an absolute $C_2$, by $Nd\rho^2/K=O(1)$ and $d\ell/K=o(1)$. For $v=0$ avoidance is certain.

Conditional on avoidance, any specified filling with distinct unused labels has the same probability in both laws after averaging over compatible $A$. This follows by permutations of the unused pool labels, with the forced entries held fixed. The auxiliary probability of avoidance itself is at most one. Thus the remaining likelihood ratio is at most $2e^{C_2v}$. Choosing $\alpha$ small enough bounds the product of all the ratios by an absolute constant uniformly in $v$. Summing over records that lead to $a$ and restoring the exceptions proves the required probability estimate. The mean welfare is therefore $O(1/m)$ on average, and some fixed election gives the claimed lower bound.
\end{proof}

\section{Matching the tables}\label{sec:match}

We now build elections that agree on everything the rule sees. In a block of $b$ positions we will display some of $K>b$ designated names. A name is \emph{isolated} if it is the only designated name in the block. Our aim is to make a chosen name isolated as often as possible, subject to preserving the observable counts. The symbol $b$ will denote the block length throughout the lower bound.

\subsection{Two measures on the unit interval}

\begin{lemma}\label{lm:nodes}
For each $d\ge1$ there are a probability measure $\pi$ on $[0,1]$ and a positive measure $\nu$ of mass $1/d$ such that
\[
 \nu(\{0\})=\frac1{d^2},\qquad
      \int f(p)\,\nu(\dd p)=\int p f(p)\,\pi(\dd p)
                          \quad(\deg f\le d-1).
\]
All their polynomial moments are rational. The displayed mass at zero is the largest possible for any such moment identity with a probability $\pi$.
\end{lemma}
\begin{proof}
The upper bound follows by taking $f=P_d$, since $P_d(0)=1$, $P_d\ge0$ and $pP_d(p)\le 1/d^2$. Use the nodes and weights
\[
 p_i=\sin^2(i\pi/(2d)),\qquad
 w_i=\begin{cases}1/2&i=0,d,\\1&0<i<d,\end{cases}
                 \qquad 0\le i\le d,
\]
where $\pi$ inside the sine is the circle constant. Put mass $2w_i/d^2$ on the even nodes for $\nu$ and on the odd nodes for a second measure $\mu$. These measures both have mass $1/d$ and agree on polynomials of degree less than $d$. Indeed
\[
 \sum_{i=0}^d w_i\cos(ki\pi/d)
       =\begin{cases}d&2d\mid k,\\0&\text{otherwise},\end{cases}
\]
by symmetry of the $2d$th roots of unity. Multiplying the summand by $(-1)^i$ shifts $k$ by $d$, so the alternating sum vanishes for $0\le k<d$. Powers of $p_i$ expand in these cosines with rational coefficients, proving the moment claims for $\nu,\mu$.

At nonzero even nodes $P_d$ vanishes. At odd nodes it equals $1/(d^2p_i)$. The integral against either measure is $1/d^2$, so dividing the odd masses by $p_i$ gives a probability $\pi$. All its positive moments are moments of $\mu$.
\end{proof}

\lab{Example.}
At $d=2$, draw $p=1/2$ with certainty for $\pi$, and give $\nu$ mass $1/4$ each at zero and one. The two measures $\nu$ and $p\pi$ have the same mass and first moment. Conditional on a chosen name appearing in a specified position, each of the other positions can therefore be occupied with probability $1/2$ under either of two very different experiments. In one, they are occupied independently. In the other, they are either all occupied or all empty. In a long block the probability that the chosen name is isolated changes from exponentially small to $1/2$. To turn this comparison into an election, we must also keep the observations involving the other names unchanged.

\subsection{Hiding an isolated name}

\begin{lemma}\label{lm:block}
For a block of $b<K$ positions there is a reference law of partial injections of $K$ names into the block. For every name $a$ there is another law agreeing with the reference on all tests involving at most $d$ specified positions, each prescribed to be empty or to contain a specified name. Under this law, at each position there is an event of probability
\[
                             \frac{1-b/K}{K d^2}
\]
on which $a$ is isolated there. Every law is rational and differs from the reference by at most $2b/(Kd)$ in total variation.
\end{lemma}
\begin{proof}
Draw $p$ from $\pi$ and flag each position independently with probability $p$. Write $P_0$ for this distribution of flagged sets $S$. If labels were assigned by a uniform injection to the flagged positions, the joint mass of $S$ and name $a$ at position $j$ would be $B_j(S)=P_0(S)\one_{\{j\in S\}}/K$. Consider the replacement
\[
 A_j(S)=\frac{\one_{\{j\in S\}}}{K}
          \int p^{|S|-1}(1-p)^{b-|S|}\,\nu(\dd p),
\]
with value zero for $j\notin S$. With $j$ prescribed occupied by $a$, any given pattern of flags at $\ell\le d-1$ other positions has the same mass under $A_j$ and $B_j$. This follows from Lemma~\ref{lm:nodes} with $f(p)=p^h(1-p)^{\ell-h}$ for a pattern containing $h$ further flags. In particular each measure has total mass $1/(Kd)$. In $A_j$ the atom at zero gives mass $1/(Kd^2)$ to the singleton $S=\{j\}$.

A little extra probability ensures that all replacements can be made together. Set
\[
  \delta=b/K,\quad Z=b/(Kd),\quad
  P_1=Z^{-1}\sum_j A_j,\qquad P=(1-\delta)P_0+\delta P_1 .
\]
The reference draws $S$ from $P$ and injects the labels uniformly. Keep this same law of $S$ and prescribe joint masses for $a$ at $j$ of
\[
               (1-\delta)A_j(S)+\delta P_1(S)\one_{\{j\in S\}}/K .
\]
Summing over $j$ costs at most $((1-\delta)Z+\delta^2)P_1(S)\le\delta P_1(S)$. Leave $a$ out of the block for the remaining mass and fill all other flagged positions uniformly from the other $K-1$ names. This gives the required isolation events. They may be marked by an auxiliary random choice when the same ballot can arise in several ways.

To check the tests, first condition on the specified flag pattern in the sense of joint probabilities. The mass of this pattern is unchanged. The mass for $a$ at any one specified occupied position jointly with the pattern is also unchanged by the moment identity. When none of the prescribed names is $a$, subtract those disjoint masses from the pattern probability. When one of the names is $a$, use its joint mass. In either case the remaining specified labels are given by uniform sampling without replacement from the $K-1$ others. This proves equality. The possible changes in joint mass at the $b$ positions of $a$ have total absolute value at most $2Z$, and the change on its absence costs at most as much. Dividing by two proves the variation bound. Rationality follows from Lemma~\ref{lm:nodes}.
\end{proof}

\subsection{Completing the rankings}

We use two operations to extend the construction. Throughout, profiles are probability distributions on rankings, with rational probabilities representing voter fractions.

First, suppose a set of $N$ active candidates is partially placed in a specified initial segment of the ballot, with vacancies allowed. Assume this segment ends before the last $N$ positions. Place all unused active candidates by a uniform injection into the last $N$ positions. Permute the $m-N$ other candidates, called fillers, uniformly into all remaining spaces.

\begin{lemma}\label{lm:complete}
If two initial placements have identical joint tests at up to $d$ positions as in Lemma~\ref{lm:block}, the completed rankings have the same tables of order $d$.
\end{lemma}
\begin{proof}
For tests prescribing active names alone, any in the intervening segment give probability zero. Those at specified final positions require that these names were unused in the initial segment. Expand each such condition as one minus the sum of its indicators over initial positions. Each term now tests at most $d$ positions. The probability factor for assigning the required $h$ unused names to specified final positions is always $1/(N)_h$, where $(N)_h$ is the falling factorial. For tests also prescribing fillers, replace each such prescription by the condition that no active name occupied its position. Expand the complement in the same way. Multiply by $1/(m-N)_\ell$ for the $\ell$ particular fillers. This proves the assertion.
\end{proof}

Second, we can make head-to-head totals agree at small cost, even when $d=1$. Write $H(Q)_{ab}$ for the mass placing $a$ above $b$ under a signed measure $Q$ on rankings, for $a\ne b$.

\begin{lemma}[Cyclic correction]\label{lm:cyclic}
Suppose profiles $Q_i$ have identical position matrices and lie within total variation $\epsilon$ of one of them, $Q_0$. To each profile one may add mass $2\epsilon$ of voters so that they agree on the position matrix and on all head-to-head totals after normalization. The added rankings give every candidate the same frequency at each position. The construction preserves rationality for rational $\epsilon$.
\end{lemma}
\begin{proof}
Write $T$ for averaging over cyclic shifts of a ranking and $U$ for reversal. A ranking $\sigma$ with positions $r_a,r_b$ satisfies
\[
            H(T\sigma)_{ab}=\one_{\{r_a<r_b\}}+(r_a-r_b)/m
\]
by counting the possible starting positions. Thus $H(T\Delta)=H(\Delta)$ for $\Delta=Q_i-Q_0$. Write $\Delta=\Delta^+-\Delta^-$ for its positive and negative parts, each of mass $e_i\le\epsilon$. Add $T\Delta^-+UT\Delta^+$, then $2(\epsilon-e_i)$ times the uniform distribution on rankings. The new unnormalized comparison matrix is $H(Q_0)$ plus $\epsilon$ in every off-diagonal entry. The added positions are uniform by construction.
\end{proof}

\section{A matching welfare bound}\label{sec:lower}

For each possible rival $a$ we give a profile and a utility assignment. Write $w_c^a$ for the mean utility of $c$ in that experiment. If all the profiles give the same tables and electorate size, the rule must use one common lottery. For any nonnegative weights $z_a$ with positive numerator, distortion is therefore at least
\begin{equation}\label{eq:columns}
                       \frac{\sum_a z_a w_a^a}
                       {\max_c\sum_a z_a w_c^a} .
\end{equation}
This follows by multiplying each required welfare guarantee by $z_a$ and summing. We will arrange for the welfare of the rival to be high while keeping all the weighted column sums in the denominator small.

\subsection{Choice of groups}

Pass to a subsequence such that $\Lambda=\log m/(8d^2)$ has limit $L$ in $[0,\infty]$. First suppose $0<L\le\infty$. If $L$ is finite, take the optimizing list $x_1,\ldots,x_r$ in~\eqref{eq:V} at $L$, omitting any trailing zeros. If $L=\infty$, use the empty list. The length $r$ is fixed in this construction and is independent of the cutoff used by the rule. Write $y=(1-X_r)/2>0$. Put
\[
 b=\left\lfloor\sqrt m/\log m\right\rfloor,\qquad
 h=\frac{1}{d^2}\sum_{j=r+1}^{r+b}\frac1j\sim4\Lambda,\qquad
 \sigma=\sqrt{m/V(\Lambda)} .
\]
Define
\begin{align*}
 D_i&=\sum_{j=i}^r x_j/j+yh,\qquad
 P=\sum_{j=1}^r x_j/j+yh,\qquad
 Q=\sum_{i=1}^r x_iD_i+y^2h .
\end{align*}
The two identities needed for the choice of sizes are
\begin{equation}\label{eq:PQ}
                     P\sim 2V(\Lambda),\qquad Q\sim V(\Lambda).
\end{equation}
For finite $L$, replace $h$ by $4L$. Then $P-Q$ is precisely
\[
      \sum_{j=1}^r x_j(1-X_j)/j+4Ly(1-X_r-y).
\]
Our list and $y$ maximize this expression, since optimizing $y$ gives the terminal reward in~\eqref{eq:V}. Scaling all $x_i,y$ by the same factor $t$ near one gives $tP-t^2Q$, so $P=2Q$ at these limiting parameters. Continuity gives~\eqref{eq:PQ}. For infinite $L$ it follows immediately from $y=1/2$ and $V(\Lambda)=\Lambda$ for large $\Lambda$.

For each initial rank $i=1,\ldots,r$ form a group of $k_i=\lceil\sigma D_i\rceil$ candidates, each with weight $x_i$. Form one further group of $K=\lceil\sigma yh\rceil$ candidates, each with weight $y$, for the next $b$ positions. All groups are disjoint. Their total size $N$ is $O(\sqrt{m(1+\Lambda)})=o(m)$, and $b/K=o(1)$. All nonempty group sizes tend to infinity. The total weight is
\begin{equation}\label{eq:M}
             M=\sum_i k_i x_i+Ky=\sigma Q+O(1)\sim m/\sigma .
\end{equation}
All other candidates are fillers of weight zero.

\subsection{The profiles and utilities}

Choose an independent uniform member of group $i$ for each position $i\le r$. For positions $r+1,\ldots,r+b$ apply Lemma~\ref{lm:block} to the last group, independently of these initial draws. Use the reference block law for every rival from an initial group. For a rival $a$ in the last group, use the law favoring $a$. Complete the rankings by Lemma~\ref{lm:complete}. All the order-$d$ tables agree.

Each voter divides one unit equally among a prefix. The length in the experiment with rival $a$ is as follows.
\begin{itemize}
\item If $a$ belongs to group $i\le r$ and appears at position $i$, use length $i$.
\item If $a$ belongs to the last group and has the marked isolation event at position $j$, use length $j$.
\item In all remaining cases use length $m-N$.
\end{itemize}
These utilities respect every reported ranking. Since all ballot and event probabilities are rational, a common denominator realizes all experiments with the same finite number of voters.

The weighted numerator of~\eqref{eq:columns} is at least
\[
              \sum_{i=1}^r x_i/i+(1-b/K)yh\sim 2V(\Lambda).
\]
Each filler column is at most $M/(m-N)\sim1/\sigma$, by symmetry and the unit budget. Each active candidate has probability at most $\max\{b/K,\max_i 1/k_i\}=o(1)$ of appearing outside the last $N$ positions, using equality of the position counts. Hence the long prefixes contribute $o(1/\sigma)$ to any active column. For the short prefixes a member of initial group $i$ receives at most
\[
              \frac1{k_i}\left(\sum_{j=i}^r x_j/j+yh\right)
                        =D_i/k_i\le 1/\sigma .
\]
Indeed the aggregate over all rivals activating a later initial rank is independent of the uniform choice at $i$. The same is true of the marked isolation events. At rank $i$ itself only the column's own rival experiment contributes. A member of the last group receives at most $yh/K\le1/\sigma$ from short prefixes, since isolation excludes all other members. These are all the columns.

If $d=1$, apply Lemma~\ref{lm:cyclic} with $\epsilon=2b/(Kd)=o(1)$. Total variation cannot increase under the common completion procedure. Give each added voter constant utility $1/m$ for every candidate. This adds $2\epsilon M/m=o(1/\sigma)$ to every unnormalized column and cannot decrease the unnormalized numerator. The common normalization cancels from~\eqref{eq:columns}. If $d\ge2$, comparisons already agree. In either case we obtain the lower bound $(2-o(1))\sqrt{mV(\Lambda)}$.

\subsection{When full rankings suffice for the lower bound}

Finally suppose $\Lambda\to0$. Take any fixed $r\ge1$ and maximize just the sum in~\eqref{eq:V} with this length, setting the terminal reward to zero. Write $C_r$ for the maximum. The recursion gives positive entries with positive residual. Repeat the initial-group construction with $\sigma=\sqrt{m/C_r}$ and no further group or block. Thus $D_i=\sum_{j=i}^r x_j/j$. Scaling the list gives $P=2C_r$ and $Q=C_r$ exactly. Every experiment now uses the same full distribution of rankings. The column bounds just proved give distortion at least $(2-o(1))\sqrt{mC_r}$. Let $r\to\infty$ after taking the lower limit in $m$. Since $C_r\uparrow C$, this completes the proof of Theorem~\ref{th:main}.

\section{Why a fixed multiple of the square root does not suffice}\label{sec:variation}

\begin{proposition}\label{prop:strict}
For every finite $\tau>0$,
\[
          \liminf_{m\to\infty}
           \frac{S(m,\lceil\tau\sqrt m\rceil)}{2\sqrt{Cm}}>1 .
\]
\end{proposition}

An election can be changed by adding a little mass to a few ballots and renormalizing. Even with complete ballots, if the sample is small there is a good chance of never seeing any of the new mass. No output probability can decrease too fast. We will show that near the optimum some output probabilities \emph{must} decrease very fast. The construction uses the same position groups as the full-ranking lower bound, with carefully chosen dependencies between ranks.

\subsection{A family close to the optimal list}

Suppose to the contrary that, along a sequence, rules with $T\le t\sigma$ complete draws achieve distortion at most $\lambda_m=(2C+o(1))\sigma$, where
\[
                \sigma=\lfloor\sqrt{m/C}\rfloor
\]
and $t$ is any fixed finite constant. We can take $t$ large enough for the proposition. Suppress the stars on $x_i^*,D_i^*$ from Section~\ref{sec:recursion}. Recall
\begin{equation}\label{eq:identities}
  D_i=\sum_{k\ge i}x_k/k,\quad 1-X_i=iD_i,\quad
  D_1=2C,\quad D_1+x_1=1,\quad
  \sum_i x_iD_i=C .
\end{equation}
The last identity follows by exchanging sums and using $V(0)=C$.

Fix a large rank $j$. Then take a small positive rational $\epsilon$, put $\delta=\epsilon^{3/2}$, and take $p\ge j$ with $D_{p+1}\le\epsilon^2$. Use $p$ disjoint groups of $k_i$ names with
\[
 t_i=k_i/\sigma,\qquad
 k_1=\lceil\sigma(D_1+\delta)\rceil,\qquad
 k_i=\lceil\sigma D_i\rceil\quad(2\le i\le p).
\]
Throughout, $m\to\infty$ first with these choices fixed, followed by $\epsilon\downarrow0$. Terms $o_m(1)$ may depend on $p,\epsilon,j$ and will be uniform in the choices of bits below. The deterministic bound $O_p$ allows dependence on the chosen length $p$. Constants with a subscript $j$ may depend on $j$ but are independent of $p,\epsilon$ for small $\epsilon$.

Under a base law, take one name $A_i$ from group $i$ at rank $i$, uniform marginally. We will specify the joint law shortly. As in Section~\ref{sec:match}, place unused group members in the last $N=\sum_i k_i$ positions and fill all other vacancies by the remaining names, called fillers. Require all probabilities to be rational.

Designate $G=\lfloor\kappa\sigma\rfloor$ disjoint sets of $h$ first-group names each, for a fixed integer $h$ and a sufficiently small constant $\kappa>0$ depending on $j$. Let $\xi_g\in\{0,1\}$ for $1\le g\le G$. For each bit set to one, add ballot mass $\epsilon/\sigma$, picking a uniform first name in its designated set and independent uniform entries in all other groups, with the same completion. Divide the law by
\[
                    Z=1+\epsilon\sum_g\xi_g/\sigma .
\]
Choose a common electorate size for every bit pattern. Put $\xi(c)=\xi_g$ on the designated set $g$, zero otherwise. The scaled probabilities $r_i(c)=\sigma\Pr(A_i=c)$ in this election satisfy
\begin{equation}\label{eq:perturb}
       r_1(c)=\frac{1/t_1+\epsilon\xi(c)/h}{Z},\qquad
       r_i(c)=1/t_i\quad(i\ge2).
\end{equation}

For each candidate let $y_c$ be $\lambda_m$ times the rule's probability of electing that candidate, including all sampling randomness. These weights can depend on the entire bit vector. But for two elections differing only in bit $g$, every candidate satisfies
\begin{equation}\label{eq:nodecrease}
       y_c^{(+)}\ge (1+\epsilon/\sigma)^{-T} y_c^{(-)}
                        \ge(1-t\epsilon)y_c^{(-)} .
\end{equation}
Indeed the election with bit one is a mixture of that with bit zero and the added law, retaining weight at least $(1+\epsilon/\sigma)^{-1}$ on the former. Condition on retaining it in all $T$ draws. The rule sees the same electorate size and ballot law. One can always generate the full sample in advance.

\subsection{What an optimal lottery would have to do}

Write $y_i(c)=y_c$ in group $i$, $\bar y_i$ for the unweighted mean in that group, and $Y_i=\E y_i(A_i)$ under the perturbed election. Set
\[
        b=\frac{\sigma}{m-N}\sum_{c\ {\rm filler}}y_c,\qquad
        \sum_i t_i\bar y_i+Cb=2C+o_m(1).
\]
The equality follows from total mass, since $(m-N)/\sigma^2\to C$. In particular $0\le b\le2+o_m(1)$.

For each $c$ in group $i$, consider the utility assignment using a uniform prefix of length $i$ when $A_i=c$ and of length $m-N$ otherwise. The rival obtains at least $r_i(c)/(i\sigma)$. The weighted welfare on the long events, multiplied by $\sigma$, is at most $b+\zeta_m$, with a common $\zeta_m=o_m(1)$. Indeed any group name appears in that prefix with probability $O_p(1/\sigma)$, the total lottery mass is $O(\sigma)$, and $\sigma/(m-N)=O(1/\sigma)$. The welfare guarantee therefore implies the nonnegative slack
\begin{equation}\label{eq:slack}
       e_i(c)=y_i(c)+
       \E\left[\sum_{k<i} y_k(A_k)\,\middle|\, A_i=c\right]
                 -1+\frac{i(b+\zeta_m)}{r_i(c)}\ge0 .
\end{equation}

\begin{lemma}\label{lm:slack}
Uniformly over the bit patterns,
\[
           b\ge 1-O(\sqrt\epsilon)-o_m(1),\qquad
           \E e_i(A_i)=O_j(\delta)+o_m(1)\quad(1\le i\le j).
\]
\end{lemma}
\begin{proof}
Put $E_i=\E e_i(A_i)$. Multiply the averaged slack at rank $i$ by $x_i/i$ and sum. Since $\E[1/r_i(A_i)]=t_i$,
\begin{align*}
 \sum_{i\le p} (x_i/i)E_i
 &=\sum_{k\le p}Y_k\sum_{i=k}^p x_i/i
           -D_1+D_{p+1}+(b+\zeta_m)\sum_{i\le p} x_it_i \\
 &\le D_{p+1}+\delta(bx_1-\bar y_1)+D_1(Y_1-\bar y_1)+o_m(1).
\end{align*}
For the inequality use $Y_i=\bar y_i$ for $i\ge2$, the total mass, nonnegativity and~\eqref{eq:identities}.

The ratio of the first-name probability to uniform is $1+O(\epsilon)$. The first equation in~\eqref{eq:slack} writes $y_1$ as a constant $1-(b+\zeta_m)t_1$ plus $O(\epsilon)$ and $e_1$. The constant drops out of the difference of the two means. Hence
\[
 Y_1-\bar y_1=O(\epsilon^2+\epsilon E_1),\qquad
 \bar y_1\ge1-bD_1-O(\epsilon)-o_m(1).
\]
Since $x_1+D_1=1$, absorbing the $O(\epsilon E_1)$ term gives
\[
       \tfrac12\sum_{i\le p}(x_i/i)E_i
              \le \delta(b-1)+O(\epsilon^2)+o_m(1).
\]
Nonnegativity gives the lower bound on $b$. Its upper bound and the positive coefficients at each fixed rank give the remaining estimates.
\end{proof}

The enlargement of the first group by $\delta\sigma$ was used to keep $b$ away from zero. Its cost in the slack estimates is $o(\epsilon)$.

\subsection{Propagation of a frequency change}

Use $\E_0$ for the base law and $P_i f=\E_0[f\mid A_i]$ for averaging over each rank-$i$ cell. On the base space define
\[
     f_i=y_i(A_i)-bx_i-(1-b)\one_{\{i=1\}},\quad
     F_i=\sum_{k\le i} f_k .
\]
In the next formulas $\simeq$ means that the $L^1$ norm of the difference under the base law is $O_j(\delta)+o_m(1)$. We claim
\begin{align}
 f_1 &\simeq b(D_1-Zt_1)+\epsilon bD_1^2\,\xi(A_1)/h ,
                   \label{eq:firstchange}\\
 f_i &\simeq -P_i F_{i-1} \qquad(2\le i\le j).
                   \label{eq:laterchange}
\end{align}
For the first, expand $1/r_1(c)=Zt_1/(1+\epsilon t_1\xi(c)/h)$ and apply Lemma~\ref{lm:slack}. For the second, the subtracted constants through rank $i$ sum to $1-biD_i$. Thus~\eqref{eq:slack} gives the assertion initially with the perturbed conditional expectation, since $t_i=D_i+o_m(1)$.

To replace this expectation by the base one, argue by induction. Each earlier $f_k$ has base $L^1$ norm $O_j(\epsilon)+o_m(1)$ by the preceding equations and contraction of conditional expectation. At any rank $i\ge2$ the conditioning name has uniform marginal in every component. The base part in its conditional expectation thus changes by a factor $1/Z$. The added parts together contribute $O_j(\epsilon^2)+o_m(1)$ in $L^1$, since their \emph{unnormalized} marginal on each earlier group is at most $O(\epsilon)$ times the uniform marginal, including on the first group by~\eqref{eq:perturb}. This proves the induction and~\eqref{eq:laterchange}.

Now $F_i\simeq (I-P_i)F_{i-1}$. The constant part of~\eqref{eq:firstchange} drops out at step two. For $j\ge3$ it follows, by the triangle inequality through this fixed number of steps, that
\begin{equation}\label{eq:operator}
 y_j(A_j)\simeq b x_j-
          \epsilon b\frac{D_1^2}{h}
           P_j(I-P_{j-1})\cdots(I-P_2)\xi(A_1).
\end{equation}

\subsection{A dependence between the ranks}

We construct the base law so that the conditional average in~\eqref{eq:operator} is large on one target name per bit. We need two facts about the infinite list:
\begin{equation}\label{eq:listdecay}
             \log D_i\sim-2\sqrt i,\qquad x_i=o(iD_i).
\end{equation}
Both follow at once from~\eqref{eq:moments}, with $x_i,D_i$ denoting the infinite optimal list and its differences.

Use a population space of mass $\sigma$ and cells of size $R_i=1/t_i$ for rank $i$. Each such cell is the event that a given name is at that rank. Normalize the space by $\sigma$ for expectations. We can divide sets into any rational sizes summing to the available mass, for example on a finite uniform space with a common denominator. A uniform assignment among remaining labels can also be made by passing to a finite product with independent uniform coordinates.

Put $z=R_2/2$ and $l=\lfloor j/2\rfloor$. Choose an integer $h>D_1/(2D_2)$ independently of $j$. Since $R_2/(2R_1)=t_1/(2t_2)$, we have $hR_1>z$ for all sufficiently small $\epsilon$ and large $m$. Use $G$ copies of the following arrangements on disjoint sets, one per bit.
\begin{enumerate}
\item The $h$ first cells of the copy have total size $hR_1$. Take a subset $S$ of their union of size $z$, and a fresh set $N'$ of size $z$ outside all designated first cells. Make $S\cup N'$ a rank-two cell. Place the rest of the $h$ first cells in further rank-two cells private to this copy, filled out with fresh points. Here and below fresh points lie outside all designated first cells and all earlier prescribed sets.
\item For $i=3,\ldots,l$ prescribe two rank-$i$ cells, $S\cup S_i$ and $N'\cup N_i$, where $S_i,N_i$ are fresh disjoint sets of size $R_i-z$ each.
\item At rank $j$ take a cell containing precisely the sets $N_i$, $3\le i\le l$, and enough fresh points to bring its size to $R_j$. This is the target name $c_g$ of the copy.
\end{enumerate}
The target fits for all large fixed $j$ and then large $m$, since $\sum_{i=3}^l R_i<R_j$ by~\eqref{eq:listdecay} and monotonicity of the limiting $R_i$. The prescribed mass per copy and the numbers of prescribed labels are bounded in terms of $j$ alone. Thus a sufficiently small $\kappa=\kappa(j)>0$ allows all copies and leaves spare labels at every used rank. On the points not prescribed at each rank, assign the remaining labels of that rank uniformly using independent coordinates, also independently across ranks. This gives all the required marginal sizes.

To evaluate~\eqref{eq:operator}, start with the function $\xi(A_1)$ and successively subtract its averages at ranks $2,\dots,j-1$. After step two the residual on $S,N'$ is respectively $\xi_g/2,-\xi_g/2$. The residual within each additional private rank-two cell sums to zero. Elsewhere the residual is zero. Just before step $i$ for $3\le i\le l$, the two residuals on $S,N'$ are respectively $\xi_g a_i,-\xi_g a_i$ with
\[
                     a_i=\tfrac12\prod_{k=3}^{i-1}(1-z/R_k).
\]
Indeed the fresh sets then have residual zero. The two prescribed cells of each copy have opposite total residuals. Since the full residual has mean zero, the average in each unprescribed cell is zero by independent uniform assignment. Subtraction gives the claimed factors on $S,N'$ for the next step and leaves a positive residual $\xi_g a_i z/R_i$ on $N_i$ when the bit is one. On $S_i$ it leaves the negative of that value. The two new sets keep those residuals through all remaining subtraction steps. The entirely independent ranks between $l$ and $j$ subtract zero.

Consequently on the target of copy $g$ the final conditional mean in~\eqref{eq:operator} is
\[
                   \xi_g\,\frac z{R_j}\sum_{i=3}^l a_i(1-z/R_i).
\]
For fixed $j$ and all sufficiently large $m$, the coefficient here is bounded below by $c jD_j$ with a universal $c>0$. Indeed the limiting factors $z/R_k=D_k/(2D_2)$ are at most $1/2$ and summable, so their complementary infinite product is positive. This is the point of keeping $S,N'$ in successive pairs of cells. Each subtraction leaves a new positive contribution in the target without removing much of the residual from its source.

\subsection{The contradiction}

The $G$ target names are a positive fraction of group $j$ for this fixed $j$. Thus~\eqref{eq:operator} gives
\begin{equation}\label{eq:bits}
       y_j(c_g)= b x_j-\epsilon b\,\rho_j\,\xi_g+e_g',
       \qquad \frac1G\sum_g |e_g'|=O_j(\delta)+o_m(1),
\end{equation}
where $\rho_j\ge c'jD_j$ for an absolute $c'>0$. This coefficient is the preceding conditional mean factor times $D_1^2/h$. It does not depend on the bits. To transfer the $L^1$ estimate we used $k_j/G=O_j(1)$.

Now choose all bits independently and fairly, and let $\mathbb A$ denote expectation over the bits and a uniform index $g$. Write $\overline b$ for the mean of $b$. The bits may affect $b$ in arbitrary ways, but
\[
        |\mathbb A[(1-2\xi_g)b]|
        \le (2+o_m(1))\,\E\left|G^{-1}\sum_g(1-2\xi_g)\right|
        =O(G^{-1/2}).
\]
In particular $\mathbb A[\xi_g b]=\overline b/2+o_m(1)$. Pairing the two values of bit $g$ in~\eqref{eq:nodecrease} implies
\[
          \mathbb A[(1-2\xi_g)y_j(c_g)]
             \le t\epsilon\,\mathbb A[(1-\xi_g)y_j(c_g)] .
\]
Substitute~\eqref{eq:bits} to obtain
\[
   \epsilon \rho_j\overline b/2
       \le t\epsilon x_j\overline b/2 + O_j(\delta)+o_m(1).
\]
Since $\overline b$ stays positive by Lemma~\ref{lm:slack}, first letting $m\to\infty$ and then $\epsilon\downarrow0$ gives $c'jD_j\le t x_j$. Choose $j$ so large that this fails, using~\eqref{eq:listdecay}. This proves Proposition~\ref{prop:strict}.

Every rule with at most $N$ reads can be simulated from $N$ complete draws. Thus the proposition applies also to a fixed multiple of $\sqrt m$ total reads. In conjunction with the upper bounds, the full leading equivalent requires and suffices with $T/\sqrt m\to\infty$ for complete draws and $N/\sqrt m\to\infty$ for the total budget.

\section{The effective table order at large samples}\label{sec:sharp}

This section proves Theorem~\ref{th:sharp} and completes the proof of Theorem~\ref{th:both}. The same function bounds two effects in opposite directions. Estimating a polynomial can amplify the size of its values by an exponential factor. A discrepancy invisible to low-degree polynomials changes the observed frequencies by an exponentially small amount. On the lower side we must control even the rare events on which the rule elects a particular rival.

\subsection{Coefficient bounds}

For $0\le v\le n$ and real $n>0$ write $F(n,v)=nI(v/n)$, and set $F(0,0)=0$. The function $I$ is increasing and convex with $I(0)=0$, $I(1)=\log 2$. Its expansion is
\[
 I(x)=\sum_{j\ge1}\frac{x^{2j}}{2j(2j-1)},\qquad
             x^2/2\le I(x)\le x^2\log 2 .
\]
Integrate $I'(x)=\tfrac12\log((1+x)/(1-x))$ and take the limit at one. In particular $I(x)/x^2$ is nondecreasing for $0<x\le1$. Also
\begin{equation}\label{eq:conjugate}
        F(n,v)=\sup_{t\ge0}\{vt-n\log\cosh t\}.
\end{equation}
The derivative vanishes at $\tanh t=v/n$ for $v<n$, and the limit as $t\to\infty$ gives the endpoint.

The Bernstein coefficients of a polynomial $P$ in degree $n$ are the numbers $a_i$ such that
\[
                   P(x)=\sum_{i=0}^n a_i\binom ni x^i(1-x)^{n-i}.
\]
Thus $a_I$ is an unbiased estimate of $P(x)$ for a binomial count $I$ with parameters $n,x$. Korlakai Vinayak et al.~\cite{vinayak} study related coefficient bounds for binomial mixtures. For shifted Chebyshev polynomials of degree $v\le n/2$, Zhang, Wen and Chen~\cite[Lemma A.1]{pass} give the bound $4\exp(2v^2/n)$. We will keep the precise exponent and allow a small loss of degree in exchange for a prefactor independent of $n$.

\begin{lemma}\label{lm:bern}
Let $n$ and $v$ be integers with $0\le v\le n$ and $n>0$. Let $P$ have degree at most $v$ and absolute value at most one on $[0,1]$. Every Bernstein coefficient in degree $n$ is bounded in magnitude by $(n+1)e^{F(n,v)}$. For $v\le n_0\le(1-\xi)n$ and $0<\xi<1$, another bound is $C_\xi e^{F(n_0,v)}$.
\end{lemma}
\begin{proof}
The endpoint coefficients are immediate. For $0<i<n$ put $p=i/n$ and $\rho=p/(1-p)$. Apply Cauchy's coefficient formula on $z=\rho e^{\mathrm i\theta}$ to
\[
             (1+z)^n P(z/(1+z))=\sum_{j=0}^n\binom nj a_j z^j .
\]
Set $s=2\sqrt{p(1-p)}|\sin(\theta/2)|$. Then $|1+z|/(1+\rho)=\sqrt{1-s^2}$. We have $2z/(1+z)-1=(w+w^{-1})/2$ where $w=(\sqrt z+\mathrm i)/(\sqrt z-\mathrm i)$ or its reciprocal, chosen with $|w|\ge1$. Thus $|w|^2=(1+s)/(1-s)$. The function $w^{-v}P((w+w^{-1}+2)/4)$ is bounded by one on the unit circle and analytic on its exterior including infinity. The maximum modulus principle gives $|P(z/(1+z))|\le |w|^v$. Consequently the left side of the coefficient formula divided by $(1+\rho)^n$ has magnitude bounded by
\[
        (1-s)^{(n-v)/2}(1+s)^{(n+v)/2}.
\]
Any singularity at $z=-1$ is removed in the product. This bound is maximal at $s=v/n$ with value $e^{F(n,v)}$, interpreting endpoints by continuity. For the second estimate retain a factor $(1-s^2)^{(n-n_0)/2}$ and apply the same maximum with $n_0$ in place of $n$ to the remainder.

Divide the integral average by $\binom ni\rho^i/(1+\rho)^n$, a mode probability of $\mathrm{Bin}(n,p)$ by consecutive ratios. This is at least $1/(n+1)$, proving the first bound. It is also at least $c/(1+\sqrt{np(1-p)})$, since at least three quarters of the mass lies within two standard deviations. For the second estimate the retained factor is at most $\exp(-\xi n s^2/2)$. Its integral average is $O_\xi((1+\sqrt{np(1-p)})^{-1})$ using $|\sin(\theta/2)|\ge|\theta|/\pi$ for $|\theta|\le\pi$. The factors cancel.
\end{proof}

\subsection{A pilot sample and simultaneous estimates}\label{sec:pilot}

\begin{proposition}\label{prop:improved}
Set $A=\log(T/\max\{T_0,\sqrt m\})$ and suppose $A\to\infty$. Put
\[
              u_A=\max\{0\le v\le d:2F(d,v)\le A\}.
\]
Then
\[
        S(m,T,d)\le (2+o(1))\sqrt{m V\big(\ell/(8u_A^2)\big)}.
\]
\end{proposition}

\begin{proof}
For bounded $d$, $u_A=d$ eventually. Use the order-$d$ estimate of Section~\ref{sec:samples} before rounding, with $\lambda=\sqrt{mV(\ell/(8d^2))}$ and $B=O_d(\ell)$ bounding the norm of each observation as in~\eqref{eq:sparseupdate}. Put $\eta=\sqrt{\lambda/T}/B$. Since $T\gg T_0\asymp_d\sqrt{m\ell}$ the step condition holds, and the two errors in~\eqref{eq:online} after division by $T$ total $O(B\sqrt{\lambda/T})=o(\ell)$. The charge estimate~\eqref{eq:response} proves the bound.

Now suppose $d\to\infty$. We may cap $d$ at $\lfloor\ell\rfloor$, recomputing $A$ after the cap. Indeed $A$ changes by $o(1)$ at most, and on a capped subsequence both the old and the new $u_A^2/\ell$ tend to infinity by the bounds on $I$. Thus both terminal values tend to zero. With $d\le\ell$ we have
\[
         w=u_A^2/d\to\infty,\qquad w\le A,\qquad T=T_0e^A.
\]
Indeed $w=d$ at saturation, and otherwise $w\ge A/(2\log2)$.

Fix $0<\xi<1/8$. Use $h=\lfloor d^{1/4}\rfloor$ initial ranks, $u_0=\lfloor\xi d\rfloor$ sampled positions in a block, and $n=d-h-u_0$ probes. Take $v=\lfloor(1-4\xi)u_A\rfloor$. Write $n_0=\lfloor(1-2\xi)d\rfloor$, $E=F(n_0,v)$. For all large $m$,
\[
          2E\le(1-4\xi)A,\qquad n+1-n_0\ge\xi d/2.
\]
The first follows from the increase of $I(x)/x$ and $v/n_0\le u_A/d$.

\lab{A sharper coefficient bound.}
Write $a_i'$ for the degree-$n$ Bernstein coefficients of $P_v$. Then
\[
                |a_i'|\le C_\xi e^E/(w(i+1)).
\]
Apply Lemma~\ref{lm:bern} to $xP_v(x)$ of degree $v$ in Bernstein degree $n+1$, with reduced degree $n_0$. Its sup norm is at most $1/v^2$. Its coefficient at $i+1$ is $(i+1)a_i'/(n+1)$ by multiplication of the Bernstein basis by $x$. Since $v^2\asymp dw$, this proves the claim.

\lab{Ranks and pilot.}
Cover the deep interval from just above $k_0=\lceil\ell^{10}\rceil$ through $J=\lceil\sqrt m\,\ell\rceil$ by consecutive blocks $(k,k']$ with $k'=\lceil(1+\xi)k\rceil$, ending with the first block reaching or passing $J$. Write $J'$ for its end and $b=O_\xi(\ell)$ for the number of blocks. Put
\[
                V_*=V((1+2\xi)\ell/(8v^2)),\qquad
                \lambda=\sqrt{m V_*}.
\]
Here $V_*\asymp_\xi 1+q/w$ and $\lambda=O_\xi(T_0)$ since $q\ge1$.

On $\lceil\lambda w^2\rceil=o(T)$ pilot draws choose a uniform block and $u_0$ distinct uniform positions in it. Let $S$ be the set of all names observed. For a rival $a$ let $w'_a$ be its welfare contribution on the deep interval. On a single pilot draw its chance to be seen is at least $u_0 w'_a/b$, since at any position in $(k,k']$ its utility is at most $1/k$ and $k'-k\le k$. By $x(1-x)^l\le1/l$ on $[0,1]$ we have
\[
     \Pr(a\notin S) w'_a \le b/(u_0\lambda w^2)
                         =o(V_*/\lambda)
\]
for each rival's deep contribution $w'_a$. Give mass $\tau=\ell^{-4}$ to each name of $S$ at cost $o(\lambda)$, since $w\le d\le\ell$. Pay for the unseen contributions in expectation with uniform mass $o(\lambda)$.

\lab{Combining initial and deep charges.}
For a vector $y$ of mass $\lambda$ use the exact charges up through rank $h$ and put $R=(1-Y_h)_+$. At a deep rank $j\in(k,k']$ with $a_j\in S$, let $C_j$ count all earlier names in $S$ on the ballot. Use
\[
               b_j=\frac{(R-y_{a_j})_+}{j}P_v(C_j/k').
\]
Give zero charge elsewhere. For a seen rival this dominates the shortfall on those ranks against $y+\tau\one_S$, since $P_v(C_j/k')\ge1-\tau C_j$ and $0\le(R-y_{a_j})_+\le1$. For the initial ranks retain the same charges whether or not the name belongs to $S$.

The deep part of $\sum_j y_{a_j}b_j$ is at most
\[
     \frac{R^2}{4}\left(\frac1{k_0}
                  +\frac{1+2\xi}{v^2}\sum_{i=1}^{J'}\frac1i\right)
     \le R^2\frac{(1+2\xi)\ell}{8v^2}+o(V_*).
\]
Indeed $y(R-y)_+\le R^2/4$, the counts $C_j$ are distinct, $k'/j\le1+2\xi$, and $\log J'=\ell/2+O(\log\ell)$. Adding the initial charges gives at most $V_*+o(V_*)$ by the defining recursion.

\lab{The update.}
On each remaining draw observe the first $h$ positions and use the exact initial charges there. Choose one block uniformly and take $n$ independent probes with replacement, uniform through $k'$, on the same ballot. Independently sample $u_0$ distinct uniform positions in the block. Use the same probes for all $u_0$ estimates. At each such position with $a_j\in S$ use
\[
      \frac{b(k'-k)}{u_0 j}(R-y_{a_j})_+ a'_{I_j},
\]
where $I_j$ counts probes earlier than $j$ naming a member of $S$. Conditional on the ballot and block, $I_j\sim\mathrm{Bin}(n,C_j/k')$. Position $j$ has sampling probability $u_0/(b(k'-k))$, so the estimate, zero when unsampled, has conditional mean $b_j$ given the ballot. All other deep coordinates are zero. For a binomial variable $I$ with mean $\mu$, splitting at $\mu/2$ and applying the binomial tail bound gives $\E(1+I)^{-2}=O((1+\mu)^{-2})$. Hence, after factoring out the squared bound $O_\xi((q e^E/w)^2)$, the deep contribution to the expected squared norm is at most a constant times
\[
 \frac{u_0}{k'-k}\sum_{k<j\le k':\,a_j\in S}(1+n C_j/k')^{-2}
        \le \frac{u_0}{k'-k}(1+k'/n)=O_\xi(1).
\]
The inequality sums over distinct nonnegative counts and compares with the integral. Independence across estimated coordinates is unnecessary.
The initial charges have squared norm at most two. Thus the combined estimator satisfies
\[
                 \|Z\|_\infty=O_\xi(V_* e^E),\qquad
                 \E\|Z\|_2^2=O_\xi(V_*^2 e^{2E}).
\]
Use $\eta=e^{-E}\sqrt{\lambda/T}/V_*$ in~\eqref{eq:online}. The step condition holds, and after division by the number of updates both errors are $O_\xi(V_*e^E\sqrt{\lambda/T})=o(V_*)$. Conditional on $S$, the average vector and uniform mass $(1+o(1))\lambda$ therefore cover the initial and seen deep contributions, with the static mass as above. Averaging over the pilot and adding the unseen term is valid since all shortfall bounds use the full welfare vector on the payment side and each ballot has its rival at a single position.

The omission of ranks after $J'$ costs at most $m/J'=o(\lambda)$ in uniform mass. For the intermediate interval $h<j\le k_0$, a harmonic read costs $O(\sqrt{m\log\ell})=o(\lambda)$ when $d<\ell^{1/4}$, since $V_*\gtrsim\ell/d^2$. For larger $d$ use Lemma~\ref{lm:oneblock} on doubling blocks starting at $k=h$, with $u=\min(k,d)$, $t=\lfloor\sqrt m/u\rfloor$ and $\delta_j=\ell^{-1/100}(j+1)^{-2}$ for blocks numbered from zero. The cost divided by $\sqrt m$ is
\[
              O(\ell^{-1/100})+
              O\big(\ell^{4/100}(1+\log\ell)^9/h\big)=o(1)
\]
because $h\gtrsim\ell^{1/16}$. The sample count fits for each component and only one component is used by lottery. Thus the total mass is at most $(2+o(1))\lambda$. Let $\xi$ decrease to zero, using $V(L)\le V(cL)\le cV(L)$ for $c\ge1$ by the nonnegative terms in~\eqref{eq:V}.
\end{proof}

\subsection{Using rare large estimates}\label{sec:positive}

There is a way to use a higher degree than the variance estimate in Proposition~\ref{prop:improved} suggests. A lottery need only assign a name enough probability \emph{on average}. A very large weight on a rare record can make the required contribution. We will control the sum of the weights even when individual weights have large relative variance. The product below is related to the Poisson estimator discussed by Beskos et al.~\cite[Section 6]{poisson}. Here we use a fixed number of factors. The key inequality couples the polynomial charge to another of half its order.

\begin{proposition}\label{prop:positive}
Write $B'=A+\min\{A,\log\ell\}$. If $A\to\infty$ and $u_{B'}=o(\sqrt\ell)$, then
\[
             S(m,T,d)\le(1+o(1))\frac{\sqrt{m\ell/2}}{u_{B'}}.
\]
\end{proposition}

\begin{proof}
It suffices to treat $A=O(\log\ell)$ and $d\to\infty$. For $A\gg\log\ell$ the degrees in Proposition~\ref{prop:improved} and here are asymptotically equal by monotonicity of $I(x)/x^2$, and for bounded $d$ both equal $d$ eventually. We may also assume $d\le\ell$, since otherwise the lower bound $u_{B'}^2\gtrsim\min(d^2,dB')$ contradicts the hypothesis.

Use the blocks, pilot and sampling design of Proposition~\ref{prop:improved}, changing the parameters as follows. Take $0<\xi<1/8$ fixed. Use the largest even integer $v\le(1-4\xi)u_{B'}$, put $w=v^2/d$, $E=F(n_0,v)$ and set
\[
       L=\frac{(1+2\xi)\ell}{2v^2},\qquad
       \lambda=\sqrt{mL}/2,\qquad \beta=\lambda/m=L/(4\lambda).
\]
In particular $L\to\infty$, $w\asymp_\xi\min(d,A)\to\infty$, $2E\le(1-4\xi)B'$ and $T/\lambda\gtrsim_\xi e^A$. The three inequalities governing the estimates below, for every fixed $C>0$, are
\begin{equation}\label{eq:three}
  w^C e^{E-A}=o(1),\qquad w^C e^{E/2-A}=o(1),\qquad
  w^C e^{2E-A}=o(\ell).
\end{equation}
They follow from $B'\le 2A$, $B'\le A+\log\ell$ and the strict degree reduction.

\lab{One coordinate and its budget.}
Condition on the pilot set $S$. For a seen name $a$ define three numbers $B_a,M_a,C_a$ by taking the ballot mean, at its deep position $j\in(k,k']$, of
\[
             \frac{P_v(x)}j,\qquad \frac{P_{v/2}(x)}{2j},
             \qquad \frac1{jv^2 x},
       \qquad x=\frac{1+C_j}{k'}.
\]
Use zero when the name is outside the deep interval. As before $C_j$ counts earlier members of $S$ on that ballot. Thus $x$ is positive and at most one, and the last quantities sum over names to at most
\[
              \frac{1+2\xi}{v^2}H_{J'}\le (1+o(1))L
\]
on each ballot. The extra one in $1+C_j$ makes the first seen position harmless.

Write $Q=\cos(v\phi)$ for $x=\sin^2\phi$. Then $v^2xP_v(x)=1-Q^2$ and $v^2xP_{v/2}(x)/2=1-Q$. Cauchy--Schwarz with the last quantity $1/(jv^2x)$ as weight gives
\[
    M_a^2\le C_a(2M_a-B_a),\qquad 0\le B_a\le 2M_a.
\]
Choose the unique $\theta\in(1/2,1)$ satisfying $\theta(1-e^{-1/\theta})=1/2$. The left side increases strictly by $e^x>1+x$ for $x>0$ and straddles $1/2$ at the endpoints. Define
\[
      f(b)=1-\theta+\theta\exp((b-1)/\theta).
\]
We chose the mixture to make $f(0)=1/2$, the largest possible value compatible with the upper bound below. This will pay for initial positions in Section~\ref{sec:reserve}. We have
\begin{equation}\label{eq:mixture}
            \max\{1/2,b\}\le f(b)\le \frac1{2-b}
                              \qquad (0\le b<2).
\end{equation}
The lower bounds follow by monotonicity and the tangent at one. For the upper bound write $y=1-b$. The difference $1/(1+y)-f(1-y)$ is zero at $0$ and $1$. Its derivative has the sign of $2\log(1+y)-y/\theta$. This is negative for $-1<y<0$. On $(0,1)$ it starts positive and can change sign at most once, by strict concavity. The difference is therefore nonnegative throughout.

Consequently for $r\ge0$, with the middle expression at $r=0$ defined as zero and $D_\theta=f(2)$,
\begin{equation}\label{eq:positive}
 B_a+2(r-M_a)\ \le\
       r f(2+(B_a-2M_a)/r)\ \le\ C_a+D_\theta(r-M_a)_+.
\end{equation}
The tangent bound holds on the whole real line. At $r=M_a>0$ use~\eqref{eq:mixture} and $M_a^2\le C_a(2M_a-B_a)$. As a function of $r>0$ the middle expression has derivative $1-\theta+(\theta+t)e^{(1-t)/\theta}$ with $t=(2M_a-B_a)/r\ge0$. This lies between zero and $D_\theta$ and the function is continuous at zero. This proves the right inequality also in the zero cases. The sign of $B_a-2M_a$ will protect the cost even after estimating $M_a$.

\lab{Three estimates on a draw.}
On a deep sample as in the preceding upper bound count probes through $j$ itself when forming $I_j$. Hence $I_j\sim\mathrm{Bin}(n,x)$ given the ballot and block. Estimate $B_a,M_a$ by the degree-$n$ Bernstein coefficients of their respective polynomials $P_v,P_{v/2}/2$ at $I_j$, multiplied by
\[
                     D_j=\frac{b(k'-k)}{u_0 j}.
\]
Write these unbiased estimates as $Z_a,X_a$. Also put $G_a=D_j/(1+I_j)$, $g_a=\E G_a$. All three estimates are zero unless the name was one of the $u_0$ sampled positions in the block and belongs to $S$. All expectations in this construction are conditional on $S$.

The coefficient proof in Proposition~\ref{prop:improved}, using $F(n_0,v/2)\le E/4$, gives
\[
 \begin{aligned}
   0\le G_a&\le CwL,&
   |Z_a|&\le Ce^E G_a/w,& |X_a|&\le Ce^{E/4}G_a/w,\\
   \sum_a g_a&\le CwL,&
   \E\sum_a X_a^2&\le C e^{E/2}L^2,&
   \E(Z_a^2+X_a^2)&\le C e^{2E} Lg_a/w .
 \end{aligned}
\]
Here and in this proof $C$ in an estimate is a positive constant depending at most on $\xi$, allowed to change. For the first-moment sum use
$\E(1+I_j)^{-1}\le1/((n+1)x)$ by the binomial formula and sum the distinct counts as for $C_a$. This gives $O_\xi(\ell/d)$. For the squared sum use the squared reciprocal estimate from the same proposition, giving $\E\sum_a G_a^2=O_\xi((wL)^2)$. For the individual moment use the displayed upper bound on $G_a$. Jensen's inequality gives $\E(1+I_j)^{-1}\ge1/(1+nx)$, hence $B_a,M_a\le C g_a$ by~\eqref{eq:kernel} and $v^2\gtrsim n$.

\lab{Filtering and normalization.}
Divide the remaining draws into three independent batches, each of size comparable to $T$. In the first mark every name whose empirical mean of $G_a$ exceeds $w^3 L/\lambda$. The expected number marked is $O(\lambda/w^2)$. For any $g_a>2w^3 L/\lambda$ the probability of no mark is at most $\exp(-cTg_a/(wL))$. This is the lower tail bound for sums of independent variables in $[0,1]$ after scaling, obtained by bounding $e^{-x}$ by its chord there and applying Markov's inequality. Thus
\[
            B_a\Pr(a\text{ unmarked})=o(L/\lambda)
                  \qquad(g_a>2w^3 L/\lambda)
\]
uniformly, using $x e^{-x}\le1$ and~\eqref{eq:three}. Give each marked name mass one.

Use the second batch to compute the empirical mean $\widehat M_a$ of $X_a$. Write $\delta=L/(\lambda w)$ and set $r_a=0$ for $\widehat M_a<2\delta$, and otherwise
\[
                     r_a=\min\{w^5L/\lambda,\widehat M_a-\delta\}.
\]
By the total squared error estimate,
\[
       \E\sum_a(r_a-M_a)_+
       \le\delta^{-1}\E\sum_a(\widehat M_a-M_a)^2
       \le C w L e^{E/2}\lambda/T=o(L).
\]
For $g_a\le 2w^3 L/\lambda$ one also has
\[
                      \E(M_a-r_a)_+=o(L/\lambda)
\]
uniformly. Indeed $M_a\le Cg_a$ is below the upper cap, so this error is at most $2\delta$ plus the expected absolute error of $\widehat M_a$. Its variance is at most $Ce^{E/2} Lg_a/(wT)$ by the individual second moment proof with $X_a$ alone. Apply~\eqref{eq:three}.

\lab{Nonnegative products.}
Let the last batch have size $N$. If $r_a>0$ form
\[
        W_a=r_a\left[1-\theta+\theta\prod_{t=1}^{N}
                 \left(1+\frac{1+(Z_{t,a}-2X_{t,a})/r_a}{\theta N}\right)\right],
\]
using zero for $r_a=0$. Every factor is positive for large $m$ since $r_a\ge\delta$ when used and $w e^E\lambda/T=o(1)$. By independence the conditional expectation given $r_a$ is at most the middle expression in~\eqref{eq:positive}. For $g_a\le2w^3 L/\lambda$ it differs from that expression by $o(L/\lambda)$, since $|1+(B_a-2M_a)/r_a|=O(w^4)$ for $r_a>0$, the positive part is at most one, and $N\ge m^{1/2}$ for large $m$. This follows by expanding $N\log(1+x/N)$ with an error $O(x^2/N)$.

In this same range we have uniformly for $r_a>0$
\[
 \E[W_a^2\mid r_a]\le r_a^2
       \exp\!\left(2/\theta+\frac{C}{N}
           \left(1+\frac{e^{2E} Lg_a}{w r_a^2}\right)\right)
                   \le (L/\lambda)^2 m^{o(1)} .
\]
Use convexity of the square on the mixture, expand the square of one factor of the product, use $B_a-2M_a\le0$ in the linear term and then $1+x\le e^x$. The last exponent apart from the constant is $O(1/N+w^4 e^{2E}\lambda/N)=o(\ell)$ by~\eqref{eq:three}. Cap $W_a$ at $m^{1/10}L/\lambda$, writing $W'_a$ for the result. This costs $o(L/\lambda)$ in expectation in this range by the second moment. Thus
\[
 \E W'_a\ge B_a-o(L/\lambda)\quad (g_a\le 2w^3 L/\lambda),
             \qquad \E\sum_a W'_a\le (1+o(1))L,
\]
by both sides of~\eqref{eq:positive}. No individual second moment is needed for large $g_a$.

\lab{Total mass and welfare.}
In addition to mass one on each marked name, give every seen name mass $W'_a/(4\beta)$, and keep the pilot mass $\tau$ per seen name. The expected total is at most $(1+o(1))\lambda$. Conditional on $S$, changing one draw of the three batches affects at most $2d$ names and changes this total by $O(d m^{1/10})$. Since $T=m^{1/2+o(1)}$ in the present range, the probability of exceeding its conditional expectation by $\lambda/\ell$ is at most $\exp(-m^{1/4})$ for large $m$ by the bounded differences estimate. Thus take a deterministic budget $(1+o(1))\lambda$ covering the uniform bound and this deviation. Discard the allocation on overflow and fill any unused budget uniformly. The loss of expected mass per name from overflow is $o(m^{-2})$.

For a seen rival let $z_a$ be the expected mass from marks and products conditional on $S$, before applying the overflow rule. This expectation includes runs that will overflow. Its mean deep shortfall after also using the pilot mass is at most
\[
                (1+o(1))B_a(1-z_a)_+ .
\]
Indeed the earlier seen names give at least $\tau C_j$ protection, and
$P_v(x)\ge (1-o(1))(1-\tau C_j)_+$ by~\eqref{eq:kernel}, since $v^2/k_0=o(\tau)$. For a regular name $z_a\ge B_a/(4\beta)-o(1)$ and the displayed shortfall is at most $(1+o(1))\beta$ by maximizing the quadratic in $B_a$. For a name with $g_a>2w^3 L/\lambda$ the marking bound suffices. The overflow error is negligible. Add uniform mass $(1+o(1))m\beta$, covering also unseen deep contributions by the pilot argument. This yields cost $(2+o(1))\lambda$.

Finally the initial $h$ ranks cost $O(\sqrt m)=o(\lambda)$ by Proposition~\ref{prop:finite} with charges restricted to these ranks, omitting the tail term since this component pays only for these ranks. The middle and final ranks cost $o(\lambda)$ as in Proposition~\ref{prop:improved}, with only one component chosen by lottery. Let $\xi$ tend to zero. This proves the proposition.
\end{proof}

\subsection{A reserve for the first positions}\label{sec:reserve}

For a bounded terminal reward the cost of the first few positions matters. A single candidate can be near the top on some ballots and deep on others. We give a rule paying for both kinds of occurrence with the same vector.

\begin{proposition}\label{prop:reserve}
Suppose $A\to\infty$, $A=O(\log\ell)$ and $u_{B'}\asymp\sqrt\ell$. Write $\Lambda=\ell/(8u_{B'}^2)$. Then
\[
           S(m,T,d)\le (2+o(1))\sqrt{2m V(\Lambda/2)} .
\]
In particular this gives the lower equivalent in Theorem~\ref{th:sharp} when $\liminf\Lambda\ge1$.
\end{proposition}

We first explain the budgeting identity. Suppose $p\ge0$ is a reserve on one name, $a$ the initial shortfall after using the reserves, and $B,M$ the two deep charges with a factor of the squared residual. The desired shortfall is $\beta>0$. Assume
\begin{equation}\label{eq:res-constraint}
        2a+\frac M{8p}\le\beta,\qquad 0\le B\le 2M .
\end{equation}
A zero numerator permits zero denominator with value zero. For $M>0$ set $b=B/M$, $W=M f(b)$, and otherwise put $W=0$. Then
\begin{equation}\label{eq:res-payment}
                       z=p+(W-M/2)/(4\beta)
\end{equation}
satisfies $z\ge p$ and $a+B/(4z)\le\beta$. Indeed $f(b)\ge1/2$ for $b\ge0$. To check the second claim for $M>0$, put $x=a/\beta<1/2$. By~\eqref{eq:res-constraint} it suffices that
\[
       (1-x)\left(\frac{x}{1-2x}+f(b)\right)\ge b .
\]
The minimum of $(1-x)f(b)-b$ over real $b$ is $-(1-\theta)x+\theta\log(1-x)$, attained at $b=1-\theta\log(1-x)$. The remaining term $x(1-x)/(1-2x)$ is at least $x/(1-x)$, which dominates both $x$ and $-\log(1-x)$. This proves the identity. The subtraction in~\eqref{eq:res-payment} uses the lower-order estimate. The cost bound uses $W\le C_c$ as in~\eqref{eq:positive}.

\begin{proof}[Proof of Proposition~\ref{prop:reserve}]
Use the design, parameters and estimates of Proposition~\ref{prop:positive}, except that here
\[
       L=(1+2\xi)\ell/(2v^2)\asymp1,\quad
       V_0=2 V(L/8),\quad
       \lambda=\sqrt{m V_0},\qquad \beta=V_0/\lambda .
\]
We have $d\asymp\ell/A$, $w\asymp A$, $\lambda\asymp\sqrt m$, $T=m^{1/2+o(1)}$ and~\eqref{eq:three} still holds. Indeed $d$ must diverge, $u_{B'}/d\to0$ by $B'=O(\log\ell)$, and $u_{B'}^2\asymp dA$. The exponent $E=F(n_0,v)$ has order $A$. Constants can depend on the bounds implicit in the hypotheses and on $\xi$. Condition on the pilot set $S$ and keep its mass $\tau$ per name.

For a reserve vector $p$ let $a_c(p)$ be the ballot mean of the exact charge $(1-\sum_{i\le j}p_{a_i})_+/j$ when name $c$ occurs at $j\le h$, zero elsewhere. Write
\[
                 R(p)=\left(1-\sum_{i\le h}p_{a_i}\right)_+ .
\]
In $B_c(p),M_c(p),C_c(p)$ multiply each of the three deep quantities defining $B_c,M_c,C_c$ by $R(p)^2$ before taking the ballot mean. The estimates in Proposition~\ref{prop:positive} hold with these multipliers. For a set $H\subseteq S$ use these three functions only on $H$, setting them to zero elsewhere. We have
\begin{align}
      2\sum_c p_c a_c(p)+\tfrac14\sum_c C_c(p)
       &\le 2\,\E\sum_{j\le h}
              \frac{p_{a_j}(1-\sum_{i\le j}p_{a_i})_+}{j}
                          +\tfrac{L+o(1)}4\,\E R(p)^2
        \le V_0+o(1),\label{eq:res-cost}\\
                         C_c(p)-M_c(p)/2&\ge0 . \notag
\end{align}
The first uses the ballotwise harmonic sum and the recursion after clipping the list at total one. The second holds even inside the expectation since $1-Q\le2$ in the double-angle calculation. Thus this difference is convex in $p$.

\lab{Filtering.}
Use four fresh batches, each of size comparable to $T$. In the first use $G_c$ without any residual multiplier. Its mean is still denoted by $g_c$. For its empirical mean $\hat g_c$ take
\[
  H=\{c:\ \beta/w^2\le\hat g_c\le w^3\beta\}.
\]
Mark names above the upper cutoff and give each mass two. Call $g_c>2 w^3\beta$ large. Each large name has probability of no mark at most $\exp(-c_0 T g_c/w)$ with a positive constant $c_0$, by the earlier lower-tail estimate. Uniformly over the other names,
\begin{equation}\label{eq:res-omit}
    g_c\Pr(\hat g_c<\beta/w^2)=o(\beta).
\end{equation}
Indeed this is immediate for $g_c\le2\beta/w^2$, and the same tail estimate applies above it. Marked names will also receive the reserves below, with no deep term in the update.

We give the details of concentration because the updates depend on previous answers. In this proof \emph{with high probability} means with conditional failure probability $o(m^{-6})$, uniformly over $S$. There are $O(\lambda/w^2)$ marks and $|H|=O(w^3\lambda)$ with high probability, since $\sum_c\hat g_c=O(w)$ with this probability. For the latter use the mean bound and bounded differences, as the sum on one draw is bounded by a power of $\ell$. Also, for any fixed $D>0$, with high probability
\begin{equation}\label{eq:res-large}
                    \sum_{c\in H:\ g_c\ {\rm large}}g_c=o(w^{-D}).
\end{equation}
The sum is at most twice the sum of absolute estimation errors on the fixed set of large names, of size $O(\lambda/w^2)$. By Cauchy--Schwarz and $\E\sum G_c^2=O(w^2)$, the mean of this error sum is $O(\sqrt{\lambda/T})$. Changing one draw changes the sum by at most a power of $\ell$ divided by the batch size, proving the assertion.

\lab{Finding the reserve.}
Split the second batch into $\lceil w^{100}\rceil$ independent runs of equal length $N$, dropping any remainder. Thus $N\asymp T/w^{100}$, which leaves~\eqref{eq:three} valid with any additional fixed power of $w$. In a single run set
\[
   K=w^{12},\quad \delta=w^{-6},\quad \eta=\exp(-3E/4),
   \qquad
   F_c(p)= 2a_c(p)+\frac{M_c(p)}{8(p_c+\delta)} .
\]
Here $F_c$ with a subscript denotes a charge. Each $F_c$ is convex since $R(p)^2/(p_c+\delta)$ is convex by Cauchy--Schwarz. Start with zero reserves. With $p_t$ chosen before draw $t$, estimate $F(p_t)$ by $Y_t$ using the actual initial charges and $R(p_t)^2X_c$ for the numerator of the second term on $H$. This uses at most $d$ positions. Update each coordinate by
\[
            p_{t+1,c}=[p_{t,c}+\eta(Y_{t,c}-\beta)]_{[0,K]} .
\]
Write $\bar p=N^{-1}\sum_t p_t$. An overline on a time-dependent expression denotes the same average. We prove three bounds:
\begin{align}
 \beta\sum_c\bar p_c+\tfrac14\sum_c (C_c(\bar p)-M_c(\bar p)/2)
                         &\le V_0+o(1)  &&\text{with high probability},\label{eq:res-mass}\\
 \sum_c (M_c(\bar p)/8-\beta\bar p_c)_+
                         &=o(1) &&\text{with high probability},\label{eq:res-floor}\\
 \E[F_c(\bar p)\mid H] &\le(1+o(1))\beta
                         &&\text{for each name that is not large}.\label{eq:res-coordinate}
\end{align}
In the last bound conditioning can include the whole first batch.

To see~\eqref{eq:res-mass}, expand the squared norm in the update. Projection can only decrease that norm. Hence
\[
 \beta\sum_c\bar p_c\le
    \overline{\langle p_t,Y_t\rangle}
      +\tfrac\eta2\,\overline{\|Y_t-\beta\one\|_2^2}.
\]
The conditional second moment of $Y_t$ in squared norm is $O(1+w^{12}e^{E/2})$ by the bound for $X$, and $m\beta^2=O(1)$. Thus the quadratic error is $o(1)$ in conditional mean at every step. Both the squared norm of $Y_t-\beta\one$ and $|\langle p_t,Y_t\rangle|$ are bounded by powers of $\ell$ deterministically, using the at most $d$ nonzero entries of $Y_t$. By the bounded martingale difference inequality either average differs from the average of its conditional means by at most $m^{-1/10}$ with high probability. Indeed for increments bounded by $P$ the failure bound is $2\exp(-c_0 N m^{-1/5}/P^2)$, by applying the exponential moment bound for a bounded centered variable conditionally at each step. Now
$\langle p,F(p)\rangle\le 2\sum_c p_c a_c(p)+\sum_c M_c(p)/8$.
Apply~\eqref{eq:res-cost} and convexity of the difference in~\eqref{eq:res-mass}.

\lab{The upper cap.}
A direct estimate of the discarded increments at $K$ could lose a factor $e^{E/4}$. Use a differentiable function $\psi$ with $\psi(0)=0$ and slope one up to $K/2$, decreasing linearly to zero at $K$, then zero thereafter. Its slope is $2/K$-Lipschitz. Put $s_{tc}=\psi'(p_{t,c})$, $J_{tc}=\one_{\{p_{t,c}\ge K/3\}}$. Since $\eta\|Y_t\|_\infty=o(1)$ by the bound on $X$, the Taylor error vanishes for $J_{tc}=0$. Lower clipping increases the value of $\psi$, and upper clipping preserves it. Summing its increments and using $0\le\psi(p_{N+1,c})\le K$ gives
\begin{align}
 \overline{F_c(p_t)}-\beta
 &\le K/(\eta N)
   +\overline{s_{tc}(F_c(p_t)-Y_{t,c})}
   +\overline{J_{tc}F_c(p_t)}
   +\tfrac{\eta}{K}\overline{J_{tc}(Y_{t,c}-\beta)^2}.
                                                        \label{eq:res-cap}
\end{align}
Where $J_{tc}=1$ the initial charge is zero, so $F_c(p_t)=O(g_c/K)$ there and the conditional second moment of $Y_{t,c}$ is $O(e^{E/2}g_c/(wK^2))$ by the individual moment estimate. Since $K/(\eta N)=o(\beta)$ by~\eqref{eq:three}, taking expectations proves~\eqref{eq:res-coordinate} by convexity for $g_c\le 2w^3\beta$.

For~\eqref{eq:res-floor} it suffices to bound the sum on $H$ of the positive parts on the left of~\eqref{eq:res-cap}, multiplied by $K+\delta$. Indeed by convexity
\[
           M_c(\bar p)/8\le (\bar p_c+\delta)\overline{F_c(p_t)},
                 \qquad |H|\delta\beta=o(1)
\]
with high probability. Consider the four terms of~\eqref{eq:res-cap}. The first after summation and multiplication is $O(K^2w^3\lambda/(\eta N))=o(1)$. The last costs $o(1)$ by the squared norm estimate. The third costs at most a constant times
\[
     \sum_{c\in H:\ g_c\ {\rm large}}g_c+
        w^3\beta\sum_c\overline{J_{tc}}
    \le o(1)+O\left(w^3\beta \sum_c\bar p_c/K\right)=o(1)
\]
by~\eqref{eq:res-large} and~\eqref{eq:res-mass}.

For completeness the second term has sum of absolute values $o(w^{-D})$ on $H$ with high probability for every fixed $D$. To see this, let $v_t$ on $H$ have coordinates $s_{tc}(F_c(p_t)-Y_{t,c})/N$. Its conditional mean is zero. Apply the smooth upper bound $\sum_{c\in H}\sqrt{x_c^2+\rho^2}$ for the sum of absolute values to the successive partial sums of $v_t$, with $\rho=w^{-D-6}/\lambda$. The initial value is $|H|\rho=o(w^{-D})$. The linear increments have conditional mean zero and magnitude bounded by a power of $\ell$ divided by $N$, as each gradient entry has absolute value at most one and the same bound holds for $\sum|v_{t,c}|$. Their sum is at most $m^{-1/10}$ with high probability. The Taylor remainders total at most
\[
       \frac1{2\rho}\sum_t\|v_t\|_2^2
         =O\left(\frac{1+w^{12}e^{E/2}}{N\rho}\right)=o(w^{-D})
\]
using the squared norm bound and its conditional version. This proves~\eqref{eq:res-floor}.

\lab{Averaging the reserves.}
Use the mean of the reserve vectors $\bar p$ from these runs, writing $\bar p$ for this new mean from now on. All three bounds persist by convexity, since the discarded terms in~\eqref{eq:res-floor} are positive parts of convex functions. The failure bounds above are exponentially small in a power of $m$, so the union over runs is harmless. Conditional on the first batch alone we now have
\begin{equation}\label{eq:res-average}
         \E|\bar p_c-\E\bar p_c|\le K/w^{50}
\end{equation}
by independence and the cap. This step will let us use the ordinary mean of the deep charge together with the ordinary mean reserve.

\lab{The payment.}
Conditional on the first two batches, use the third and fourth to form $r_c,W'_c$ as in Proposition~\ref{prop:positive}, only on $H$ and with the estimates $X_c,Z_c$ multiplied by $R(\bar p)^2$. Reduce the threshold $\delta$ of that product construction to $\beta/w^{12}$, keeping its upper caps unchanged. Those calculations apply because any fixed power of $w$ is allowed in~\eqref{eq:three}. In particular for $g_c\le 2w^3\beta$ the conditional means satisfy
\[
 \E|r_c-M_c(\bar p)|=o(\beta/w^7),\qquad
 \E W'_c\ge \mathcal W(B_c(\bar p),M_c(\bar p))-o(\beta/w^7),
 \quad \mathcal W(B,M)=M f(B/M)
\]
with zero for $M=0$. For the first estimate the threshold loss is at most $2\beta/w^{12}$ and the standard deviation is $O(\sqrt{e^{E/2}g_c/(wT)})$. For the second use the derivative bound in~\eqref{eq:positive}, then the product and truncation estimates. The truncation loss is at most $\beta m^{-1/10+o(1)}$. On the full set $H$, including large names, we have
\[
     \E\sum_c(r_c-M_c(\bar p))_+=o(1),\qquad
     \E W'_c\le C_c(\bar p)+D_\theta\,\E(r_c-M_c(\bar p))_+ .
\]
Use the third batch also to repeat the first marking test, on $G_c$ without a multiplier. Give a further mass two to each name passing this second upper cutoff. These marks have the same cost bound and are independent of the first batch. No independence from the products is needed.

Give $\bar p_c$ to names outside $H$. On $H$ use instead
\[
              \left(\bar p_c-\frac{r_c}{8\beta}\right)_+
                         +\frac{W'_c}{4\beta}+2w^{-6}.
\]
The conditional expected cost times $\beta$ is at most $V_0+o(1)$ whenever the first two batches satisfy the high probability bounds. Indeed dropping the positive part would give this by~\eqref{eq:res-mass}, up to $o(1)$ from the marks, pilot, last summand and estimation errors. For the subtraction, $\sum_{c\in H}\E(M_c(\bar p)-r_c)_+=o(1)$ by the individual error bound times $|H|$ on names that are not large, and by~\eqref{eq:res-large} and $M_c(\bar p)=O(g_c)$ on the others. Restoring it costs $o(1)$ by~\eqref{eq:res-floor} and the positive estimation error. Each of the last two batches changes this mass before multiplication by $\beta$ by $O(d m^{1/10})$ per changed draw, since only the sampled coordinates on that draw can change. Bounded differences therefore give cost at most $(1+o(1))\lambda$ with high probability. Discard on overflow above this deterministic budget and top up uniformly. The expected loss per name is $o(m^{-2})$ since each unnormalized payment is bounded by a fixed constant times $K+m^{1/10}+w^5$. We can check coverage before this modification.

\lab{Why one name can be paid in both roles.}
Condition now on the first batch alone, still with $S$ fixed. We estimate payments before discarding any run for overflow and account for that loss separately. Write $p^0=\E\bar p$. By the second marks every large name has expected mass at least one even conditional on this information. The first marks likewise cover all marked names. Each other name has expected mass at least $\min(1,p^0_c)$, as follows. This is immediate outside $H$. For $c\in H$ that is not large, put
\[
         P=p^0_c+\delta,\qquad B=\E B_c(\bar p),\qquad M=\E M_c(\bar p),
         \qquad a=a_c(p^0),\qquad \delta=w^{-6}.
\]
The expected mass excluding the pilot is at least
\[
                        P+\frac{\mathcal W(B,M)-M/2}{4\beta}.
\]
Indeed use the individual error bounds and convexity of $\mathcal W$ as the perspective of the convex function $f$, with $2w^{-6}$ absorbing the errors and the addition of $\delta$. This proves the assertion since $\mathcal W(B,M)\ge M/2$.

By~\eqref{eq:res-coordinate}, convexity of $a_c$ and~\eqref{eq:res-average},
\[
             2a+\frac{M}{8P}\le(1+o(1))\beta
\]
since replacing $\bar p_c+\delta$ by $P$ in the denominator costs at most $O(g_c\delta^{-2}K/w^{50})=o(\beta)$ in expectation. Choose $\beta'\ge\beta$, $\beta'=(1+o(1))\beta$, to absorb this error uniformly. By~\eqref{eq:res-constraint}--\eqref{eq:res-payment}, with target $\beta'$ and reserve $P$, the expected mass is at least a $z\ge P$ with $a+B/(4z)\le\beta'$. The increase is nonnegative so replacing $\beta'$ by $\beta$ in the actual payment can only help.

Apply~\eqref{eq:short} to the conditional \emph{mean} payment, including the pilot. For an early occurrence the mean charge is bounded by $a$. At a deep occurrence of $c$ considered here the initial ranks protect at least $1-R(p^0)$, since clipping any reserve to one does not change the positive residual. Earlier seen names add at least $\tau C_j$ in pilot mass. Hence the shortfall there is at most
\[
 \frac{(R(p^0)-z)_+(1-\tau C_j)_+}{j}
 \le (1+o(1))\frac{R(p^0)^2 P_v(x)}{4zj},
                    \qquad x=(1+C_j)/k' .
\]
Here $(u-t)_+\le u_+(1-t)_+$ for $u\le1$, $t\ge0$, and~\eqref{eq:kernel} gives the polynomial bound since $v^2/k_0=o(\tau)$ for the polynomial order $v$. The mean is at most $(1+o(1))B/(4z)$ by convexity of $R^2$.

Outside $H$ an unmarked name that is not large has only its initial charge to pay under~\eqref{eq:res-coordinate}. For such a seen name the omitted deep contribution after pilot protection is at most $O(g_c)$ by the same polynomial bound with residual at most one. Its expectation over omission is $o(\beta)$ by~\eqref{eq:res-omit}. Unseen contributions are covered as in Proposition~\ref{prop:improved}. Adding uniform mass $(1+o(1))m\beta$ now covers all initial and deep contributions in expectation. The other ranks cost $o(\lambda)$ by the block construction there. Let $\xi$ decrease to zero to obtain the proposition.
\end{proof}

\subsection{Suppressing the discrepancy away from zero}\label{sec:oversample}

For the converse put $A=\log(T/\max\{T_0,\sqrt m\})\to\infty$ as above and
\[
                         B'=A+\min\{A,\log\ell\}.
\]
Use $u=u_{B'}$. We will show
\begin{equation}\label{eq:bracketlower}
             S(m,T,d)\ge(2-o(1))\sqrt{m V(\ell/(8u^2))}.
\end{equation}
By the table lower bound we can pass over subsequences on which $u/\sqrt\ell\to\infty$ or $u/d\to1$. Indeed in the former case the full-ranking equivalent suffices, and in the latter $V(cL)\le cV(L)$ for $c\ge1$ suffices. It remains to consider $u=O(\sqrt\ell)$ and $u/d\le1-\gamma_0$ for a fixed $\gamma_0>0$. Then
\[
 B'=2F(d,u),\quad u^2/d\asymp A,\quad
 A=O(\sqrt\ell),\quad d=O(\ell/A)=o(\ell),\quad T=T_0 e^A.
\]
The bound on $A$ follows also from $F(d,u)\le u\log2$. Take small fixed $\gamma>0$ and $0<\xi<\gamma/8$ with
\[
      s=\lceil(1+\gamma)u\rceil\le(1-\gamma_0/2)d,\quad
      w=s^2/d,\quad h=\lfloor\xi s\rfloor,\quad G=F(d,(1-2\xi)s).
\]
Thus $w\asymp A\to\infty$ and $2G\ge(1+c_\gamma)B'$ by convexity for some fixed $c_\gamma>0$. All constants below can depend on these fixed parameters.

We will compare flag counts at the $d-1$ positions other than the rival's position. A simple bound on each count separately can cost powers of $d$. Instead we control a weighted sum, using a polynomial that retains the extreme node at zero and reduces the contribution away from it.

\begin{lemma}\label{lm:taper}
For $f_i(x)=\binom{d-1}{i}x^i(1-x)^{d-1-i}$ there are a probability measure $\pi$ and a positive measure $\nu$ on $[0,1]$ with rational polynomial moments such that, writing $\mu(\dd x)=x\pi(\dd x)$,
\[
   \mu([0,1])=\nu([0,1]),\qquad
   \nu(\{0\})=1/s^2,\qquad
   \sum_{i=0}^{d-1}(1+i)|\nu(f_i)-\mu(f_i)|
                  =O\left(\frac{(1+w)e^{-G}}{s^2}\right).
\]
\end{lemma}
\begin{proof}
Use order $s$ in Lemma~\ref{lm:nodes}. Multiply both $\pi_s$ and $\nu_s$ by $P_h^2$, restoring the mass of the former to one by adding a point mass at zero. By~\eqref{eq:kernel} this is possible and the latter's atom at zero is unchanged. The masses of $\mu,\nu$ agree because $2h-2<s$. The multiplying polynomial has rational coefficients.

Write $z=e^{t+\mathrm i\theta}$, $x=(2-z-z^{-1})/4$, where
\[
              t=\operatorname{arctanh}((1-2\xi)s/d).
\]
Then $t\asymp s/d$ is bounded and $st\to\infty$. For $|\theta|\le\pi$ we have
\[
 \begin{split}
        |x|+|1-x|&=\cosh t,\qquad
        c\theta^2\le |x|\le C(t^2+\theta^2),\\
        |P_h(x)|&\le C e^{ht}(1+h|\theta|)^{-2}.
 \end{split}
\]
Indeed $|x|=|1-z|^2/(4|z|)=(\cosh t-\cos\theta)/2$ and $|1-x|$ has the plus sign. The identity
\[
        P_h(x)=h^{-2}(1+z+\cdots+z^{h-1})(1+z^{-1}+\cdots+z^{1-h})
\]
follows first on the unit circle and then as a Laurent identity. Bound the sums termwise for $h|\theta|\le1$. Otherwise the geometric sum formula uses denominator $4|x|$ in absolute value and numerator at most $4e^{ht}$.

Let $a_{i,j}$ be the coefficient of $z^j$ in $P_h(x)^2 f_i(x)$. By the binomial theorem,
\[
     \sum_i(1+i)|f_i(x)|\le
            (\cosh t)^d(1+Cd(t^2+\theta^2)).
\]
Apply the coefficient integral and sum over $i$. For $j\ge0$ this gives
\[
    \sum_i(1+i)|a_{i,j}|
       \le \frac{C}{h}(1+w)
                      e^{-(j-2h)t+d\log\cosh t},
\]
since $dt^2=O(w)$, $d/h^2=O(1/w)$ and the integrals of $(1+|y|)^{-4}$ and $y^2(1+|y|)^{-4}$ are finite. Symmetry gives $a_{i,-j}=a_{i,j}$.

On the unit circle the alternating sum in Lemma~\ref{lm:nodes} acts on even Laurent polynomials as $2/s$ times the sum of coefficients whose indices are odd multiples of $s$. Indeed one may extend the half-weighted grid by reflection to all $2s$ roots of unity and average after multiplication by $z^s$. Hence $\nu(f_i)-\mu(f_i)$ is exactly that linear combination of the $a_{i,j}$. Sum the last estimate over positive odd multiples of $s$, double it and multiply by $2/s$. The first exponential is at most $e^{-G}$ by~\eqref{eq:conjugate} and $2h\le2\xi s$. The remaining geometric factor is bounded since $st\to\infty$. As $h\asymp s$, this proves the lemma.
\end{proof}

\subsection{Two ways to compare a rare output}

Starting with the measures of Lemma~\ref{lm:taper}, put $\Delta_i=\nu(f_i)-\mu(f_i)$. At each $x_i=(i+1)/(d+1)$ place mass $|\Delta_i|/f_i(x_i)$ in a measure $\eta$. The value $i$ is a binomial mode by consecutive ratios, so $f_i(x_i)\ge c/\sqrt{1+i}$ by the same variance argument as in Lemma~\ref{lm:bern}. In particular,
\begin{equation}\label{eq:repair}
 \eta(f_i)\ge|\Delta_i|,\qquad
 M_0=\eta([0,1])=O((1+w)e^{-G}/s^2),\qquad
 M_1=\int\frac{\dd\eta(x)}{x}\le(d+1)M_0 .
\end{equation}
We adjust the measures as follows.
\begin{enumerate}[label=(\roman*)]
\item For $A\le\log\ell$ add $\eta$ to $\mu$, leaving $\nu$ alone. Divide both by $1+M_1$.
\item For $A>\log\ell$ put $l=\lfloor e^G/(1+w)^3\rfloor$, add $l\eta$ to both $\mu$ and $\nu$, and divide both by $1+lM_1$.
\end{enumerate}
When adding to $\mu$ add the corresponding measure divided by $x$ to $\pi$ and use the same normalization. Rename the results $\pi,\mu,\nu$. We have $M_1=o(1)$ and $lM_1=o(1)$ where used, so $\beta=\nu(\{0\})\sim1/s^2$. In both cases $\mu=x\pi$, $\pi$ is a probability, $\nu$ has mass at most one and the moments remain rational. The sum $\sum_i|\nu(f_i)-\mu(f_i)|$ after adjustment is $O(M_0)$. In (i) $\nu(f_i)\le\mu(f_i)$ for every $i$. In (ii) the relative error is at most $D=1/l=O((1+w)^3e^{-G})$, interpreting equal zero masses as zero error. These comparisons also apply to each specific flag pattern since the binomial factor cancels.

\lab{The observation experiment.}
Take
\[
       b=\lfloor\sqrt m\,e^{-2A}/\ell^6\rfloor,\qquad
       L_0=\lfloor m/\ell\rfloor,\qquad K\asymp\sqrt{m\ell}/s .
\]
We have $\log b\sim\ell/2$, $Tdb/L_0=o(1)$, $T/K\asymp\sqrt w e^A$ and $b=o(K)$. Fix a known group of $K$ names in a pool of $L_0$ names. In the construction of Lemma~\ref{lm:block} take the new measures, $Z=b\nu([0,1])/K$ and $\delta=b/K$. Nonnegativity there used only $Z\le\delta$. Thus the common reference and the alternatives have the same law of flags. For deep rival $c$ its alternative has marked isolation probability $(1-b/K)\beta/K$ at each of the $b$ positions.

Fill the unflagged positions by a uniform injection from the pool outside the group. Order the remaining pool members uniformly in final pool slots. Independently, we allow initial groups before this block, with their unused members placed in their own terminal slots. All remaining names have an independent uniform order between the block and the two terminal segments.

Replace the pool suffix by an independent uniform permutation of the entire pool, using just as many slots as needed. By the path comparison in Section~\ref{sec:adaptive}, for every output event this bounds the true probability from above up to the factor
\[
                     (1-b/(L_0-Td))^{-Td}=1+o(1)
\]
multiplying the auxiliary probability. Here $Td=o(L_0)$ since $A=O(\sqrt\ell)$. For the auxiliary laws expose $d$ positions of the exchangeable block per row and generate the other independent components in full. The record simulates any adaptive procedure by returning block entries in order of first request. All experiments have a common finite electorate size by rationality. Extend the rule arbitrarily to inconsistent records, preserving its read limits.

\lab{One row.}
Let $H$ be the ratio of the alternative row probability to the reference row probability in these enlarged auxiliary records, and let subscript zero denote the reference. In a specified record showing $c$, only the replaced term of Lemma~\ref{lm:block} can change. Ignoring unchanged label factors, at each possible position of $c$ the original and new masses for $i$ other flags in the replaced term are
\[
               (1-\delta)\mu(f_i)/K,\qquad
               (1-\delta)\nu(f_i)/K.
\]
The unchanged injection term cannot increase any relative error. On a record without $c$ use that for each fixed pattern with $j$ total flags the probability of showing $c$ under the reference is $j/K$, and the total pattern probability is unchanged. Subtract the visible masses and use the identical conditional law of the other names. This gives absolute continuity in both cases, $\E_0 H=1$, and
\[
     \E_0|H-1|=O(d M_0/K).
\]
Indeed the sum of absolute differences on visible records has this bound by summing the displayed terms, and the sum on the others is no larger. In (i) one has $H\le1$ when $c$ appears and $1\le H\le(1-d/K)^{-1}$ otherwise. In (ii) $|H-1|\le D$ on visible records and at most $dD/(K-d)$ otherwise.

\lab{Products in case (i).}
Here $G\ge(1+c_\gamma)A$. Under the alternative, $X=(\log H)_+$ is at most $2d/K$ and has expectation $O(dM_0/K)$ by the preceding bounds. For $T$ independent rows
\[
              \E\sum X=O((T/K)dM_0)=o(1),\qquad
              Td^2/K^2=m^{-1/2+o(1)}.
\]
Hoeffding's inequality gives probability $o(1/K)$ of exceeding this expectation by $m^{-1/10}$. Thus the product likelihood is at most $1+o(1)$ outside an event of alternative probability $o(1/K)$.

\lab{Products in case (ii).}
Here $2G\ge(1+c_\gamma)(A+\log\ell)$. Consequently
\[
             \ell D=o(1),\qquad
        \ell T\E_0(H-1)^2=O(\ell(T/K)d M_0D)=o(1).
\]
For example the second estimate has exponential factor $\ell e^{A-2G}$ times a polynomial in $1+A$, and the first uses $A\ge\log\ell$. Choose an integer $p_*\gg\ell$ still satisfying both estimates with $p_*$ in place of $\ell$. Taylor's formula gives $H^{p_*}\le1+p_*(H-1)+2p_*^2(H-1)^2$ for large $m$. For the product likelihood $\mathcal L$ we have
\[
        \log\E_0\mathcal L^{p_*}\le2p_*^2 T\E_0(H-1)^2=o(p_*).
\]
Under the alternative, for each fixed $\epsilon>0$ the probability of $\mathcal L>1+\epsilon$ is at most $(1+\epsilon)^{1-p_*}\E_0\mathcal L^{p_*}=o(1/K)$. The same holds for $\epsilon$ tending to zero sufficiently slowly.

Thus in both cases, after applying the procedure and restoring the true suffix, every output event $E$ satisfies
\begin{equation}\label{eq:sharplaw}
               Q_c(E)\le(1+o(1))Q_0(E)+o(1/K),
\end{equation}
where $Q_c$ is its true alternative law and $Q_0$ is the common auxiliary reference. The bounds are uniform over the rival and the procedure. The true reference law itself is bounded by $(1+o(1))Q_0$ by the suffix comparison.

\subsection{Applying the comparison to welfare}

Set $\Lambda_s=\ell/(8s^2)$ and pass to a subsequence with limit in $(0,\infty]$. Repeat Section~\ref{sec:lower} with $\Lambda_s$ in place of $\Lambda$, the new block length $b$, and
\[
                h'=\beta\sum_{j=r+1}^{r+b}\frac1j\sim4\Lambda_s
\]
in place of that section's $h$. In particular $\sigma=\sqrt{m/V(\Lambda_s)}$ and $K=\lceil\sigma yh'\rceil\asymp\sqrt{m\ell}/s$ as required. Use the same initial groups, rival weights and short utility prefixes as there. Use the reference block for each initial rival and the corresponding alternative for each deep rival. In all long cases take a common prefix ending just before the two terminal segments, of length $m-o(m)$.

The numerator in~\eqref{eq:columns} is again at least $(2-o(1))V(\Lambda_s)$ and the total weight is asymptotic to $m/\sigma$. Long prefixes contribute at most $(1+o(1))/\sigma$ per filler column and $o(1/\sigma)$ per active column. Indeed, on any experiment a particular active name is in the common prefix with probability $O(b/K)$ for the deep group or $1/k_i$ for initial group $i$. For the distinguished name this follows from $Z\le b/K$ and for the other deep names by symmetry. The short column bounds for initial and deep groups are $D_i/k_i$ and $yh'/K$, respectively. For a pool filler the additional short contribution is at most $yb\beta/(L_0-K)=o(1/\sigma)$ by uniform filling, and all other fillers have zero short contribution.

The column calculation bounds the denominator taken against a common lottery. Here in every deep experiment the largest mean utility is $O(1/\sigma)$. Indeed on short events the distinguished name contributes at most $h'/K$ and every other name gets at most as much, by the prefix order. Long prefixes contribute $O(1/m)$. Integrate~\eqref{eq:sharplaw} over the upper level sets of the welfare vector to compare against the common auxiliary lottery. Even when $\Lambda_s\to\infty$, the additive errors summed over the $K$ deep rivals cost $o(1/\sigma)$. The initial rivals have only the multiplicative error. The weighted sum of the actual rule's expected welfares is therefore at most $(1+o(1))/\sigma$. Dividing gives at least $(2-o(1))\sqrt{mV(\Lambda_s)}$ in distortion. Now let $\gamma\downarrow0$, using $V(cL)\le cV(L)$ for $c\ge1$. This proves~\eqref{eq:bracketlower}.

\subsection{Putting the bounds together}\label{sec:assembly}

\lab{Effective order.}
The two bounds with $A$ and $B'$ follow from Proposition~\ref{prop:improved} and~\eqref{eq:bracketlower}. For $0<A\le B'$,
\[
         u_A\le u_{B'}\le\sqrt{B'/A}\,u_A,\qquad
                u_A^2\asymp\min\{d^2,dA\}
\]
by monotonicity of $I(x)/x^2$ and its two bounds, allowing for saturation at $d$. Thus the ratio of the upper and lower expressions is at most $\sqrt{B'/A}$ because $V(cL)\le cV(L)$ for $c\ge1$. For $u_A=o(\sqrt\ell)$ one has $u_{B'}=o(\sqrt\ell)$ and $V(\ell/(8u_{B'}^2))=\ell/(8u_{B'}^2)$ eventually. Proposition~\ref{prop:positive} therefore matches the lower bound. On subsequences with $A=O(\log\ell)$ and $u_{B'}\asymp\sqrt\ell$, Proposition~\ref{prop:reserve} gives a second upper bound. If $\limsup u_{B'}/\sqrt\ell\le1/\sqrt8$ it matches the lower expression by continuity and $V(x)=x$ for $x\ge1/2$. For $a=\log(T/\sqrt m)\gg\log\ell$, one has $A=a+O(\log\ell)$ and $B'=a+O(\log\ell)$. Applying the same comparison between any two of the three arguments proves the equivalent of Theorem~\ref{th:sharp}.

\lab{Order in Theorem~\ref{th:both}.}
Complete draws and tables give the lower terms $1,\log_+R,q/d$. We assemble the remaining terms of~\eqref{eq:front}.
\begin{itemize}
\item If $d\le\ell$ and $T\le T_0$, then $B\ge q\ge1$, $T\le\sqrt{mB}$ and $r_T=1$. Propositions~\ref{prop:matchupper} and~\ref{prop:dilute} give the remaining bounds.
\item If $d>\ell$, both $q/d$ and $q/r_T$ are below one. Whenever $B>1$, $T<\sqrt m$ so Proposition~\ref{prop:dilute} applies. Proposition~\ref{prop:matchupper} gives the upper bound.
\item If $d\le\ell$ and $T>T_0$, we have $B\le q(T_0/T)^{2/3}=O(q/r_T)$ and $\log_+R=0$. When $A=\log(T/T_0)\to\infty$ the two estimates above give
\[
        S(m,T,d)^2/m\asymp\max\{1,q/d,q/r_T\}
\]
because $B'\le2A$ and $V(L)\asymp 1+L$. If $A$ stays bounded the upper bound follows from Proposition~\ref{prop:matchupper}. To prove a uniform lower bound, suppose along some sequence the ratio to the claimed order in~\eqref{eq:front} tends to zero. After passing to a subsequence we need consider only bounded $A$, in which case $S(m,T,d)^2/(mq)\to0$. Take $A'\to\infty$ so slowly that $A'S(m,T,d)^2/(mq)\to0$. Increasing $T$ to $\lceil T_0 e^{A'}\rceil$ can only improve the rule, contradicting the proved lower bound of order $mq/A'$ for squared distortion at this larger sample size.
\end{itemize}
The same subsequence argument ensures absolute constants in the upper bound. The two sharper assertions (i) and (ii) were proved in Sections~\ref{sec:adaptive} and~\ref{sec:trade}.

\lab{Attaining the full-ranking constant.}
The necessity of $T/\sqrt m\to\infty$ follows from Proposition~\ref{prop:strict}, and that of $d/\sqrt\ell\to\infty$ from Theorem~\ref{th:main}. If both hold and $d r_T/\ell\to\infty$, then $A\to\infty$. Indeed on $d>\ell$ this is immediate, and on $d\le\ell$ we have $q\ge1$ and $r_T/q\to\infty$. Thus $u_A^2/\ell\to\infty$ by the effective order estimate. Proposition~\ref{prop:improved} gives sufficiency.

Conversely, suppose the full-ranking equivalent holds but $d r_T/\ell$ stays bounded on a subsequence. Then $d\le\ell$ eventually on it, since for $d>\ell$ one has $T_0<\sqrt m$ and $r_T\to\infty$. By the proved order, $q/r_T=O(1)$. If $r_T$ were bounded this would give bounded $q$, contrary to $T/\sqrt m\to\infty$. Thus $A\to\infty$ and $u_{B'}^2=O(d r_T)=O(\ell)$. The lower bound~\eqref{eq:bracketlower} and $V(L)>C$ for $L>0$ give a contradiction. This completes part (iii).

\section{A prescribed number of voters}\label{sec:finite}

The moment construction can require large denominators. For the comparison between rank frequencies and head-to-head totals there is an elementary alternative. We build the ballots themselves. The construction exchanges two names on two ballots at a time. This preserves each name's frequency at each position. Reversing just the affected parts of the ballots then repairs every head-to-head comparison. By fitting many such reversals on the same ballot we obtain the leading loss even with fewer voters than candidates.

\begin{theorem}[Electorate size]\label{th:size}
Let $D(m,n)$ be the optimal unit-sum distortion with exactly $n$ voters given the position matrix and all head-to-head totals, and put $S_m=\sqrt{m\log m/2}$. Uniformly for $m\ge2$ and $n\ge1$,
\[
                 D(m,n)=\Theta(\min\{n,S_m\}).
\]
If $m\to\infty$ and $n/S_m\to\infty$, then $D(m,n)\sim S_m$. Both conclusions also hold without head-to-head totals.
\end{theorem}

The upper bounds follow from Theorem~\ref{th:main} and choosing a random voter's favorite. Indeed, the sum of the voters' utilities for their respective favorites dominates the total utility of any candidate. Random dictatorship gets at least $1/n$ of that sum in expected total welfare.

\subsection{A family of indistinguishable elections}

Take $g\ge2$ groups of $b\ge2$ active names, so $K=gb$, and let $R=g^2$. All other names are fillers. Take $R$ disjoint pools of $P\ge b$ fillers each with $P$ coprime to $b$. We will use $n_0=Rb(g+3)$ ballots per election. Index the pools by $r=0,\ldots,R-1$ and the groups by $h=0,\ldots,g-1$. There is one election for each possible distinguished active name $a$. In its election we want $a$ to occupy each of the first $b$ positions once per pool, with only fillers above it.

For every $t=0,\ldots,b-1$ write $G_{h,t}$ for group $h$ in cyclic order shifted by $t$. Let $F_{r,t}$ be a list of $b$ fillers from pool $r$. At position $i=1,\ldots,b$ in this list put the filler with index
\[
                        ((i-1)b+t)\bmod P.
\]
The entries are distinct by coprimality. Across the $b$ lists in a pool the first $j$ positions use the first $jb$ terms of a cyclic enumeration. Thus each filler occurs there at most $jb/P+1$ times.

\lab{The main ballots.}
For each $(r,t)$ start with a ballot having $F_{r,t}$ at the top, all other fillers next in fixed order, and all $g$ lists $G_{h,t}$ at the end in group order. Call it the base ballot. Make one further ballot per group $h$ by exchanging the top block with $G_{h,t}$. Call it ballot $h$. There are now $g+1$ ballots.

If $a$ belongs to group $h$ and is at position $j$ in $G_{h,t}$, exchange $a$ and the $j$th member of $F_{r,t}$ on \emph{both} the base ballot and ballot $h$. This puts $a$ at position $j$ on the base ballot, preceded only by fillers. Every position count is preserved since the two ballots exchange the same entries at the same positions. Also, the only head-to-head totals that can change are internal to the set
\[
                      B_{h,r,t}=G_{h,t}\cup F_{r,t}.
\]
Indeed, every outside name has the same position on the two ballots. Its total comparisons with each exchanged name are unchanged.

\lab{Restoring all comparisons.}
For each $t$ add two ballots for every $c=0,\ldots,R-1$. On these two ballots place the blocks $B_{h,r,t}$ in group order, using $r=(c+h)\bmod R$ for group $h$. They are disjoint because the groups are distinct and so are the pools. Put all remaining names last in fixed order. Within each block use the following two orders.
\begin{enumerate}[label=(\roman*)]
\item Reverse the restriction of the base ballot to this block.
\item Reverse the restriction of ballot $h$ to this block.
\end{enumerate}
Here use the two ballots for $(r,t)$ with the exchange made if and only if $a$ belongs to group $h$. Otherwise use their original versions before any exchanges. Each triple $(h,r,t)$ occurs in exactly one pair of added ballots. Within its block the position counts in that pair are independent of the exchange. Every change of an internal comparison on the main ballots is canceled by its reverse. Comparisons across blocks never change. This proves exact equality of all the reported data, using just $2Rb$ extra ballots.

\subsection{Welfare and the number of ballots}

In the election for $a$, every base ballot uses a uniform utility prefix ending at $a$. Each other main ballot uses a uniform prefix of length $m-K$. The added ballots value all names equally. Write $H_b=\sum_{j=1}^b 1/j$. For each $a$ the base ballots contribute exactly $R H_b$ to its total welfare. Give all $K$ rivals unit weight in~\eqref{eq:columns} and use totals throughout. The numerator is at least $KRH_b$. The following bounds on each column sum include all $K$ elections.
\[
\begin{array}{lcc}
\toprule
   &\text{Active name}&\text{Filler}\\
\midrule
\text{Base ballots}& R H_b & g(b^2/P+H_b)\\
\text{Other main ballots}& KRb/(m-K)& K^2R/(m-K)\\
\text{Added ballots}&2KRb/m&2KRb/m\\
\bottomrule
\end{array}
\]
In fact the only active name receiving utility from a base ballot is the distinguished one. For a filler and a fixed prefix length $j$, there are $g$ possible rivals per $(r,t)$ giving that length. The filler belongs to at most one pool. Its charge over those ballots is at most $g(jb/P+1)/j$. Summation gives the table. An active name can enter a long prefix only on its own group's ballot, whereas a filler can appear on all $g$ group ballots.

For the sharp equivalent choose $g\to\infty$ sufficiently slowly that $g\le\log m$ and $g^2 S_m=o(n)$. Take $b=\lfloor S_m/g\rfloor$ and let $P$ be the largest integer at most $(m-K)/R$ congruent to $1$ modulo $b$. Then
\[
 K\sim S_m,\quad H_b\sim\tfrac12\log m,\quad
 P\sim m/R,\quad b^2/P\sim H_b,\quad K^2/m\sim H_b .
\]
Here $Rb=o(m)$ ensures the pool sizes are feasible. In the table, the active base term and the filler long-prefix bound are each asymptotic to $RH_b$. Every other entry is $o(RH_b)$. This gives distortion at least $(1-o(1))K$. As $n_0=o(n)$, repeat the construction $\lfloor n/n_0\rfloor$ times and fill any remainder with identical ballots of constant utility $1/m$ across all elections. Per copy the added column cost is $o(n_0 K/m)=o(RH_b)$.

For the uniform order take $g=2$ and $b=\lfloor\min\{n/20,S_m/2\}\rfloor$, so $n_0=20b\le n$. It suffices to treat $b\to\infty$, since distortion is at least one. With the same choice of $P$, we have $P\sim m/4$ and $b^2/m=O(H_b)$, by considering $b\le m^{1/4}$ and $b>m^{1/4}$ separately. Every entry in the table is $O(H_b)$. Repeating and padding as above costs at most $n_0K/m=O(H_b)$ per copy, giving the claimed order.

\subsection{How large must an election be for higher orders?}\label{sec:prescribed}

Write $D_{m,d}(n)$ for optimal distortion with order-$d$ counts and exactly $n$ voters. We give explicit sufficient sizes. The bounds need no integrality assumptions on the sequence of electorate sizes.

\begin{theorem}\label{th:prescribed}
For all orders, even with all head-to-head totals,
\begin{equation}\label{eq:few}
      n\,\frac{m-n+1}m\ \le\ D_{m,d}(n)\ <\ n
                         \qquad(n\ge2,\ n(n-1)\le m).
\end{equation}
In particular $D_{m,d}(n)\sim n$ uniformly over this range as $m\to\infty$.
Suppose $d\ge2$ and $n/\sqrt m\to\infty$. Put
\[
   s_d=d-2+\frac1{d-1},\qquad
   \lambda=\min\{\log m,\,2\log(n/\sqrt m)/s_d\}.
\]
Then
\[
 (2-o(1))\sqrt{m V(\lambda/(8d^2))}
      \ \le\ D_{m,d}(n)\ \le\ (2+o(1))\sqrt{m V((\log m)/(8d^2))}.
\]
In particular Theorem~\ref{th:main} retains its leading constant whenever
$\liminf 2\log n/((1+s_d)\log m)\ge1$. It also retains it whenever
$d\gg\sqrt{\log m}$ and $n\gg\sqrt m$.
\end{theorem}

The new point is that a single collection of rankings of controlled size realizes all the required marginal laws, one profile per possible rival. For $d=2,3,4$ respectively it suffices to take $\lceil m\rceil,\lceil m^{5/4}\rceil,\lceil m^{5/3}\rceil$ voters to attain the unrestricted leading equivalent. The argument gives no matching necessity for those sizes.

\subsubsection{A smaller array for fixed orders}

The replication count depends on how many equally likely rows realize independence on any $d$ specified positions. We adapt the construction of Yekhanin and Dumer~\cite[Theorems 4--5]{yd}. We count the nonsingular solutions directly and choose an extension degree coprime to every possible nontrivial orbit size, keeping the row bound uniform in the alphabet.

\begin{lemma}\label{lm:array}
Fix $d\ge3$ and put $s_d=d-2+1/(d-1)$. For every prime power $q$ of characteristic greater than $d-2$ and any $b\ge1$ there is a list of at most $b^{s_d}q^{O_d(1)}$ words of length $b$ on $q$ symbols such that a uniform row is uniform on any at most $d$ distinct positions. The implied constant is independent of $q$.
\end{lemma}
\begin{proof}
Set $k=d-2$, $h=(k+1)^k$. Choose the least positive $a\ge\log_q b$ with $a\equiv1\bmod h!$, so $a\le\log_q b+O_d(1)$. Write $K=\mathbb F_q$ and $E=\mathbb F_{q^a}$. We first prove that any $d$ distinct elements $u_i$ of $E$ satisfying
\[
        \sum_{i=1}^d c_i u_i^j=0\qquad (0\le j\le k),\qquad
                 c_i\in K\setminus\{0\}
\]
lie on an affine $K$-line. Interpret the zeroth power as one everywhere. Translate and rescale to put the last two elements at $0,1$, which preserves the equations by the binomial formula. The other $k$ entries are a nonsingular solution of the $k$ equations with $1\le j\le k$. The derivative matrix has entries $jc_i u_i^{j-1}$ and is invertible by the Vandermonde determinant and the characteristic assumption.

For clarity, any $k$ polynomials $f_i$ of degree at most $k$ in $k$ variables over $E$ have at most $h$ nonsingular common zeros in $E^k$. Each such zero extends to a solution of
\[
                         f_i(X)+tX_i^{k+1}=0
\]
in formal power series over $E$ with the given constant term. Indeed at each positive degree the unknown coefficient vector occurs linearly with the original invertible derivative matrix, and all other terms are known. Over the field of Laurent series, the quotient of the polynomial ring by these perturbed equations is spanned by the $h$ monomials with exponents at most $k$. Replacing a factor $X_i^{k+1}$ by $-f_i/t$ reduces total degree. Evaluation at distinct lifted points gives independent linear functionals on this quotient. For any one point, multiply affine factors that are one there and zero at one other point each, using a differing coordinate. This proves the count.

Taking $q$th powers permutes the normalized solutions and preserves nonsingularity. Each orbit has size at most $h$ and divides $a$, so has size one. Thus all normalized entries belong to $K$, proving the line assertion.

Let $l=\lceil a/(k+1)\rceil$. Embed $E$ by a $K$-linear injection $\iota$ in $E'=\mathbb F_{q^{l(k+1)}}$ and write $N(v)=\prod_{i=0}^k v^{q^{li}}$ for the norm to $\mathbb F_{q^l}$. For the $b$ distinct chosen elements $u\in E$ use the columns
\[
                   (1,u,\dots,u^k,N(\iota u))
\]
in coordinates over $K$. Up to $d-1$ columns are independent by Vandermonde. A dependence on $d$ therefore has all coefficients nonzero, and its locators have the form $u=U+Vx$ with distinct $x\in K$ and $V\ne0$. The last coordinate on this line is a polynomial in $x$ of degree $k+1$ with leading coefficient $N(\iota V)\ne0$, by the product formula. The dependence annihilates all lower powers of $x$ by the first coordinates, so it annihilates $x^{k+1}$ as well. This contradicts Vandermonde on all $d$ entries. Taking dot products with every vector of $K^{1+ka+l}$ now gives the claimed uniformity and row count.
\end{proof}

\subsubsection{Constructing the electorate}

\begin{proof}[Proof of Theorem~\ref{th:prescribed}]
For the lower bound in~\eqref{eq:few} use $n$ different favorites and put all $m-n$ fillers just after the favorite on every ballot. In the experiment for one favorite, her voter values her alone and the other voters divide utility equally over the first $m-n+1$ positions. In totals with unit rival weights, the numerator of~\eqref{eq:columns} is at least $n$. A favorite receives one from her own experiment and $1/(m-n+1)$ from each of the other $n-1$, so her column sums to $m/(m-n+1)$. A filler column sums to $n(n-1)/(m-n+1)\le m/(m-n+1)$. This proves the bound.

For the upper bound put $\rho=1/(8m)$ and $s=\sum_{i=0}^{m-1}\rho^i$. Draw a voter uniformly and elect the name at rank $i+1$ on that ballot with probability $\rho^i/s$. The lottery depends only on how often each name has each rank. Let $u_j$ be the utilities of voter $j$, let $r_j+1$ be the rank of a fixed candidate $a$ on ballot $j$, and write $G_i(u)=\sum_c\rho^{r_i(c)}u(c)$, where $r_i(c)+1$ is the rank of $c$ on ballot $i$. The expected total welfare is $\sum_{i,j}G_i(u_j)/(ns)$. Let $t_j\ge1/m$ be the largest utility of voter $j$. Every name above $a$ on ballot $j$ has utility at least $u_j(a)$, so
\[
         G_j(u_j)\ge s\,u_j(a)+\big(t_j-u_j(a)\big)-2\rho^{r_j+1}u_j(a).
\]
Choose $j_0$ with the smallest $r_j$ and call this number $r$. For $j\ne j_0$ we also have $G_{j_0}(u_j)\ge\rho^ru_j(a)$. As $2\rho\le\frac12$, the two bounds together give
\[
         G_j(u_j)+G_{j_0}(u_j)\ge s\,u_j(a)+\tfrac12\rho^r t_j
                        \ge s\,u_j(a)+\frac{\rho^r}{2m}.
\]
For $j=j_0$ the loss is at most $2\rho^{r+1}=\rho^r/(4m)$. Since $n\ge2$, summing over $j$ shows that $\sum_{i,j}G_i(u_j)$ is at least $s\sum_ju_j(a)+\delta$ with $\delta=\rho^m/(4m)$. Finally $\sum_ju_j(a)\le n$. The distortion of this rule is therefore at most $n s/(s+\delta/n)<n$.

The general upper bound is Theorem~\ref{th:main}. For the lower, pass to a subsequence with $d$ fixed or $d\to\infty$. For diverging $d$ only, replace $s_d$ in the construction and in the definition of $\lambda$ by $d-1$. The new $\lambda$ is asymptotic to the old one. This leaves the equivalent on the lower side unchanged by continuity of $V$, its positive lower bound and $V(x)=x$ for $x\ge1/2$. Now pass to a further subsequence on which $\lambda/(8d^2)\to L\in[0,\infty]$. The full-ranking construction at the end of Section~\ref{sec:lower} works for $L=0$. For fixed $r$ cycle through each group in turn on the $n$ ballots, using member $t\bmod k_i$ at position $i$ on ballot $t$. A group member appears early with frequency at most $1/k_i+1/n=(1+o(1))/k_i$. For every ballot exactly one rival per group uses a short prefix. This is all the column calculation there requires.

Assume $L>0$. Then $\lambda\to\infty$ and $d=O(\sqrt\lambda)$. Take
\[
 b=\lfloor\exp(\lambda/2-\lambda^{3/4})\rfloor,\qquad
 H=\lceil\sqrt m\,\lambda^2\rceil .
\]
There will be $b$ positions after the initial $r$ positions and $H$ rounds. Each of the $b$ positions has a separate pool of $H$ fillers, one per round. In particular $bH=o(m)$. We construct the common counts in three steps.

\lab{Rational measures.}
For fixed $d\ge3$ choose a fixed prime $p>d-2$, and in the other cases take $p=2$. Let $\rho=p^{-\lceil\log_p\lambda\rceil}$ and let $P_0$ be the smallest power of $p$ at least $\lambda^8$. Round the nodes $(1-\rho)\sin^2(i\pi/(2d))$ to the nearest multiple $p_i=a_i/P_0$ of $1/P_0$, keeping the endpoints $0,1-\rho$. Their minimum gap before rounding is at least $(1-\rho)/d^2$ by the sine difference formula. Set
\[
        w_i=\prod_{h\ne i}|p_i-p_h|^{-1},
       \qquad N_0=\sum_{i\ \mathrm{odd}}w_i/p_i .
\]
Give the even nodes masses $w_i/N_0$ in $\nu$ and the odd nodes the same formula in $\mu$. These measures agree on polynomials of degree below $d$, by taking the degree-$d$ coefficient in Lagrange interpolation. They have common mass $z\le1$, and $\pi=\mu/p$ is a probability on the odd nodes.

Before rounding, the two measures are precisely those of Lemma~\ref{lm:nodes} moved to the contracted nodes and multiplied by $1-\rho$. Indeed the moment equations have a one-dimensional nullspace by the Vandermonde determinant, and $N_0$ enforces the normalization. Rounding changes each product by a relative $O(d^3/P_0)=o(1)$, and gives the same relative bound for $N_0$. Consequently
\[
                \beta=(1-\rho)\nu(\{0\})\sim 1/d^2.
\]
All masses including those of $\pi$ have a common denominator $\exp(O(d^2\log\lambda))$ or smaller. To see this, multiply the unnormalized $w_i$ and odd $w_i/p_i$ by
$\prod_{i<h}|a_i-a_h|\prod_{i\ \mathrm{odd}}a_i$.
This gives integers of that size, and we divide by the resulting integer sum for $N_0$.

\lab{Groups and rounds.}
Use the list, $y,D_i,P,Q$ of Section~\ref{sec:lower} with the present limit $L$ and
\[
 \Lambda'=\lambda/(8d^2),\quad \sigma=\sqrt{m/V(\Lambda')},
 \qquad h=\beta\sum_{j=r+1}^{r+b}\frac1j\sim4\Lambda'.
\]
In particular~\eqref{eq:PQ} holds with $\Lambda'$ in place of $\Lambda$. Use the same initial groups, of sizes $k_i=\lceil\sigma D_i\rceil$. Give each later position $j$ its \emph{own} active group of size $k_j=\lceil\sigma y\beta/j\rceil$, with weight $y$ per member. Thus the total weight is $M=\sigma Q+O(r+b)\sim m/\sigma$. There are $O(\sqrt{m\lambda})$ active names. Each later group has size exceeding $\lambda^5$ for large $m$, since $y$ stays positive, $\beta\gtrsim1/\lambda$, $\sigma\gtrsim\sqrt{m/\lambda}$ and $b\le\sqrt m\exp(-\lambda^{3/4})$.

Let $J$ be the smallest power of $p$ at least $\lambda^4$. In round $t=0,\ldots,H-1$ each initial position $i$ displays member $t\bmod k_i$. Each later position $j$ has a list of $J$ active members, those with indices $tJ,\ldots,(t+1)J-1$ modulo $k_j$. The members are distinct within a round. Write $\alpha_{jt}(c)$ for the uniform law on this list. Averaged over rounds it gives each member probability at most $1/k_j+1/(HJ)=(1+o(1))/k_j$ uniformly. Each initial frequency has the corresponding bound with $1/H$ in place of $1/(HJ)$.

Draw the node from $\pi'=(1-\rho)\pi+\rho\nu/z$. In the reference experiment, given $p_i$ and the round, choose the name at position $j>r$ by displaying an active member with probabilities $p_i\alpha_{jt}(c)$ and otherwise the round's filler from that position's pool. We need only $d$-wise independence of these choices given the node and the round.

For a rival $c$ of group $j>r$ change only this position. At node $i$ add to the probability of $c$ the quantity
\[
        (1-\rho)\alpha_{jt}(c)\,
        \frac{\nu(\{p_i\})-\mu(\{p_i\})}{\pi'(\{p_i\})},
\]
and subtract the same amount from the filler's probability. At odd nodes the change removes $c$. At even nodes the increase is $(1-\rho)z\alpha_{jt}(c)/\rho$. Implement this last increase with an extra coin. With probability $(1-\rho)z/2$ increase by $2\alpha_{jt}(c)/\rho$ and otherwise leave the probabilities unchanged. This is feasible since $2/(J\rho)\le\rho\le1-p_i$. Generate $d$-wise independent choices conditional on the branch of this coin as well. For an initial rival keep the reference law.

Any at most $d$ positions now have identical joint counts across experiments within each round. For an observation involving the changed position, the difference integrates a multiple of $\nu-\mu$ against a product of at most $d-1$ affine functions of $p_i$, hence vanishes. Complete the ballot by listing the unused bulk of names in fixed order after the $r+b$ choices, then each group's other names in fixed order, including its own filler pool in that group. Each group loses exactly one entry. Thus each absolute rank depends on at most one choice within the round. The observation argument covers all order-$d$ tables. On the marked event that $p_i=0$ and $c$ is chosen, of probability $\beta\alpha_{jt}(c)$ in the round, every other later position shows its filler.

\lab{Counting the ballots.}
On any branch all conditional probabilities are multiples of $1/q$ where $q=JP_0$. For fixed $d\ge3$ apply Lemma~\ref{lm:array}. In the remaining cases use the field of size $q$ and an extension of degree $a=\lceil\log_q b\rceil$. For the $b$ positions take distinct elements $u$ of the extension and use the columns
\[
                (1,u,u^2,\ldots,u^{d-1}),
\]
writing the last $d-1$ entries in coordinates over the smaller field. Any at most $d$ columns remain independent over the smaller field by the Vandermonde determinant. Taking the dot product with each of the $q^{1+a(d-1)}$ vectors in the smaller field's coordinate space gives uniform symbols independent on any $d$ positions. This second enumeration uses at most $q^d b^{d-1}$ rows. In either construction map each symbol at each position to a choice in the prescribed proportions. The array has the same number of rows on all branches.

The node and coin probabilities together have a common denominator at most $\exp(O(d^2\log\lambda))$ since they use a fixed number of products and quotients of the rational quantities above, with the only additional division by $z$ common to all nodes. Using the same denominator for every round and rival gives a common count
\[
 n_0\le H b^{s_d}\exp(O(d^2\log\lambda))=o(n).
\]
Here the implied constant may depend on the order in the fixed-order case. Indeed $\log(n/\sqrt m)\ge s_d\lambda/2$ and $s_d\lambda^{3/4}/(d^2\log\lambda)\to\infty$.

\lab{Welfare.}
Use a short prefix ending at the rival when it appears at its initial position or has the marked event at its later position. Otherwise use the prefix ending just after all the bulk names, of length $m-o(m)$. In~\eqref{eq:columns} the short prefixes alone give numerator $P$ since the marked probabilities at each later position sum over its rivals to $\beta$ in \emph{each} round.

Long prefixes contribute at most $(1+o(1))/\sigma$ per column and $o(1/\sigma)$ for every active or pool name. Indeed their common marginal probabilities of appearing early are $o(1)$, by the cycling bounds and $1/H$ for a pool name. For short prefixes, summing the rival experiments in each round gives at most $(1+o(1))D_i/k_i$ for each initial column after averaging over rounds. Each later active column receives at most $(1+o(1))y\beta/(jk_j)$, since only its own marked event contributes. Both bounds are at most $(1+o(1))/\sigma$. A pool name can receive short-prefix utility in just one round, at most $yh/H=o(1/\sigma)$ on average. No bulk name receives such utility. This proves the desired lower bound for $n_0$ voters. Repeat the ballots and pad the remainder with common ballots of constant utility as in Theorem~\ref{th:size}. The padding fraction is $o(1)$, giving the result for $n$.

Finally, under the displayed liminf condition, $\lambda/\log m\to1$ since $(1+s_d)/s_d\le2$ for the original $s_d$. Use continuity and positivity of $V$ on bounded intervals and $V(x)=x$ for large $x$.
\end{proof}

\subsection{The transition at a square-root electorate}\label{sec:templates}

We now determine the limiting cost for any diverging order when the number of voters is comparable to $\sqrt m$. An integrality effect persists in the limit. We first describe a function of one positive variable $\mu$. It can be computed to arbitrary precision by finite linear programs.

\lab{Finite lists.}
Take $N$ ordered lists of names, without repetition within a list. Different lists may share names and may have different lengths, including zero. In list $v$ write $a_{vi}$ for the name at position $i$. Give each name a nonnegative number $z_a$ and each occurrence an amount $s_{vi}$ between zero and $z_{a_{vi}}$. Define
\[
       L_{vi}=\sum_{j\ge i}s_{vj}/j,\qquad
       U_a=\sum_{v,i:\,a_{vi}=a}L_{vi}.
\]
Use zero at absent positions. The constraints and the return are
\begin{equation}\label{eq:templates}
       U_a\le1,\qquad \frac1N\sum_a z_a\le\mu,\qquad
       H=\frac1N\sum_v L_{v1}.
\end{equation}
Let $\mathcal H(\mu)$ be the supremum of $H$ over all such finite choices, including $N$. It is nondecreasing, at most one by the constraint on each first name, and continuous on $(0,\infty)$ since scaling all amounts down by a common factor scales both the return and the required budget.

\begin{theorem}[Finite population limit]\label{th:population}
For all $m,n$ and $1\le d\le m$,
\begin{equation}\label{eq:template-bound}
 D_{m,d}(n)\le n\mathcal H(m/n^2)+\lfloor n/2^{d-1}\rfloor .
\end{equation}
For full rankings the floor term can be removed. The following statements also allow all head-to-head totals.
\begin{enumerate}[label=(\roman*)]
\item If $n/\sqrt m\to\alpha\in(0,\infty)$ and $d\to\infty$, then
\[
             D_{m,d}(n)/n\longrightarrow\mathcal H(1/\alpha^2).
\]
For every $\mu>0$ one has
\[
               \mathcal H(\mu)<2\sqrt{C\mu}.
\]
Moreover $\mathcal H(\mu)=1$ exactly on an interval $[\mu_*,\infty)$, where
$1/(4C)<\mu_*<0.8388$.
\item If $n/\sqrt m\to\infty$ and $n=o(2^d\sqrt m)$ then $D_{m,d}(n)\sim2\sqrt{Cm}$.
For $d\gg\sqrt{\log m}$ the conclusion $D_{m,d}(n)\sim2\sqrt{Cm}$ holds if and only if $n/\sqrt m\to\infty$, without the other size restriction.
\end{enumerate}
\end{theorem}

For example, if $n$ is between $\sqrt m$ and $\sqrt{m/0.8388}$, the limiting ratio to the random dictatorship bound is one even for complete rankings. The transition occurs at $\alpha=1/\sqrt{\mu_*}$ between $1/\sqrt{0.8388}$ and $2\sqrt C$, both about $1.092$. Part (ii) has a different implication. If $d$ grows and is much smaller than $\sqrt{\log m}$, knowing only joint counts can be much worse in an unrestricted population, yet the same counts suffice for the full-information equivalent throughout the indicated range of smaller elections.

\subsubsection{Why the list problem gives the limit}

\lab{A rule for specified lists.}
For fixed lists the linear programming dual of maximizing $NH$ in~\eqref{eq:templates} is
\begin{equation}\label{eq:charge-dual}
 \min\left\{\sum_a y_a+N\mu b:
     y_a\ge0,\quad
     \sum_{v,j:\,a_{vj}=a}\frac{(1-\sum_{i\le j}y_{a_{vi}})_+}{j}\le b
                                  \ \text{for each }a,\quad b\ge0\right\}.
\end{equation}
Indeed take multipliers $y_a$ on $U_a\le1$, $b$ on $\sum z_a\le N\mu$, and nonnegative multipliers on $s_{vj}\le z_{a_{vj}}$. The smallest possible latter multipliers are the summands in~\eqref{eq:charge-dual}. Both programs are feasible and their optima finite. Use the $n$ complete ballots, $N=n$ and $\mu=m/n^2$. By~\eqref{eq:short} the vector $y$ and uniform mass $mb/n$ suffice. Strong duality gives the claimed full-ranking bound.

\lab{Learning the small classes of ballots.}
A nonzero signed integer array on words whose marginals through order $h$ all vanish, including total mass, has positive mass at least $2^h$. This is the minimum-volume bound for trades~\cite{hwang}, viewing each word as the set of its coordinate-value pairs. De, O'Donnell and Servedio~\cite{dos} treat recovery of sparse permutation mixtures from noisy marginals. Here exact counts let us analyze each favorite separately. Here is a proof for the present use. At $h=0$ integrality suffices. Otherwise some coordinate varies over the nonzero entries. Each nonzero slice there has vanishing marginals through order $h-1$, so two slices together give the bound by induction.

Condition on each possible favorite, using counts before normalization. The order-$d$ tables specify the joint counts on any $d-1$ other positions in this class. A class with fewer than $2^{d-1}$ voters is determined completely, since the difference of two possible histograms cannot have enough positive mass. In~\eqref{eq:charge-dual} use these ballots in full and replace each remaining ballot by an empty list. Pay mass one to every favorite of a remaining class. This covers its voters' contributions against every rival. There are at most $\lfloor n/2^{d-1}\rfloor$ such favorites, proving~\eqref{eq:template-bound}. This argument only requires identification, with no running time assertion.

\lab{Replication.}
Fix any finite lists and feasible amounts at $\mu=1/\alpha^2$. Take $\lfloor n/N\rfloor$ copies with disjoint sets of active names. There are $O(n)=o(m)$ names in use. Each voter's ranking begins with its list, followed by all the unused names, called fillers, then the remaining active names. Extra voters get empty lists. Use the same rankings for every rival. In the comparison for $a$ of positive weight $z_a$, on a ballot listing $a$ at position $j$ use a uniform prefix through $j$ with probability $s_{vj}/z_a$. Otherwise use the prefix through the last filler. These are mixtures of utilities on the same strict ranking, so one can use their mean without introducing any new voter.

In~\eqref{eq:columns} use totals and the copied weights. The numerator is at least $N\lfloor n/N\rfloor H$. The short contributions to any column are at most one. Fillers receive only long contributions, bounded by $n^2\mu/(m-O(n))=1+o(1)$. An active name enters a long prefix on at most $N$ ballots, contributing at most $Nn\mu/(m-O(n))=o(1)$ in its column. Taking the supremum over fixed lists proves the lower limit in (i). The upper limit follows from~\eqref{eq:template-bound} and continuity.

\subsubsection{Computing the function with a certified error}

For any positive integers $r,K$, restrict to lists of length at most $r$ and amounts in multiples of $1/K$. The restricted supremum $H_{r,K}(\mu)$ is the value of a finite linear program and
\begin{equation}\label{eq:template-error}
       0\le\mathcal H(\mu)-H_{r,K}(\mu)
                       \le \sqrt{2\mu/(r+1)}+H_r/K .
\end{equation}

To bound the tail, put $y_a=t z_a$ for $t>0$. For $j>r$ write $Y_{vj}=\sum_{r<i\le j}y_{a_{vi}}$. Split $1\le Y_{vj}+(1-Y_{vj})_+$ in the return of that position. The first terms together cost at most $t\mu$ per list on average by the column constraints. The second cost at most $1/(2t(r+1))$ on each list, since $s_{vj}\le y_{a_{vj}}/t$ and the sum of the right-endpoint rectangles under $(1-x)_+$ is at most $1/2$. Optimizing $t$ gives the first error term. Round the retained $s_{vj}$ down to multiples of $1/K$, and reduce each $z_a$ to the largest amount at its occurrences. This preserves feasibility, at a loss at most $H_r/K$. Remove trailing zeros. Since $s_{vj}/j\le1$ and each retained $L_{vi}$ is at least $1/(rK)$, a name occurs at most $rK$ times in the resulting lists.

Here is the finite program. A list type is a vector of the retained amounts, possibly empty. Each position calls for one incidence of type $(s_{vi},L_{vi})$. A name type is a nonempty multiset of at most $rK$ such incidences with sum of second entries at most one. Its cost is the largest first entry. Use variables for fractions of lists of each type summing to one, and counts of names of each type per list. All variables are nonnegative. Equate supplies and demands of every incidence type and bound the total cost per list by $\mu$. Maximize the mean return.

For rational data the optimum can be taken rational. Clear denominators and pair equal incidence types on the two sides. To avoid repeated names within a list, copy this incidence graph cyclically $r$ times. For edges with the same two endpoints use different shifts modulo $r$, joining list copy $i$ to name copy $i+$ shift. No type or average changes and each list now has distinct names. For real $\mu$ use rational budgets increasing to $\mu$. Mixing with the empty list shows that the program values approach the value at $\mu$. Thus the program computes exactly the restricted supremum and proves~\eqref{eq:template-error}.

\subsubsection{Why the gap is strict at every finite ratio}

The gap uses the fact that a name must occur an integer number of times, even on the scale of the limit. As in Section~\ref{sec:variation} suppress stars on $x_i^*,D_i^*$ and take $t=\sqrt{C/\mu}$, $y_a=t z_a$. In a list put $Y_j=\sum_{i\le j}y_{a_{vi}}$ and $b_j=\min\{y_{a_{vj}},(1-Y_{j-1})_+\}$, padding a short list by zero amounts and weights. The same split as for the tail, now starting at one, gives
\begin{align}
 H &\le \frac1N\sum_a y_a U_a+
       \frac1N\sum_{v,j}s_{vj}(1-Y_j)_+/j \notag\\
   &\le t\mu+\frac1{tN}\sum_{v,j} b_j(1-b_1-\cdots-b_j)/j
     \le t\mu+C/t=2\sqrt{C\mu}. \label{eq:strict-split}
\end{align}
All the partial sums in this display are local to the indicated list.

Suppose equality holds in the supremum. Consider a sequence of finite choices tending to equality. On a uniform list $b_i\to x_i$ in probability at every fixed position. Indeed by the vanishing first variation and the quadratic identity in Section~\ref{sec:recursion}, the deficit from $C$ is at least $\tfrac12\sum_i(b_i-x_i)^2/i$. Since $x_i$ is positive and every finite prefix leaves positive residual, with probability tending to one each fixed position is present, unclipped, and $y_{a_{vi}}\to x_i$ in probability. The second inequality in~\eqref{eq:strict-split} then gives $s_{vi}\to x_i/t$ in probability. The term measuring its loss at position $i$ is $(z_{a_{vi}}-s_{vi})(1-Y_i)_+/i$ and its mean tends to zero.

Fix $i$. We show that $t/D_i$ is a positive integer. For fixed $r\ge i$ retain good lists on which all the first $r$ values of $y$ and $s$ are within $o(1)$ of the indicated limits, choosing tolerances tending to zero slowly. They form a fraction $1-o(1)$. In the column constraints count only these lists and only terms with $j\le r$, obtaining $U_a^{(r)}$. Then
\[
 \limsup\frac1N\sum_a y_a(1-U_a^{(r)})
       \le t\mu-\frac1t\sum_{j\le r}\frac{x_j X_j}{j}
                    \ \longrightarrow\ 0\qquad (r\to\infty)
\]
by~\eqref{eq:identities} and $t^2\mu=C$. Each occurrence at position $i$ of a good list contributes
$D_i^{(r)}/t+o(1)$ to its column, where $D_i^{(r)}=\sum_{i\le j\le r}x_j/j$. No such name can occur at a different position among the retained ones since the $x_j$ are strictly decreasing. There are at most $2ti/x_i$ retained occurrences of any such name by the column bound. Hence a positive multiple of $N$ different names, with multiplier independent of $r$, have $y_a\ge x_i/2$ and $U_a^{(r)}$ within $o(1)$ of an integer multiple of $D_i^{(r)}/t$. If $t/D_i$ were nonintegral, these finitely many multiples would all stay bounded away from one for all sufficiently large $r$. This contradicts the displayed limit.

\lab{An arithmetic obstruction.}
Suppose all $N_i=t/D_i$ were integers. Then $a_i=1/N_i$ satisfies
\[
               a_{i+2}=2a_{i+1}-\frac{i}{i+1}a_i
\]
by~\eqref{eq:identities}. Moreover $\log N_i=O(\sqrt i)$ since
\[
       D_i=\E\left[\frac{1}{1+Y}
                \left(\frac{Y}{1+Y}\right)^{i-1}\right]
\]
for an exponential $Y$ of mean one. Restrict to $\sqrt i\le Y\le\sqrt i+1$ to see this.

Let $p$ be a large prime dividing neither $N_1$ nor $N_2$. The recurrence shows by induction that none of $N_1,\ldots,N_p$ is divisible by $p$, since no denominator used so far is divisible by $p$. At $i=p-1$ the second term has a denominator divisible by $p$ in lowest terms and the first does not. Hence $p\mid N_{p+1}$. For $p<i<2p-1$ the recurrence can be run backwards with coefficients having denominators prime to $p$. Thus whenever $p+1\le j<2p$ at least one of $N_j,N_{j+1}$ is divisible by $p$. Otherwise the backward recurrence would give a denominator prime to $p$ at $p+1$.

It follows that the product of primes in $(j/2,j)$ divides $N_jN_{j+1}$ for all large $j$. Its logarithm is $O(\sqrt j)$. Taking $j$ through successive powers of two and summing shows that the log product of all primes up to $m$ is $O(\sqrt m)$. But each prime $p\le 2m$ occurs in $\binom{2m}m$ with exponent at most $\log_2(2m)$, by counting multiples of powers of $p$ in the factorials. This gives $\log\binom{2m}m=O(\sqrt m\log m)$, contradicting $\binom{2m}m\ge4^m/(2m+1)$. The strict inequality follows.

\subsubsection{Locating the plateau}\label{sec:plateau}

A first example uses four lists, each with a private name of amount $3/4$ followed by a common name of amount $1/2$. Every used column has load one and the average cost is $7/8$. More generally, use private first names and a distinct group for each later position. Each name in group $j$ appears exactly $n_j$ times there. Take the list count to be a common multiple of these integers. Put $h_1=1$, $h_j=1/n_j$ thereafter and put zero just after the last group. Use the same amount $j(h_j-h_{j+1})$ at every occurrence at rank $j$, including rank one. These are also the name weights. For increasing $n_j$ all amounts are nonnegative and $L_{vj}=h_j$, so every column has load one and the return is one. With
\[
       (n_2,\ldots,n_{11})=(3,7,13,23,38,59,90,134,199,300)
\]
the budget $\sum_{j=1}^{11} j(h_j-h_{j+1})h_j$ is between $0.838796$ and $0.838797$ by direct substitution. Continuity, monotonicity and strictness at $\mu=1/(4C)$ prove the interval in (i).

The endpoint itself can be approximated without testing equality of two numerical optima. Use lists starting at rank two with the same column constraints, and let $P$ be the supremum of the mean return from those positions minus the mean cost $\sum_a z_a/N$. Then
\[
                             \mu_*=1-P .
\]
Indeed the return on each list is at most one by its first available column. Prepend a private first name with amount one minus that return. This gives $\mu_*\le1-P$. Conversely take full lists of mean return tending to one at budget $\mu_*$. Call a first position good if its load exceeds $1-\epsilon$ for fixed $0<\epsilon<1/2$. All but a vanishing fraction are good and the good first names are distinct. Set all later amounts for these names to zero, replacing their occurrences after the first position by private names with zero weight. The lost return per list on average is at most $\epsilon$, since each such name had at most $\epsilon$ column capacity remaining. Delete rank one throughout, preserving the later rank indices, and drop the costs of the good first names. Their weights totaled at least the first-position amounts on good lists. These tail lists have mean profit at least $1-\mu_*-\epsilon-o(1)$. Send $\epsilon$ to zero. To approximate $P$, restrict to nonnegative profits, which implies mean cost at most one. The same truncation, rounding and finite program as in~\eqref{eq:template-error} now work with $\mu=1$ and the cost subtracted in the objective.

For part (ii), the upper estimate in the first statement follows from~\eqref{eq:template-bound} and the bound $2\sqrt{C\mu}$. We prove the lower estimate for all $n$ with $n/\sqrt m\to\infty$. Fix $0<\epsilon<\frac12$. Some $\mu>0$ satisfies $\mathcal H(\mu)>(1-\epsilon)2\sqrt{C\mu}$. Otherwise~\eqref{eq:template-bound} without the floor term would give full rankings a distortion of at most $(1-\epsilon)2\sqrt{Cm}$ for all $m$ and $n$, against Theorem~\ref{th:main}. Fix such a $\mu$ and $N$ finite lists with budget $\mu$ and return $H\ge(1-\epsilon)2\sqrt{C\mu}$. Write every list $q=\lceil n\sqrt{\mu/m}\rceil$ times and divide all amounts and name weights by $q$. The loads $U_a$ do not change. Now use $\lfloor n/(Nq)\rfloor$ copies of these $Nq$ lists as in the replication above. There are $O(\sqrt m)$ active names, and the copies use $(1-o(1))n$ voters. The numerator of~\eqref{eq:columns} is $(1-o(1))nH/q$ in totals. The short contributions to a column are at most one. The name weights add up to at most $n\mu/q^2$, so a filler receives at most $n^2\mu/(q^2(m-O(\sqrt m)))\le1+o(1)$. An active name enters a long prefix only on the $Nq$ ballots of its own copy and receives $O(n/(qm))=o(1)$ there. Hence $D_{m,d}(n)\ge(1-o(1))nH/q\ge(1-\epsilon-o(1))2\sqrt{Cm}$, for every order and with all head-to-head totals. Theorem~\ref{th:main} removes the upper size restriction at large orders. Conversely, on any subsequence with bounded $n/\sqrt m$ take a further limit. At zero use random dictatorship, and at positive limits use (i). This completes the proof.

\section{Optimal welfare with an unidentified top list}\label{sec:separate}

The tables determine the distribution of the first $d$ names. How accurately can one predict the next name jointly with these? The answer changes if we also require that each election be close to worst possible for welfare with full rankings. There is an electorate size cost to meeting the two requirements at once.

We predict a probability law from the tables and measure the overlap with the true law,
\[
             \operatorname{ov}(P,Q)=\sum_x\min(P(x),Q(x))=1-\tv(P,Q).
\]
A guarantee for ordered lists also holds for sets by forgetting the order. Suppose throughout this section that $n$ voters are given and $d<m$. Predictors need not themselves come from elections. Randomizing a prediction cannot improve its worst-case expected overlap, by concavity.

\subsection{A finite bound for predictions alone}

\begin{proposition}\label{prop:envelope}
For $d<k\le m$, there is a prediction for the ordered first $k$ names from the order-$d$ tables with overlap at least
\[
                        n^{-(k-d)/d}.
\]
For $n=q^d$ and $m\ge kq$ this is best possible even for the unordered set if $k=d+1$ and $q$ is any integer at least two. It is also best possible if $q$ is a prime power and $k\le q+1$.
\end{proposition}

\begin{proof}
For every word $x$ of $k$ distinct names, let $u(x)$ be the least of the counts of its restrictions to any $d$ coordinates. The true count of $x$ is bounded by $u(x)$. We claim
\[
                     n\le \sum_x u(x)\le n^{k/d}.
\]
At height $j\ge1$ let $A_j$ be the set of words with $u(x)\ge j$. For a coordinate set $I$ of size $d$ let $a_{Ij}$ count the observed patterns there of multiplicity at least $j$. The uniform projection inequality~\cite{projection} gives
\[
      |A_j|\le \prod_I a_{Ij}^{1/\binom{k-1}{d-1}}
      \le \left(\binom{k}d^{-1}\sum_I a_{Ij}\right)^{k/d}.
\]
Indeed for a uniform word from a nonempty $A_j$, the entropy of each restriction is at most $\log a_{Ij}$. Its chain rule expansion bounds from below the sum over $i\in I$ of the entropy of coordinate $i$ given \emph{all} preceding coordinates, since conditioning reduces entropy. Sum over $I$ and apply the chain rule to the whole word. The second inequality is the arithmetic-geometric mean inequality. Summing over $j$ proves the claim by $\sum_j a_{Ij}=n$ and superadditivity of the power $k/d$. Normalize $u$ to a probability law. It dominates $n^{1-k/d}$ times each possible true law point by point.

For sharpness use $k$ disjoint groups of $q$ names, with one chosen label at each of the $k$ positions. Partition the label words into sets of size $q^d$ projecting bijectively onto any $d$ coordinates. For $k=d+1$ fix the sum of the labels modulo $q$. For the field construction use cosets of the subspace of evaluations of polynomials of degree below $d$ at $k$ distinct points. One point can be infinity, meaning the coefficient of degree $d-1$. Any $d$ evaluations identify the polynomial by the root bound.

Use one election per part, one ballot per word. After the chosen names list the unused group members in fixed group and internal orders, then any other names. Each absolute rank depends on at most one label since the residual group lengths are fixed. Thus the tables agree. Even the unordered top set determines the word. The $q^{k-d}$ laws have disjoint supports, so at least one receives predicted mass at most $q^{d-k}$.
\end{proof}

If $d\ge2$, one can first condition on the favorite. Write $f_a$ for its number of occurrences in first position. The conditional tables have order $d-1$ on the remaining positions. Thus the guaranteed overlap improves whenever the following bound is larger:
\begin{equation}\label{eq:conditional-overlap}
        \sum_{a:\,f_a>0}\frac{f_a}n
        \begin{cases}
         1 & f_a<2^{d-1},\\
         f_a^{-(k-d)/(d-1)} & f_a\ge 2^{d-1}.
        \end{cases}
\end{equation}
Use the small-class argument from Section~\ref{sec:templates} for the first line. An identical calculation applies to any one of the $k$ positions.

\subsection{The structure forced by high distortion}

Call a sequence of individual elections \emph{extremal} if, on each given distribution of full ballots, the minimum over lotteries of the worst ratio over compatible utilities is $(2+o(1))\sqrt{Cm}$. In particular $n/\sqrt m\to\infty$ by Theorem~\ref{th:population}. For the rest of the section again suppress stars on the infinite list $x_i^*,D_i^*$.

\begin{lemma}\label{lm:rigidity}
In an extremal sequence let $f_{ia}$ count occurrences of $a$ at position $i$ and $A_i$ be the name there on a uniform ballot. For every fixed $i$,
\[
            \frac{f_{i A_i}}{t/D_i}\longrightarrow 1
             \quad\text{in probability},\qquad t=n\sqrt{C/m}.
\]
Moreover for any fixed number of initial positions there are disjoint groups, one per position, to which all but a vanishing fraction of ballots conform. The favorite class of a typical voter has size asymptotic to $n/(2\sqrt{Cm})$.
\end{lemma}

\begin{proof}
Use the full lists at $\mu=m/n^2$, so $t=\sqrt{C/\mu}$. By duality~\eqref{eq:charge-dual} their optimal return $H$ satisfies
\[
                       (2-o(1))C\le tH\le 2C .
\]
The lower inequality follows since $nH$ is an upper bound on distortion for those ballots. Take optimal amounts with $y_a=t z_a$ in~\eqref{eq:strict-split}. After multiplying that display by $t$, its nonnegative losses have sum $o(1)$. Thus for each fixed $i$, on a uniform list,
\[
                  y_{A_i}\to x_i,\qquad t s_{vi}\to x_i
                  \quad\text{in probability}.
\]
Indeed the quadratic loss controls the clipped values $b_i$ as before. The limiting residual is positive at every fixed rank, so clipping is inactive with high probability. The mean of $(y_{A_i}-t s_{vi})(1-Y_i)_+/i$ tends to zero. This also proves the disjointness assertion since the $x_i$ are strictly decreasing.

Fix $r\ge i$ and restrict to good ballots where all these convergences through $r$ hold with errors below a slowly vanishing tolerance. Use just positions through $r$ of these ballots to compute $U_a^{(r)}$. As in the strict gap proof,
\[
    \limsup_{m\to\infty}\frac t n\sum_a y_a(1-U_a^{(r)})
                   \le C-\sum_{j\le r}\frac{x_j X_j}{j}
                          \ \longrightarrow\ 0\quad(r\to\infty).
\]
If $g_a>0$ good ballots have $a$ at $i$, that name occurs at no other retained position, and
\[
         1\ge U_a^{(r)}
             =\frac{g_a}t\left(\sum_{j=i}^r x_j/j+o(1)\right),
                     \qquad y_a\ge x_i/2 .
\]
For fixed $\epsilon>0$, choose $r$ large enough that every $g_a\le(1+\epsilon/2)t/D_i$ for large $m$. Names with $0<g_a<(1-\epsilon)t/D_i$ have unused capacity at least $\epsilon/2$. Their total number of good occurrences divided by $n$ is bounded by a constant depending only on $i,\epsilon$ times the preceding normalized sum. For names with $f_{ia}>(1+\epsilon)t/D_i$ a fixed positive fraction of their occurrences are on bad ballots, of which there are $o(n)$. Take $m$ to infinity and then $r$ to infinity. This proves the claim, using $D_1=2C$ for the last assertion.
\end{proof}

\subsection{The threshold for simultaneous separation}

\begin{theorem}\label{prop:predict}
Let $d\to\infty$ with $d=o(m)$ and put
\[
                  b=\left(\frac n{2\sqrt{Cm}}\right)^{1/(d-1)} .
\]
There exist families of elections with common order-$d$ tables and all three properties below if and only if $b\to\infty$.
\begin{enumerate}[label=(\roman*)]
\item Each election individually is extremal, uniformly over the family.
\item One lottery from the tables has distortion at most $(2+o(1))\sqrt{Cm}$ on \emph{every} election compatible with those tables.
\item Every prediction of the law of the unordered first $d+1$ names has total variation error $1-o(1)$ on some member, also in expectation for randomized predictions.
\end{enumerate}
More precisely, on extremal sequences there is a predictor with overlap at least $(1-o(1))/b$, even for the ordered list. If $\limsup b<2$, or more generally $\limsup n/(2^{d-1}2\sqrt{Cm})<1$, it has overlap $1-o(1)$. When $b\to\infty$, $b^2=o(\sqrt m)$ and $bd=o(m)$, the first overlap guarantee is asymptotically best possible even with (ii) and for sets. For fixed integer $q\ge2$ and $b\to q$ the guarantee is sharp as well if $q^{d-1}=o(n/\sqrt m)$.
\end{theorem}

For $n=m$ and $\sqrt{\log m}\ll d\ll\log m$, the welfare equivalent holds on \emph{all} tables. Even on extremal profiles, the best guaranteed overlap can be as small as $(1+o(1))m^{-1/(2(d-1))}$. The theorem also allows $d$ below the global welfare transition. In that case part (ii) is a statement about the particular tables constructed here.

\begin{proof}
Apply~\eqref{eq:conditional-overlap} with $k=d+1$ and Lemma~\ref{lm:rigidity}. This proves the guarantees and the necessity in the theorem. In particular on any subsequence with bounded $b$ almost complete uncertainty is impossible.

For the other direction choose integers $q\ge2$ with
\begin{equation}\label{eq:alphabet}
          qd=o(m),\qquad q^2=o(\sqrt m),\qquad
          q^{d-1}=o(n/\sqrt m).
\end{equation}
We can take $q\to\infty$ arbitrarily slowly when $b\to\infty$. For sharpness when $b\to\infty$, the two additional growth conditions allow
$q=\lfloor b\exp(-1/\sqrt d)\rfloor\sim b$. When $b$ tends to the fixed integer in the statement, use that integer itself as $q$.

Put $k=d+1$, $\sigma=\sqrt{m/C}$ and $L=\lfloor n/q^d\rfloor$. Then $qL\gg\sqrt m$. Take $s\to\infty$ slowly enough that $sd=o(m)$ and $s=o(\sqrt m)$. Make $k$ disjoint groups of sizes
\[
            k_i=q\lceil(\sigma D_i+s)/q\rceil .
\]
There is room because $N=\sum_i k_i\le\sigma+k(s+q)=o(m)$ by $\sum_iD_i=\sum_i x_i=1$. Divide each group into batches of size $q$, each labeled by residues modulo $q$.

Make one election per residue $a$. For each $\ell=0,\ldots,L-1$ include a ballot for every word $z$ of $k$ residues with $\sum_i z_i=a$. At position $i$ use label $z_i$ from batch $\ell\bmod(k_i/q)$ in group $i$. List the $f=m-N$ fillers in fixed order, then the remaining group members in fixed group and internal orders. By the proof of Proposition~\ref{prop:envelope} the tables agree. The top set still determines the residue. Pad to $n$ ballots identically in every election, cycling through the members of each group at its position, then completing as before. The padding fraction satisfies
\[
                         \rho<q^d/n=o(1/q)
\]
by~\eqref{eq:alphabet}. Some residue receives expected predicted mass at most $1/q$ while its election puts mass at least $1-\rho$ on that residue. The overlap there is at most $1/q+\rho$. When $q^d$ divides $n$, the laws have disjoint supports.

\lab{Hardness with full ballots.}
Within any unpadded election a group-$i$ name $c$ appears early with frequency
$p_c\le1/k_i+1/(qL)$ by cycling batches. For each rival in group $j$ give voters ranking it at $j$ uniform utility through that position and other voters uniform utility through position $f+k$. Weight the comparison by $x_j$. The weighted numerator of~\eqref{eq:columns} is $\sum_{j\le k}x_j/j\to2C$. Put $M'=\sum_i k_i x_i\sim\sigma C$ since $\sum_i x_iD_i=C$ and the excess costs at most $q+s$. Each filler column equals $B'=(M'-X_k)/(f+k)\sim1/\sigma$. A group-$i$ column is at most
\[
               p_c(B'+D_i)\le(1+o(1))/\sigma
\]
uniformly. Indeed $D_i/k_i\le1/\sigma$, and $\min_i k_i\ge s\to\infty$. Only an early occurrence receives utility, and among the short comparisons exactly one rival per group at or after $i$ contributes. Uniform utility for the padding voters adds at most $\rho M'/m=o(1/\sigma)$ to a column. This proves (i) using the full-ranking upper bound.

\lab{The common lottery.}
Give each name in group $i$ weight $x_i/X_k$. On every compatible election the first $k$ positions use these groups in order with probability one, by their individual position counts. Thus all later shortfalls vanish. On an early occurrence in group $i$ the charge in~\eqref{eq:short} is at most $(1-X_i)/i=D_i$. The padded early frequency is at most $1/k_i+1/(qL)+1/n$. Consequently every mean shortfall is at most $(1+o(1))/\sigma$. Adding the corresponding uniform mass gives total mass
\[
                    M'/X_k+(1+o(1))m/\sigma
                              \sim 2\sqrt{Cm}.
\]
The groups used in the rule are given by the construction. To define a rule from the tables alone, select any such partition realizing the observed individual position restrictions and frequency bounds, by finite search with a fixed tie order. This proves (ii) and completes the proof.
\end{proof}

The precise overlap for every bounded $b\ge2$ is left open. The distinction between the two results above is important. Proposition~\ref{prop:envelope} is about prediction alone. Theorem~\ref{prop:predict} uses the typical size $n/(2\sqrt{Cm})$ of a favorite class and one less available order. Near-maximal distortion forces the electorate to split into many such classes.

\section{Scope and verification}\label{sec:scope}
The order in Theorem~\ref{th:both} is uniform. The effective-order bounds can still differ when $A\to\infty$, $A=O(\log\ell)$ and $u_{B'}\asymp\sqrt\ell$ above the range in Theorem~\ref{th:sharp}. Proposition~\ref{prop:reserve} improves the upper bound in part of this interval. For fixed $d\ge2$ the necessary population size to attain the unrestricted table equivalent remains open. Leading constants remain open in some transition ranges, including $T\asymp\sqrt m$ with complete draws, and the general case $Td^2\asymp M$ for two or more draws. For the total budget in Theorem~\ref{th:budget}, the constants at $N\asymp\sqrt M$ and $N\asymp\sqrt m$ remain open. The guarantees average welfare over the sampling randomness before taking the ratio. The results allow sincere ordinal reports with utility ties and require no distribution on underlying preferences.

\paragraph{What is proved in Lean.}
The \href{https://github.com/joshnunley/joint-ranks-and-ballot-sampling/tree/v2.0.0}{companion Lean files} prove the results of this paper from the definitions of ballots, utilities, voting rules and draws. A rule there can use a random seed, choose each read from all the answers so far and depend on the number of voters. The files cover the following.
\begin{itemize}
\item Theorems~\ref{th:main}--\ref{th:limited} and Corollary~\ref{cor:regimes}, upper and lower bounds, with the uniform orders, the leading constants and all the stated equivalences. This includes the integral for $C$, its displayed digits and the table of limits after Corollary~\ref{cor:regimes}.
\item Proposition~\ref{prop:accuracy}, Corollary~\ref{cor:precision}, and the finite bounds~\eqref{eq:tableprice} and Proposition~\ref{prop:finite} for the explicit rules.
\item Theorem~\ref{th:size}, the bounds~\eqref{eq:few}, Theorem~\ref{th:population} and the finite linear programs with their error~\eqref{eq:template-error}.
\item Proposition~\ref{prop:envelope}, Lemma~\ref{lm:rigidity} and Theorem~\ref{prop:predict}.
\end{itemize}
The proofs use only the three standard axioms of Lean's mathematical library. No theorem of another paper is assumed. The proof guide in the companion gives the Lean statement for each result.

Two parts have written proofs only. The first is the lower bound in Theorem~\ref{th:prescribed} for $n/\sqrt m\to\infty$, with Lemma~\ref{lm:array}, and the sufficient electorate sizes that follow from it. The second is every statement about running time, storage or exact arithmetic. This includes the polynomial-time clauses of Theorems~\ref{th:main} and~\ref{th:limited}. The remark that $P$ in Section~\ref{sec:plateau} has finite programs like those for $\mathcal H$ is not formalized either. Lemmas inside the written proofs are formalized in the form that the Lean proofs need, which is not always the form stated here.

Some Lean proofs take another route. For the strict gap in Theorem~\ref{th:sample} they use many copies of one finite design, each with a hidden bit. For the sharp case of Theorem~\ref{th:sharp} one rule covers both Proposition~\ref{prop:positive} and Proposition~\ref{prop:reserve}. It learns the reserve from a first group of draws and pays for deep ranks separately.

\paragraph{Changes from version 1.}
Version~1 stated $D_{m,d}(n)=n$ for $n^2\le m+1$ in Theorem~\ref{th:prescribed}. This is false for every $n\ge2$. The proof overlooked the utility that a favorite receives from the other voters. The bounds~\eqref{eq:few} replace the statement. The leading term $n$ is still correct, and no other result used the equality. The lower bound in Theorem~\ref{th:population}(ii) has a new proof that does not use Theorem~\ref{th:prescribed}.

\paragraph{Programs.}
The programs \texttt{rank\_tensors.py}, \texttt{sampled.py} and \texttt{intersections.py} check finite moment identities, conditional sampling laws, the update inequality and examples of the intersection calculation. The programs \texttt{adaptive.py} and \texttt{check\_welfare\_separation.py} check likelihood comparisons and finite profile identities. The programs \texttt{dilute\_rows.py} and \texttt{many\_draws.py} test repeated companions, shared probes and the perturbed moment construction. Separate programs check the perturbation, positive estimates, reserve, finite field construction and projection inequalities, and \texttt{transition.py} evaluates $V(0)$ at depth $1200$ to a width below $10^{-57}$. They illustrate particular instances. No Lean proof depends on them.

\paragraph{Contributions.}
Joshua Nunley proposed the voting optimality program and directed the research. OpenAI Codex (GPT-6) developed the results, proofs and verification programs and drafted the manuscript. Claude (Anthropic) formalized the asymptotic theorems, the lower bounds and the results on electorate size and prediction in Lean (189 of 231 modules), working from the written proofs by Codex, which wrote the remaining modules. The correction in Theorem~\ref{th:prescribed} and the new proof in Theorem~\ref{th:population} come from that formalization. Independent human review of the arguments remains outstanding.

\end{document}